\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem,booktabs,array,tabularx,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc}
\usepackage[most]{tcolorbox}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Dynamic Bipartite Matching Below Factor Two},pdfauthor={MohammadTaghi Hajiaghayi and Morteza Monemizadeh}}

\makeatletter
\renewcommand\normalsize{%
 \@setfontsize\normalsize{10.95}{13.2}%
 \abovedisplayskip 8pt plus 2pt minus 2pt
 \abovedisplayshortskip 3pt plus 1pt minus 1pt
 \belowdisplayshortskip 5pt plus 2pt minus 1pt
 \belowdisplayskip \abovedisplayskip
 \let\@listi\@listI}
\normalsize
\def\@maketitle{%
 \begin{center}%
 {\LARGE\bfseries\@title\par}%
 \vskip 10pt
 {\normalsize\begin{tabular}[t]{c}\@author\end{tabular}\par}%
 \end{center}\par\vskip 5pt}
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {2.3ex plus .5ex minus .3ex}{1.0ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {1.8ex plus .4ex minus .2ex}{.8ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
 {1.5ex plus .3ex minus .2ex}{-.7em}{\normalfont\normalsize\bfseries}}
\renewenvironment{abstract}{%
 \begin{list}{}{\setlength\leftmargin{.05\textwidth}%
 \setlength\rightmargin{.05\textwidth}\setlength\topsep{3pt}%
 \setlength\parsep{0pt}}\item[]\normalfont\normalsize
 \begin{center}\bfseries Abstract\end{center}\vspace{-3pt}%
}{\end{list}\vspace{3pt}}
\makeatother
\setlist{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt,parsep=0pt}
\setlist[enumerate]{leftmargin=*}
\newtheoremstyle{compacttheorem}{6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}%
 {\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{compacttheorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcounter{algorithm}
\newenvironment{algorithm}[1]{%
 \refstepcounter{algorithm}%
 \begin{tcolorbox}[enhanced,breakable,frame hidden,boxrule=0pt,
 colback=white,colbacktitle=white,coltitle=black,fonttitle=\bfseries,
 title={Algorithm \thealgorithm. #1},
 title after break={Algorithm \thealgorithm. #1 (continued)},
 arc=0pt,outer arc=0pt,left=0pt,right=0pt,top=3pt,bottom=5pt,
 toptitle=5pt,bottomtitle=3pt,before skip=8pt,after skip=8pt,
 overlay unbroken={\draw[line width=.5pt] (frame.north west)--(frame.north east);
                   \draw[line width=.5pt] (frame.south west)--(frame.south east);},
 overlay first={\draw[line width=.5pt] (frame.north west)--(frame.north east);},
 overlay middle={\draw[line width=.5pt] (frame.north west)--(frame.north east);},
 overlay last={\draw[line width=.5pt] (frame.north west)--(frame.north east);
               \draw[line width=.5pt] (frame.south west)--(frame.south east);}]%
}{\end{tcolorbox}}

\begin{document}


\title{Breaking the 2-Approximation Barrier:\\ Fully Dynamic Matching and Preservation Guarantees}

\author{
MohammadTaghi Hajiaghayi\thanks{University of Maryland, College Park.
Email: \texttt{hajiaghayi@gmail.com}.}
\and
Morteza Monemizadeh\thanks{Eindhoven University of Technology.
Email: \texttt{m.monemizadeh@gmail.com}.}
}

\date{\today}

\maketitle

\begin{abstract}
We give two fully dynamic algorithms that maintain an explicit matching in
a simple unweighted bipartite graph on a fixed set of \(n\ge 2\) vertices
with a known bipartition, both breaking the factor-two approximation
barrier in expected amortized polylogarithmic update time. Both
approximation guarantees hold simultaneously throughout any prescribed
polynomial-length oblivious sequence of edge insertions and deletions,
with high probability, and both time bounds include initialization and all
changes to the stored matching.

Our first algorithm achieves approximation factor
\(2-\Omega(\log\log(3n)/\log(3n))\). It repeatedly constructs and rounds
fractional vertex covers of sampled graphs: fresh thresholds produce a
useful covariance, while earlier rounding signs slightly bias later vertex
loads to cancel shore imbalance. Each cover vertex pays for the
accumulated quadratic cost only once, so a martingale bound gives an
improvement proportional to the reciprocal hierarchy depth, and
independent repetitions make this argument valid for a minimum cover
chosen after the retained graph is known. Our second algorithm achieves
approximation factor \(2-\Omega((\log\log(3n)/\log(3n))^2)\) by a
complementary mechanism: it combines maximal matchings in auxiliary graphs
of unequal vertex copies with a single sampled hierarchy per scale that
keeps selected endpoint sets fixed between rebuilds, using a deterministic
vertex-cover deficit argument to obtain an inverse-square depth
improvement from a single useful level.

For general graphs, we prove a separate arbitrary-depth preservation
theorem and contrast the mixed-update regime with monotone updates. With
unit edge capacities, repeatedly retaining the union of all optimal
capacitated fractional-matching supports preserves two thirds of the
original ordinary and degree-constrained fractional matching optima,
provided the positive common vertex capacities never increase; the
guarantee is independent of the number of stages and is sharp for ordinary
matchings. We also record and derive \((1+\varepsilon)\)-approximate
explicit matching guarantees for general graphs under insertion-only and
deletion-only adaptive update sequences, including initialization.
\end{abstract}

\section{Introduction}\label{sec:introduction}

A matching represents a collection of compatible pairs. In a bipartite
assignment graph, one side may represent jobs and the other machines,
with an edge recording a feasible assignment. Edge insertions and
deletions change the available assignments. A dynamic algorithm must
keep a large collection of disjoint pairs while spending much less work
than recomputing an optimum after every change.

For a graph \(J\), let \(\nu(J)\) denote its maximum matching size.
We use approximation factors at least one: a factor \(\rho\) means
retaining at least a \(1/\rho\) fraction of the optimum. A maximal
matching gives factor two, since each of its edges meets at most two
edges of an optimum. Such a matching can be maintained in constant
expected amortized update time against an oblivious
adversary~\cite{Solomon16}. Improving its quality requires finding
compatible replacements while accounting for the work caused by
subsequent updates.

The distinction between maintaining an actual matching and estimating
its size is central. Size estimates admit fixed improvements over
factor two with polylogarithmic worst-case update time, with high
probability even against adaptive adversaries~\cite{BKSW24,ABR24}.
For explicit matchings, hierarchical subgraphs give a range of
approximation and update-time tradeoffs~\cite{BK22}. The quantitative
question is how much of an improvement survives when the hierarchy
depth grows enough to make the update time polylogarithmic.

\begin{tcolorbox}[enhanced,colback=black!6,colframe=black,boxrule=.5pt,
 borderline={.5pt}{2pt}{black},arc=0pt,left=9pt,right=9pt,top=7pt,bottom=7pt]
\textbf{The factor-two question.}
For a positive constant \(\varepsilon\) smaller than one and independent
of the graph size, can a fully dynamic algorithm maintain an explicit
\((2-\varepsilon)\)-approximate matching in polylogarithmic time per update?
\end{tcolorbox}

\paragraph{Our first dynamic bipartite result: reciprocal-depth gain.}
Let \(n\) be the fixed number of vertices, at least two. We give two
fully dynamic algorithms that break the factor-two barrier for explicit
bipartite matching in expected amortized polylogarithmic time. Our first
and stronger algorithm obtains an improvement of order
\(\log\log n/\log n\). It stores an explicit matching, supports
constant-time mate queries, and includes initialization and matching
changes in its update bound, with simultaneous high-probability quality
over an oblivious sequence.

Define the
edge-count shrinkage parameter \(R_0\), the depth bound \(D\), and the
matching gain \(\eta_n\) by
\[
 R_0:=\max\{4,\lceil\log_2(3n)\rceil\},\qquad
 D:=8+\left\lceil\log_{R_0}(n^2+1)\right\rceil,\qquad
 \eta_n:=\frac{1}{2^{16}\cdot4000D}.
\]
The first equality chooses logarithmic shrinkage. The second fixes
enough levels for all possible edge counts. The third specifies the
explicit gain proved in
Sections~\ref{sec:preliminaries}--\ref{sec:explicit-extraction}.
For a snapshot index \(t\), let \(G_t\) be the input graph after the
\(t\)-th update and let \(M_t\)
be the stored matching at that time, with time zero denoting
initialization. Let \(m_0\) be the initial number of edges and \(T\)
the number of updates.
Throughout, \(\operatorname{polylog}n\) denotes a fixed polynomial in
\(\log(3n)\), whose degree is independent of the update sequence.

\begin{theorem}\label{thm:dynamic-main}
For every fixed positive pair of constants \(c,h\), there is a
randomized fully dynamic algorithm for simple unweighted bipartite
graphs with a fixed known bipartition and the following guarantees.
For every oblivious sequence of at most \(n^h\) updates, with
probability at least \(1-n^{-c}\), simultaneously at initialization
and after every update,
\[
 |M_t|\ge\left(\frac12+\eta_n\right)\nu(G_t).
\]
This is the matching guarantee proved in
Section~\ref{sec:explicit-extraction}, using the retained-graph bound
of Theorem~\ref{thm:support-quality}.
The expected total running time is
\(O_{c,h}((n+m_0+T)\operatorname{polylog}n)\), without conditioning
on approximation success.
The space bound is \(O_{c,h}(n^2\operatorname{polylog}n)\).
A mate query takes constant time, and the matching can be listed in
time \(O(1+|M_t|)\).
\end{theorem}

The theorem gives approximation factor
\[
 \frac{1}{1/2+\eta_n}
   =2-\Omega\!\left(\frac{\log\log(3n)}{\log(3n)}\right).
\]
The equality uses the definition of \(\eta_n\), the asymptotic depth
bound, and the reciprocal relation between a retained fraction and
an approximation factor. The improvement decreases with \(n\);
the fixed-constant question in the box remains open.

\paragraph{Our second dynamic bipartite result: vertex copies and fixed endpoint sets.}
Define the companion quadratic improvement scale
\[
 \eta'_n:=\left(\frac{\log\log(3n)}{\log(3n)}\right)^2.
\]
In Section~\ref{sec:mixed-rebuilding}, we present a second,
self-contained fully dynamic algorithm for simple unweighted bipartite
graphs with a known bipartition that achieves approximation factor
\(2-\Omega(\eta'_n)\) in expected polylogarithmic amortized update time.
Specifically, for hierarchy depth
\(D_{\mathrm{vc}}:=2+\lceil\log_{R_0}(n^2+1)\rceil\) (denoted locally by
\(D\) in~\eqref{eq:mixed-depth} within Section~\ref{sec:mixed-rebuilding}),
Theorem~\ref{thm:mixed-main} maintains an explicit matching \(M_t\)
satisfying
\[
 |M_t|\ge\left(\frac12+\frac{1}{5000D_{\mathrm{vc}}^2}\right)\nu(G_t)
\]
simultaneously at all settled states over any oblivious sequence of
\(T\le n^h\) updates with probability at least \(1-n^{-c}\). Its expected
total work is \((n+m_0+T)\operatorname{polylog}n\), including
initialization, rebuilding, and modifications of the stored matching; its
space is \(n^2\operatorname{polylog}n\); mate queries take constant time;
and enumerating the matching takes time linear in its size. Taking the
reciprocal of the retained fraction yields approximation factor
\(2-\Omega(D_{\mathrm{vc}}^{-2})=2-\Omega(\eta'_n)\).

\paragraph{Two complementary mechanisms below factor two.}
Our two bipartite algorithms break the factor-two barrier in
fundamentally different ways. The second algorithm
(Section~\ref{sec:mixed-rebuilding}) extracts its advantage from a
\emph{single} useful hierarchy level by a deterministic local vertex-cover
argument. At each level it selects a small matching, keeps its left and
right endpoint sets fixed until a scheduled rebuild, and maintains
auxiliary maximal matchings on graphs of unequal vertex copies in two
subgraphs---one omitting the selected left endpoints and the other
omitting the selected right endpoints. Every vertex cover of their union
must satisfy two coupled counting constraints deterministically, whose
arithmetic--geometric mean gap gives a gain quadratic in the fraction of
the optimum captured by one useful level, yielding order \(1/D^2\)
without independent hierarchy repetitions or martingale concentration.

The first algorithm
(Sections~\ref{sec:preliminaries}--\ref{sec:explicit-extraction})
sharpens this dependence from \(1/D^2\) to \(1/D\) by aggregating the
contributions of \emph{all} levels. At each level, a random threshold
rounds a fractional vertex cover of the current sample. The direction of
that threshold is recorded, and its accumulated sum slightly biases the
two shore capacities at descendant levels. The resulting covariance
rewards intermediate vertex loads, while an occasional deterministic
threshold at one half rewards loads near one. Concentrating per-vertex
indicators across independent copies allows choosing a minimum cover of
the retained graph in hindsight. Each cover vertex is removed at most
once on each hierarchy path, so Doob's maximal martingale inequality
bounds the total quadratic charge linearly in the depth, yielding a gain
proportional to \(1/D\).

\paragraph{General-graph preservation and monotone-update regimes.}
Beyond dynamic bipartite matching, we examine how general-graph matching
relates to bipartite flow completions and monotone update regimes in two
directions. First, in Section~\ref{sec:general-compression}, we prove a
structural preservation theorem for general graphs under repeated
optimization over capacitated fractional matchings. At each stage, give
all vertices a common positive capacity and each edge unit capacity, and
retain every edge used by some maximum-mass fractional matching. Using a
saturation-preserving completion on a bipartite double-cover flow network
(Lemma~\ref{lem:general-completion}) together with a robust vertex-load
certificate via the Tutte--Berge formula and fractional matching duality
(Theorem~\ref{thm:general-robust-certificate}), we show that if the
common vertex capacity never increases, the final graph preserves at
least two thirds of both the ordinary and the degree-constrained
fractional matching optimum of the original graph, regardless of the
number of stages (Theorem~\ref{thm:general-nested-supports}). The
ordinary guarantee is sharp, and a single certificate in the final graph
accounts for all previous deletions; this is a structural preservation
result whose operation can retain a dense graph.

Second, in Section~\ref{sec:monotone-general-graphs}, we record and
derive explicit \((1+\varepsilon)\)-approximate integral matching
guarantees for general graphs in the two monotone dynamic models:
insertion-only sequences~\cite{GLSSS19} and deletion-only
sequences~\cite{CST25} (Theorem~\ref{thm:known-monotone}). Both monotone
regimes admit near-optimal explicit matchings in general graphs against
adaptive adversaries, including initialization, in contrast to the fully
dynamic mixed-update setting where alternating between incremental and
decremental structures would incur repeated initialization costs.

\paragraph{Organization.}
Section~\ref{sec:techniques} gives a technical overview of both dynamic
bipartite constructions and the general-graph certificate, and
Section~\ref{sec:related-work} discusses related work.
Sections~\ref{sec:preliminaries}--\ref{sec:explicit-extraction} present
our \(2-\Omega(\log\log(3n)/\log(3n))\)-approximate fully dynamic
bipartite algorithm and prove Theorem~\ref{thm:dynamic-main}.
Section~\ref{sec:mixed-rebuilding} presents our
\(2-\Omega((\log\log(3n)/\log(3n))^2)\)-approximate vertex-copy and
fixed-endpoint-set algorithm and proves Theorem~\ref{thm:mixed-main}.
Section~\ref{sec:general-compression} proves the arbitrary-depth
two-thirds preservation theorem for general graphs,
Section~\ref{sec:monotone-general-graphs} derives the monotone-update
guarantees for general graphs, and Section~\ref{sec:directions} discusses
further directions.

\section{Our Approach and Techniques}\label{sec:techniques}

We first explain the correlated fractional-cover rounding algorithm for
bipartite graphs and the source of its gain proportional to \(1/D\),
including why the analysis allows an arbitrary minimum cover of the
retained graph to be chosen after all random choices. We next explain our
second bipartite algorithm, based on vertex copies and fixed endpoint
sets, which achieves a gain proportional to \(1/D^2\) from a single
useful hierarchy level. We then describe the separate general-graph
preservation certificate.

\subsection{Random vertex covers and a gain from every level}

Fix a current graph \(G\), and let \(L,R\) be its two shores.

\paragraph{Sample, remove a cover, and continue.}
Consider a scale \(K\), a positive power of two comparable to the
current matching size. Each hierarchy level has an induced graph on
the vertices that survive its ancestors. At creation, it samples
edges from that graph, constructs a fractional vertex cover of the
sample, rounds it to an ordinary cover, and removes the selected
vertices from its child. Here a fractional vertex cover assigns
numbers between zero and one to vertices so that the two numbers
on every edge sum to at least one.

The sample size is \(K\) times a polylogarithmic factor. A sufficiently
large sample ensures that every small cover of the sample leaves
few edges in the unsampled graph. Hence the child has many fewer
edges. A sufficiently small graph is retained in full, and a path has
at most \(D\) rounding levels followed by a terminal graph. The
retained graph consists of live sampled
edges and the live edges of the final small graph, over independent
copies of this construction.

\paragraph{Use loads that are nearly complementary on weighted edges.}
An arbitrary fractional cover need not give a useful rounding gain.
We construct one from nonnegative edge weights. For an edge \(e\),
write \(w_e\) for its weight, and for a vertex \(v\), let \(\ell_v\)
be the total incident weight. Give the left and right shores
positive factors \(b_L,b_R\), close to one, and let \(b_v\) be the
factor on the shore of \(v\). Define the scaled load \(h_v\) by
\[
 h_v:=\ell_v/b_v.
\]
This equality normalizes the load by its shore factor.
Let \(W\) be the total edge weight. Small adjustments on a rational
grid increase the concave objective of the edge-weight vector \(w\),
\[
 P(w):=W-\frac12\sum_v \ell_v^2/b_v.
\]
The equality defines the objective, whose derivative along an edge
is one minus the sum of the two scaled endpoint loads.
We execute many nonconflicting adjustments in each pass and stop
when the remaining eligible edges have a small vertex cover.
Outside that exceptional vertex set, every edge has scaled-load sum
near or above one, and every positive-weight edge has sum near one.
Clipping and rounding the loads produces a fractional cover \(q\)
with small support. Section~\ref{sec:local-rounding} makes this
construction finite, explicit, and efficient on the sample.

\paragraph{A threshold gives both deletions and a signed observation.}
Let \(q_v\) be the resulting cover coordinate of a vertex \(v\).
The cover coordinates lie on a common rational grid. Choose a
threshold \(\theta\) uniformly from the midpoints of its consecutive
intervals in \([0,1]\).
Remove a left vertex if its coordinate is at least \(\theta\), and
remove a right vertex if its coordinate is at least \(1-\theta\).
The chosen set covers every sampled edge. The marginal probability
of removing a vertex is its coordinate.

Record a sign \(Z\), equal to one for thresholds below one half and
minus one for thresholds above one half. The signed removal
expectation of a left vertex is \(\min\{q_v,1-q_v\}\), and that of a
right vertex is its negative. Thus coordinates away from zero and
one provide covariance with the sign. With a small separate
probability, use the deterministic threshold one half and record
zero instead. Nearly complementary loads ensure that this branch
provides gain when the useful mass is concentrated near one.
Both branches are needed for one uniform local inequality.

\paragraph{Bias later loads using earlier signs.}
For a level index \(i\), let \(X_{i-1}\) be the sum of the signs at
its ancestors. Let \(\lambda\) be a positive parameter proportional
to \(1/D\). Define the bias \(\tau\) and shore factors by
\[
 \tau:=\lambda X_{i-1}/2,\qquad
 b_L:=1+\tau,\qquad b_R:=1-\tau.
\]
The first equality uses the earlier signs to set the bias.
The next two give the two shores opposite perturbations.
The small constant in \(\lambda\) keeps both factors positive for
every possible sign sequence.

Now fix a cover \(C\) of the retained graph and a disjoint vertex
set \(O\). In the proof, \(O\) will consist of endpoints of optimum
edges missed by \(C\). For a level \(i\), let \(d_i\) be the number
of removed \(C\)-vertices minus the number of removed \(O\)-vertices,
and let \(A_i\) be the number of removed left \(C\)-vertices minus
the number of removed right \(C\)-vertices. Let \(X_i\) be the sign
sum after this level, and let \(W_i\) be its total edge weight.
The local inequality controls the corrected contribution
\[
 d_i+\lambda X_iA_i.
\]
Its conditional expectation has a positive term proportional to
\(\lambda W_i\), a negative term at most
\(\lambda^2X_{i-1}^2W_i\), and a small additive error. The bias
cancels the first-order imbalance between shores. The covariance
with the fresh sign supplies the positive contribution.

\paragraph{Choose the cover after the random graph is known.}
A minimum cover of the retained graph depends on all copies and
all rounding choices. We therefore do not apply a concentration
bound to a cover chosen in advance. Instead, for every vertex and
level, we concentrate a short list of removal indicators and
sign-weighted indicators across independent copies. The local
expressions are linear in membership in \(C\) and \(O\). Summing
the vertex estimates makes them hold for all such sets
simultaneously, including sets selected afterward.

This argument uses a polynomial number of coordinates and a
polylogarithmic number of independent copies. It also preserves
the dependence between the current graph at a level and its
ancestors. At a fixed physical snapshot, expose the current path
from the root downward. A level's own birth and expiry schedule
depends on its host stream and its ancestors, but not on its own
rounding choice. Its sign therefore has conditional mean zero.
This exposure is established before imposing any successful-sampling
event.

\paragraph{Charge the quadratic cost once per cover vertex.}
Let \(\widehat{\mathbb E}\) denote the average over independent
copies, and let \(X_*\) be the largest absolute sign sum on a path.
For the chosen cover \(C\), define \(B_i^C\) to be the number of its
vertices removed at level \(i\). Define the total weight \(S\) and
weighted quadratic cost \(J\) by the following sums over all \(D\)
levels, using zero contributions after a path stops:
\[
 S:=\widehat{\mathbb E}\sum_i W_i,\qquad
 J:=\widehat{\mathbb E}\sum_i X_{i-1}^2W_i.
\]
The first equality collects the positive contributions of the
levels; the second collects their quadratic penalties.
The local cover-mass bound converts \(J\), up to small errors,
to twice the average of the sum of \(X_{i-1}^2B_i^C\).
On each path,
\[
 \sum_i X_{i-1}^2 B_i^C\le |C|X_*^2.
\]
This inequality charges each vertex of \(C\) at its unique removal
level and bounds the square at that level by the path maximum.
The sign sums form a martingale with bounded increments. Doob's
maximal inequality and concentration across copies give an average
maximum square of order \(D\)~\cite{Doob53}. Consequently the
quadratic cost is of order \(D\nu(G)\), with an explicit constant
in Section~\ref{sec:support}.

In the difficult case, many optimum edges avoid \(C\). Each loses
an endpoint before reaching the final graph, which forces the
total weight \(S\) to be a constant fraction of the optimum.
Summing the local inequalities then yields a positive term of
order \(\lambda\nu(G)\) and a negative term of order
\(\lambda^2D\nu(G)\). A sufficiently small constant multiple of
\(1/D\) for \(\lambda\) leaves a gain of that same order.
The final surviving cover vertices absorb the terminal sign
correction. This accounts for the whole path in a single bound.

\paragraph{Keep the construction stable under physical updates.}
The selected vertex sets remain fixed until their levels are
rebuilt. Each nonterminal level has a lifetime measured in edits
to the original graph, including edits filtered out of its host.
This makes the lifetime independent of its own threshold and
limits how many original sampled edges can disappear. Once a
sampled edge is deleted, reinserting it does not restore its
sampled status.

Short lifetimes permit sampling concentration; long enough
lifetimes pay for rebuilding. They also limit growth of the
child and preserve the depth bound. The implementation counts
every physical edit exactly once, gives ancestor renewals
precedence, and charges discarded descendants to the ancestor
that rebuilds them. These rules yield unconditional amortized
work bounds even on unsuccessful samples.

\paragraph{Extract and store the matching.}
The retained graph has only \(K\) times a polylogarithmic number
of edges. A bounded number of shortest augmenting-path phases
finds a matching close enough to its optimum. We keep that
matching for a short interval, removing output edges as soon as
they disappear, and then extract again. The extraction loss and
the changes between extractions use only a small part of the
reciprocal-depth gain. When the optimum is small, the endpoints
of a maintained maximal matching give a small graph preserving
an optimum, which can be solved exactly after each update.

\subsection{Vertex copies, fixed endpoint sets, and a gain from one useful level}

We next explain the source of the vertex-copy bipartite improvement before discussing
its maintenance. For a graph \(J\), let \(V(J)\) and \(E(J)\) denote
its vertex and edge sets, and let \(\nu(J)\) denote its maximum
matching cardinality. A vertex cover is a set containing an endpoint
of every edge. K\H{o}nig's theorem identifies the minimum vertex-cover
size with \(\nu(J)\) in a bipartite graph~\cite{LovaszPlummer86}.
Thus, to prove that a maintained bipartite subgraph contains a large
matching, it suffices to show that \emph{every} cover of that subgraph
is large. The cover is used only in the analysis; the algorithm does
not compute it.

\paragraph{Maximality with unequal numbers of copies.}
Let \(J\) have left and right vertex sets. Choose positive integers
\(a\) and \(b\), replace each left vertex by \(a\) copies and each right
vertex by \(b\) copies, and replace every original edge by all edges
between its endpoint copies. Project a maximal matching of this graph
back to the original graph, retaining each edge with a matched copy.
Several matched copy edges may project to the same original edge.
The projection is therefore a subgraph, not necessarily a matching.

Let \(X\) and \(Y\) be the left and right portions of a vertex cover
of the projected subgraph. Let \(U\) be a matching of \(J\) with no
endpoint in that cover. Set \(r:=a/b\), which defines the ratio of
the copy counts. Then
\begin{equation}\label{eq:overview-copy}
 |U|\le |Y|/r+r|X|.
\end{equation}
For the inequality, consider an edge of \(U\). If a copy of each endpoint
were unmatched, their edge could be added, violating maximality.
Thus all copies of at least one endpoint are matched. A fully matched
left endpoint uses \(a\) distinct matched copies among the \(b|Y|\)
right-cover copies. A fully matched right endpoint uses \(b\) distinct
matched copies among the \(a|X|\) left-cover copies. The endpoints of
distinct edges of \(U\) are disjoint. Assigning each edge to one fully
matched side and adding these two bounds proves
\eqref{eq:overview-copy}.

The ratio balances the two cover contributions. For example, with
four left-cover vertices and one right-cover vertex, one left copy
and two right copies give a bound of four on the uncovered matching.
Equal copy counts give a bound of five. The algorithm does not know
the cover in advance. It maintains a grid of ratios that, for a
positive error parameter \(\xi\) smaller than one quarter, guarantees
\[
 |U|\le 2\sqrt{|X||Y|}+\xi(|X|+|Y|).
\]
The inequality follows by rounding the balancing ratio in
\eqref{eq:overview-copy}; the grid's endpoint ratios also handle an
empty cover side. The formal auxiliary-subgraph lemma below supplies
the grid and its proof. Only polynomially many copies in the reciprocal
accuracy are needed. The argument holds for every cover and any maximal
matching, so it needs no probability estimate for an unknown cover.

\paragraph{Keep both endpoint sets fixed.}
Let \(S\) be a matching selected in \(J\). Let \(s\) be its
size, and let \(P\) and \(Q\) be its left and right endpoint sets.
These sets stay fixed until the current level is rebuilt, even if a
selected edge is deleted. The original selected pairs are remembered for the lifetime of the level. Let \(J-P\) and \(J-Q\) denote the induced graphs obtained by
deleting the indicated vertex sets.

Maintain the copy constructions in both graphs and keep the surviving
edges of \(S\). A cover of the union must cover every surviving selected
pair. Its restrictions to the two auxiliary graphs also obey the
geometric-mean bound. These constraints are coupled through \(P\) and
\(Q\). A cover cannot balance both bounds and cover all selected pairs
without paying an additional cost.

The useful identity expresses the arithmetic--geometric mean gap.
For nonnegative real numbers \(u\) and \(v\),
\[
 u+v-2\sqrt{uv}=(\sqrt u-\sqrt v)^2.
\]
The equality follows by expanding the square. Applying this identity
to both auxiliary bounds produces two squared differences. Together
they control the cost of covering the selected pairs. When all selected edges survive and the residual optimum is positive,
the gain has scale \(s^2/\nu(J)\).
The formal local lemma also subtracts the number of deleted selected
edges and the error from rounding the copy ratios. This is the
quantitative reason to use both endpoint-deleted graphs.

\paragraph{One useful level suffices.}
We recurse after removing both endpoint sets of the selected matching.
Removing the endpoints of one selected edge can lower the optimum by
two. Keeping that edge recovers one edge, exactly compensating at a
one-half baseline. Earlier levels therefore impose no repeated
multiplicative approximation loss.

For intuition, suppose earlier levels selected one quarter of the
original optimum and all those edges survive. The residual optimum is
at least one half of the original optimum. Taking half of that residual
optimum and adding the selected edges reaches one half of the original
optimum. Any positive residual improvement remains. The formal proof
uses the same accounting with symbolic quantities and charges selected
edges that have disappeared.

Within the depth bound, either selected edges already suffice, a level
selects a substantial fraction of its residual optimum, or the residual
graph is small enough to retain in full. In the middle case a useful
level represents an inverse-depth fraction of the relevant optimum.
The quadratic local bound then gives an inverse-square depth advantage.
For a positive integer depth bound \(D\), this advantage has order
\(D^{-2}\). Our construction takes \(D\) of order
\(\log(3n)/\log\log(3n)\), which gives the advertised scale \(\eta'_n\).

\paragraph{Sampling chooses the hierarchy.}
At a level's creation, independently sample its current edges and
greedily select a matching up to a prescribed size. Remove the selected
endpoints to obtain the next residual graph. If the size threshold was
not reached, maximality in the sample means that all remaining edges
were missed by that sample. Concentration, with a union bound over
possible selected endpoint sets, forces a substantial reduction in
the residual edge count. This estimate is applied at creation, when
the residual graph is fixed conditional on its history and the sample
is fresh.

The algorithm verifies the edge-count reduction. If the check fails,
it stops that branch in a well-defined fallback state. Thus its work
bound is defined for every random outcome. The approximation argument
identifies the high-probability event on which all relevant samples
satisfy their guarantees.

\paragraph{Rebuild on the original update sequence.}
Each level has a lifetime inversely proportional to its sampling
probability. Its clock counts updates to the original graph, including
repeated deletions and reinsertions. Under an oblivious sequence, the
edges that can be deleted during that lifetime are independent of the
fresh sample. Only a small number of selected sampled edges disappear
before rebuilding. At the same time, a level created from a large
residual graph lives long enough to pay for its construction.

A descendant can disappear early when an ancestor is rebuilt.
The residual graphs shrink rapidly down the hierarchy, so construction
of the discarded descendants can be charged to that ancestor.
Their deletion and the changes made to the maintained support are
also charged explicitly. This accounting uses original edge updates,
rather than the number of changes made by an auxiliary matching.

The vertex sets supplied to each auxiliary maximal-matching instance
stay fixed for its lifetime. Conditional on the hierarchy, its input
updates are independent of its own random choices. Solomon's expected
amortized bound therefore applies conditionally to each instance.
An instance's output is never used to decide which physical updates
that same instance will receive.

\paragraph{Return actual matching edges.}
The maintained union is sparse relative to the current optimum.
Periodically run shortest augmenting-path phases in that union to
compute an accurate matching, and keep its surviving edges between
computations. One physical update changes the optimum by at most one
and deletes at most one stored edge. Refreshing before too many
updates occur therefore preserves the gain. The work, including
writing the new matching, is charged to the interval between refreshes.

For small optima, additive sampling errors would be too large.
The endpoints of a maximal matching give a small vertex cover.
Keeping sufficiently many incident edges at each cover vertex yields
a small graph that preserves a maximum matching exactly.
An exact computation in that graph handles this case. The transition
between the two output procedures is included in both the algorithm
and its cost analysis.

\subsection{One certificate for all general-graph stages}

The general-graph preservation theorem uses a different invariant. A capacitated
fractional matching assigns nonnegative weights to edges, with
each edge weight at most one and each vertex load at most a
common positive capacity. A vertex is saturated when its load
equals that capacity. The support consists of the edges with
positive weight.

\paragraph{Complete without decreasing loads.}
Replace each vertex by a left and a right copy. Each original
edge gives both directed middle arcs, with unit capacities;
outer arcs connect the source and sink to the copies and have
the common vertex capacity. A fractional matching gives a
feasible flow by assigning its weight to both middle arcs.
Augmenting along simple residual source-to-sink paths never
decreases the flow on the outer arcs. Averaging the two
orientations of a maximum flow therefore yields an optimum
fractional matching that preserves every initial vertex load.

\paragraph{Keep all earlier saturations.}
An edge absent from every optimal support has both endpoints
saturated by every optimum. If an endpoint were unsaturated,
either adding weight or transferring weight from a positive
neighbor edge would produce an optimum containing that edge.
When the capacity decreases, scale the previous certificate
by the capacity ratio and complete it to a new optimum.
Scaling respects the unit edge capacities, and completion
preserves all previously saturated endpoints. The new optimum
also saturates endpoints of edges removed in this stage.

\paragraph{Apply the certificate only once.}
After all stages, one fractional matching in the final graph
saturates every endpoint of every original edge now missing.
The Tutte--Berge formula converts this condition to the
ordinary-matching guarantee; fractional matching duality gives
the fractional guarantee. Both arguments also allow a uniform
relative deficit at each missing-edge endpoint.
The loss is charged to this final certificate. It is therefore
independent of the number of intermediate graphs.

\section{Related work}\label{sec:related-work}

\paragraph{Explicit fully dynamic matching.}
Solomon's algorithm~\cite{Solomon16} maintains a maximal matching in
constant expected amortized update time against an oblivious adversary.
In our first bipartite algorithm
(Sections~\ref{sec:preliminaries}--\ref{sec:explicit-extraction}), we use
this structure to select a scale comparable to the optimum and to handle
small matching sizes, while building the larger retained graph by
sampling and rounding fractional vertex covers. In our second bipartite
algorithm (Section~\ref{sec:mixed-rebuilding}), Solomon's algorithm is
also the auxiliary data structure maintained directly on graphs of
unequal vertex copies omitting fixed endpoint sets.

Behnezhad and Khanna~\cite{BK22} maintain hierarchical edge-degree
constrained subgraphs and obtain explicit matching guarantees with
a range of approximation and update-time tradeoffs. Their hierarchy
parameter controls both the update exponent and the retained fraction.
For any fixed positive power of the graph size in the update time,
their analysis gives a fixed improvement over one half. Their
published analytic estimate has a doubly exponential dependence on
the hierarchy depth~\cite[Appendix~A]{BK22}; the paper explicitly
asks whether a polynomial dependence is possible. Our two constructions
use different sparsification and removal rules: our vertex-copy hierarchy
proves an explicit inverse-square depth gain \(\Omega(D^{-2})\) from a
single useful level, and our correlated fractional-cover rounding
hierarchy combines all levels and charges each vertex of a cover only
once to prove a reciprocal-depth gain \(\Omega(D^{-1})\). Thus neither
result determines the precise approximation of their hierarchical
edge-degree constrained subgraph.

\paragraph{Matching size and adaptive adversaries.}
Let \(\varepsilon\) be a fixed positive accuracy parameter.
Bhattacharya, Kiss, Saranurak, and Wajc~\cite{BKSW24} give a
\(1+1/\sqrt2+\varepsilon\) approximation to maximum matching size
in bipartite graphs and a \(1.973+\varepsilon\) approximation in
general graphs.
Their time is polylogarithmic and worst case, and their approximation
and time bounds hold with high probability against adaptive
adversaries. Azarmehr, Behnezhad, and Roghani~\cite{ABR24} improve
the general-graph estimate to a fraction arbitrarily close to
\(2-\sqrt2\) of optimum. Under our factor convention, and after
reparameterizing the accuracy, this is also
\(1+1/\sqrt2+\varepsilon\). The estimate has polylogarithmic
worst-case update time for every fixed accuracy, against adaptive
adversaries. Table~\ref{tab:dynamic-comparison} separates these
stronger size guarantees from explicit matching output.

\begin{table}[!b]
\centering
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.55cm}
 >{\raggedright\arraybackslash}p{1.9cm}
 >{\raggedright\arraybackslash}p{2.95cm}
 >{\raggedright\arraybackslash}X@{}}
\toprule
Result & Output / graphs & Approximation factor & Time and adversary\\
\midrule
Solomon~\cite{Solomon16}
& Matching; general & \(2\)
& Constant expected amortized update; oblivious.\\
Wajc~\cite{Wajc20}
& Matching; general & \(2+\varepsilon\)
& Polylogarithmic worst-case update for fixed accuracy; adaptive,
with high probability.\\
Behnezhad--Khanna~\cite{BK22}
& Matching; general and bipartite
& Fixed factor below two
& Any fixed positive polynomial update exponent; worst case with
high probability; oblivious.\\
Bhattacharya et al.~\cite{BKSW24}
& Size; bipartite
& \(1+1/\sqrt2+\varepsilon\)
& Polylogarithmic worst-case update for fixed accuracy; adaptive,
with high probability.\\
Azarmehr et al.~\cite{ABR24}
& Size; general
& \(1+1/\sqrt2+\varepsilon\)
& Polylogarithmic worst-case update for fixed accuracy; adaptive.\\
Theorem~\ref{thm:mixed-main}
& Matching; bipartite
& \(2-\Omega(\eta'_n)\)
& Polylogarithmic expected amortized update; oblivious;
simultaneous quality with high probability.\\
Theorem~\ref{thm:dynamic-main}
& Matching; bipartite
& \(1/(1/2+\eta_n)=2-\Omega(\eta_n)\)
& Polylogarithmic expected amortized update; oblivious;
simultaneous quality with high probability.\\
\bottomrule
\end{tabularx}
\caption{Selected fully dynamic comparisons. The positive fixed
accuracy \(\varepsilon\) and the size-dependent gains \(\eta_n\) and
\(\eta'_n\) are defined in Section~\ref{sec:introduction}. All factors
use the convention that a smaller factor is better. Size rows return
estimates.}
\label{tab:dynamic-comparison}
\end{table}

Wajc's framework~\cite[Theorem~3.7]{Wajc20} rounds a suitable dynamic
fractional matching using an edge-coloring algorithm, assuming that
both input algorithms already handle adaptive adversaries.
It is not a general conversion of an oblivious-adversary algorithm.
Our sampled hierarchy needs independence from future physical updates;
changing the scale-selection data structure alone would not
supply it. The adversary in our theorem fixes updates in advance.
Queries expose matching edges, while random bits remain internal.
The guarantee does not cover choosing future updates from the
observed answers.

\paragraph{Weighted matching reductions.}
Bernstein, Dudeja, and Langley~\cite[Theorem~3.1]{BDL21} give the relevant
STOC reduction from weighted to unweighted bipartite matching.
For a positive loss parameter \(\xi\) smaller than one, it transfers
an unweighted factor \(\rho\) to weighted factor \(\rho/(1-\xi)\).
This factor is the reciprocal of the fraction of optimum retained by
the reduction. Its dependence on the reciprocal loss is exponential.
Preserving our vanishing advantage requires the loss to decrease with
\(\eta_n\) (or \(\eta'_n\)), so that published dependence does not give the same
polylogarithmic update bound here. Its deterministic processing is
compatible with the oblivious input condition, but the parameter cost
must still be charged.

Bernstein, Chen, Dudeja, Langley, Sidford, and Tu~\cite{BCD25} obtain
polynomial accuracy dependence for reductions beginning with
near-optimal matchings. Bernstein and Chen~\cite{BC26} extend a low-loss
reduction to general graphs under a corresponding near-optimal
bipartite matching hypothesis. Those hypotheses are stronger than a
guarantee slightly above one half. Neither result therefore gives a
black-box extension of our theorem to weighted general graphs.
Table~\ref{tab:reduction-comparison} records these interfaces.

\begin{table}[tb]
\centering
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.65cm}
 >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Framework & Required input / conclusion & Consequence here\\
\midrule
Bernstein--Dudeja--Langley~\cite{BDL21}
& Arbitrary approximation; unweighted to weighted bipartite matching
with a small loss.
& Applies in principle; its loss-dependent overhead does not give our
polylogarithmic bound for the vanishing advantage.\\
Bernstein et al.~\cite{BCD25}; Bernstein--Chen~\cite{BC26}
& Near-optimal unweighted matching; polynomial accuracy dependence.
The latter permits a general weighted output graph.
& The required near-optimal input is stronger than our guarantee.\\
Wajc~\cite{Wajc20}
& Rounds suitably maintained fractional matchings under adaptive
updates.
& Requires adaptive input algorithms; does not remove our sampling
assumption.\\
\bottomrule
\end{tabularx}
\caption{The relevant reduction and adversary requirements.
Approximation factors in this paper are at least one; a source's
fraction-of-optimum guarantee is interpreted using its reciprocal.}
\label{tab:reduction-comparison}
\end{table}

\paragraph{Monotone sequences.}
Insertion-only and deletion-only sequences admit explicit near-optimal
matchings in general graphs. Grandoni et al.~\cite{GLSSS19} give
deterministic constant amortized insertion time for every fixed
accuracy. Assadi, Bernstein, and Dudeja~\cite{ABD22} give a decremental
algorithm against adaptive adversaries, with polylogarithmic time for
each fixed accuracy. Chen, Sidford, and Tu~\cite{CST25} obtain polynomial
accuracy dependence. Section~\ref{sec:monotone-general-graphs} gives
the applicable statements, including initialization. These are prior
results used for comparison with the mixed-update setting.

\paragraph{Classical tools and optimal supports.}
We use K\H{o}nig's theorem and shortest augmenting-path phases in the
bipartite argument~\cite{HK73,LovaszPlummer86}. The concentration step
uses Hoeffding's inequality for independent bounded variables
\cite{Hoeffding63}; the aggregate quadratic estimate uses Doob's
maximal inequality for martingales~\cite{Doob53}. The general-graph
argument uses the Tutte--Berge formula and the half-integrality and
duality of degree-constrained fractional matching
\cite{LovaszPlummer86}. That fractional region imposes vertex and edge
capacities; it does not include the odd-set inequalities of the integral
matching polytope. The union of all optimal supports is essential:
one arbitrary optimum need not preserve the matching number.
Section~\ref{sec:general-sharpness} gives examples separating these
operations and showing sharpness of the two-thirds guarantee.

\section{Model, notation, and parameters}\label{sec:preliminaries}

\paragraph{Graphs and physical updates.}
The algorithmic part of the paper concerns a simple unweighted
bipartite graph with fixed known shores \(L,R\) and \(n\) labeled
vertices, with at least two vertices. For a graph \(J\), write
\(V(J)\) and \(E(J)\) for its vertex and edge sets, and \(\nu(J)\)
for its maximum matching size. For a vertex set \(A\), the graph
\(J-A\) is induced by the vertices outside \(A\).
A vertex cover meets every edge. In a bipartite graph, a minimum
vertex cover has the same cardinality as a maximum matching by
K\H{o}nig's theorem~\cite{LovaszPlummer86}.
A maximal matching is inclusionwise maximal; its endpoints form
a vertex cover.

A physical update inserts an absent edge or deletes a present edge
of the original graph. The same edge may subsequently be reinserted.
The physical clock counts every such update, including one that
changes no edge in a particular induced subgraph.
Time zero is the initial graph. A snapshot means time zero or the
state after a complete physical update. The sequence is oblivious:
it is fixed independently of every random choice of the algorithm.
The returned matching may be queried, but the input sequence in
the theorem is fixed in advance.

Fix positive constants \(c,h\) specifying the failure exponent and
the polynomial update horizon. We consider at most \(n^h\) physical
updates. Write \(\mathbb P\) and \(\mathbb E\) for probability and
expectation over the algorithm's random choices. Each independent
copy uses its own random choices. A conditional expectation used
at a level will specify exactly which choices are still fresh.
The update-time analysis is unconditional; its expectation is
separate from the simultaneous event proving approximation quality.

The dynamic algorithm uses a word RAM with words of
\(O_{c,h}(\log(3n))\) bits,
adjacency lists, and dictionaries keyed by vertex or edge labels.
The finite random choices and rational arithmetic used below have
representations of this size. The analysis includes their cost,
initialization, rebuilding, and every change to the output matching.
Theorem~\ref{thm:dynamic-main} allows polynomial space in \(n\);
the retained graph used for an extraction is much smaller.
Unsubscripted logarithms are natural logarithms.

\paragraph{Scales and error parameters.}
A scale \(K\) is a positive power of two at most \(n\). The scales
used by the hierarchy are maintained independently of which one is
currently useful. Small scales are handled by exact extraction.
At an extraction, a maximal matching identifies a scale comparable
to the current optimum. The detailed comparison appears in
Section~\ref{sec:explicit-extraction}.

Use the shrinkage parameter \(R_0\) and depth bound \(D\) defined
in the introduction. Define the bias coefficient \(\lambda\),
the probability \(\beta\) of using the deterministic threshold,
and the rational mesh \(\delta\) by
\[
 \lambda:=\frac{2^{-16}}{D},\qquad
 \beta:=\frac{\lambda}{16},\qquad
 \delta:=2^{-\lceil\log_2(\lambda^{-4})\rceil}.
\]
The first equality makes the bias inversely proportional to depth.
The second reserves a small part of the rounding distribution for
the deterministic threshold. The third chooses a dyadic mesh fine
enough for all local errors.
\par\begin{samepage}
These choices give
\[
 0<\delta\le\lambda^4,\qquad
 \lambda D=2^{-16},\qquad 0<\beta<1.
\]
The first strict inequality follows because \(\delta\) is a positive
power of two, and the next inequality follows by rounding the
logarithm upward. The equality substitutes the definition of
\(\lambda\). The last two inequalities follow because \(D\) is at
least eight and \(\beta\) is a positive sixteenth of \(\lambda\).
\par\end{samepage}
The reciprocal mesh is an even integer, so its equal intervals
have no midpoint at one half.

The constants determining sample sizes and the number of
independent copies are chosen explicitly in
Section~\ref{sec:hierarchy}. They depend only on \(c,h\).
The local construction below is valid for any positive scale;
the dynamic algorithm applies it only above a polylogarithmic
cutoff. All parameter conditions are checked together in
Section~\ref{subsec:dynamic-parameters}.

\section{A fractional cover and its correlated rounding}
\label{sec:local-rounding}

This section gives the operation performed on one edge sample. Its
purpose is twofold. The rounded set covers the sample. The sampling
analysis will show that deleting such a set leaves a substantially
smaller child graph. The rounding also
produces a fresh sign. A small change in the relative loads allowed on
the two shores uses the preceding signs to compensate for the shore
imbalance created by earlier deletions. The main inequality at the end
of the section quantifies this compensation.

We use the depth bound \(D\), scale \(K\), and positive parameters
\(\lambda,\beta,\delta\) specified earlier. Let \(i\) denote the
level index. Each level will produce a sign \(Z_i\) belonging to
\(\{-1,0,1\}\), and \(X_{i-1}\) denotes the sum of its preceding
signs. At the
root put
\[
 X_0=0.
\]
This equality assigns zero to the empty sum of preceding signs. Define
the bias \(\tau\) and the two shore factors by
\begin{equation}\label{eq:local-factors}
 \tau=\frac{\lambda X_{i-1}}2,\qquad
 b_L=1+\tau,\qquad b_R=1-\tau.
\end{equation}
The first equality defines the bias from the preceding signs. The
second and third give opposite changes to the left and right factors.
The depth bound and the choice of \(\lambda\) imply
\[
 |\tau|\le 2^{-17}.
\]
Indeed there are at most \(D\) preceding signs, each of magnitude at
most one, and the product of \(\lambda\) and \(D\) is \(2^{-16}\).
For a vertex \(v\), let \(b_v\) be the factor of its shore.

\subsection{Constructing the fractional cover}
\label{subsec:local-weights}

Let \(F\) be the bipartite sample graph, and let \(m_F\) denote its
number of edges. The local routine requires
\[
 \nu(F)\le 12K.
\]
This is its matching-number hypothesis. The hierarchy supplies it by
first finding a maximal matching with at most \(6K\) edges: its
endpoints form a vertex cover with at most \(12K\) vertices. The
routine processes only vertices incident to sample edges and assigns
zero to every other coordinate.

For each edge \(e\) of \(F\), let \(w_e\) be its nonnegative
weight. Write \(w\) for the vector of these weights. Let \(\ell_v\)
denote the load at vertex \(v\), let \(h_v\) denote its scaled load, and let \(W\)
denote the total edge weight. Thus
\begin{equation}\label{eq:local-loads}
 \ell_v=\sum_{e\ni v}w_e,\qquad
 h_v=\frac{\ell_v}{b_v},\qquad W=\sum_{e\in E(F)}w_e.
\end{equation}
The three equalities respectively define the incident load, normalize
it by the shore factor, and sum the edge weights. We will construct a
fractional vertex cover \(q\) of \(F\). Its coordinates lie in the
unit interval, and for each sample edge \(uv\) it must satisfy
\[
 q_u+q_v\ge 1.
\]
This is the fractional vertex-cover constraint for that edge. Write
\(\operatorname{supp}q\) for the vertices with positive coordinates.

The edge weights lie on a grid of step \(\delta\). An edge \(uv\)
is eligible for an increase by one grid step when
\begin{equation}\label{eq:local-increase}
 h_u+h_v<1-4\delta.
\end{equation}
This inequality is the increase test: the endpoint loads leave a
margin below one. It is eligible for a decrease by one grid step when
\begin{equation}\label{eq:local-decrease}
 w_{uv}>0\quad\hbox{and}\quad h_u+h_v>1+4\delta.
\end{equation}
The first inequality permits a decrease without making the grid
weight negative; the second is the decrease test for an excessive
endpoint load. The two tests cannot both hold for one edge.

\begin{algorithm}{Construct weights and a fractional cover on a sample}
\label{alg:local-weights}
\textbf{Input.} The sample \(F\), scale \(K\), grid step \(\delta\),
and shore factors from \eqref{eq:local-factors}, under the local
matching-number hypothesis.
\textbf{Output.} Edge weights \(w\), their loads \(\ell,h\), a
fractional vertex cover \(q\), and an exceptional vertex set \(B\).
\begin{enumerate}
\item Start with zero edge weights and zero loads.
\item Using the current loads, form the graph of edges eligible by
      \eqref{eq:local-increase} or \eqref{eq:local-decrease}. Find a
      greedy maximal matching \(J\) in that graph.
\item If \(J\) has at most \(\delta K/2\) edges, let \(B\) be its
      endpoints and stop the weight adjustment. This is the stopping
      test; maximality ensures that every remaining eligible edge
      meets \(B\).
\item Otherwise execute the indicated increase or decrease on each
      edge of \(J\), update its two endpoint loads, and return to
      step~2. The edges of \(J\) are vertex-disjoint, so each move
      still meets the test used to select it.
\item On \(B\), give \(q\) value one. At each nonisolated sample
      vertex outside \(B\), add
      \(4\delta\) to each scaled load, round upward to the next
      multiple of \(\delta\), and cap the result at one; call this
      intermediate value \(r_v\). Replace a value below
      \(8\delta\) by zero and a value above \(1-8\delta\) by one;
      otherwise retain it. These rules define \(q_v\); all
      unrepresented coordinates remain zero.
\end{enumerate}
\end{algorithm}

\begin{lemma}\label{lem:local-weights}
Algorithm~\ref{alg:local-weights} takes
\(O((1+m_F)\delta^{-3}\log(3n))\) time in the stated word model.
It produces a fractional vertex cover \(q\) whose coordinates are
multiples of \(\delta\), together with weights and an exceptional
set satisfying
\begin{equation}\label{eq:local-bounds}
 0\le h_v\le 1+2\delta,\qquad
 W\le 50K,\qquad |B|\le\delta K,\qquad
 |\operatorname{supp}q|\le \frac{500K}{\delta}.
\end{equation}
Nonnegative grid weights give the first lower bound; the increase
test gives the upper load bound. Summing loads on a small vertex
cover bounds \(W\); the stopping test bounds \(B\); and summing the
loads of positive coordinates bounds the support. For every vertex
outside \(B\),
\begin{equation}\label{eq:local-coordinate-error}
 |q_v-h_v|\le12\delta.
\end{equation}
This inequality bounds the total change made by upward rounding and
the two endpoint replacements. On \(B\) the construction sets
\(q_v=1\); this equality is the exceptional-coordinate assignment.
For every positive-weight edge \(uv\) avoiding \(B\),
\begin{equation}\label{eq:local-tightness}
 |h_u+h_v-1|\le4\delta.
\end{equation}
The inequality follows because such an edge meets neither eligibility
test when the weight adjustment stops.
\end{lemma}

\begin{proof}
We first bound the number of passes and the loads. Define the
potential \(P\) of the edge-weight vector by
\[
 P(w)=\sum_{e\in E(F)}w_e-\frac12\sum_v\frac{\ell_v^2}{b_v}.
\]
This equality defines the potential; the vertex sum may be restricted
to vertices incident to \(F\). Let \(\Delta P\) denote its change
under one grid move. Increasing the weight of \(uv\) gives
\[
 \Delta P
 =\delta(1-h_u-h_v)
       -\frac{\delta^2}{2}\left(\frac1{b_u}+\frac1{b_v}\right)
 >2\delta^2.
\]
The equality expands the two affected squared loads. For the
inequality, use the increase test and the opposite shore factors:
the coefficient of \(\delta^2\) in the subtracted term is
\(1/(1-\tau^2)\), which is less than two under the bias bound.
For a permitted decrease the corresponding calculation is
\[
 \Delta P
 =\delta(h_u+h_v-1)
       -\frac{\delta^2}{2}\left(\frac1{b_u}+\frac1{b_v}\right)
 >2\delta^2.
\]
The equality now expands the squared loads after subtracting one
grid step; the decrease test and the same bound on the quadratic
coefficient give the inequality. Each positive grid weight is at
least one grid step, so a decrease preserves nonnegativity.

Before an increase, both scaled endpoint loads are below one. One
increase changes either scaled load by less than \(2\delta\),
because its shore factor is at least \(1-2^{-17}\). A decrease
lowers both loads. Starting from zero therefore gives the load
bounds in \eqref{eq:local-bounds}, and every unscaled load is less
than two. Take a vertex cover of \(F\) with at most \(24K\)
vertices, for example the endpoints of any maximal matching. Then
\[
 P(w)\le W\le\sum_{v\text{ in the cover}}\ell_v<48K.
\]
The first inequality drops the nonnegative quadratic term. The
second holds because the cover meets every weighted edge, with
double counting only increasing its load sum. The last uses the
cover size and the load bound. The moves in a pass are disjoint,
so their potential increases add. A nonfinal pass raises the
potential by more than \(\delta^3K\). Since the potential starts
at zero, fewer than \(50\delta^{-3}\) such passes are possible.

The endpoints of the final eligible maximal matching form \(B\),
so the stopping test gives its size bound. Every eligible edge
meets \(B\). Consequently, if an edge \(uv\) avoids \(B\), then
\[
 h_u+h_v\ge1-4\delta.
\]
This inequality is the failure of the increase test. If its weight
is positive, failure of the decrease test also gives
\[
 h_u+h_v\le1+4\delta.
\]
This inequality is the complementary upper bound and proves
\eqref{eq:local-tightness}.

We next verify the rounding in step~5. Recall that \(r_v\) is the
value after upward rounding and capping, before the endpoint
replacements. For a nonisolated sample vertex outside \(B\), its
definition is
\[
 r_v=\min\left\{1,\,
          \delta\left\lceil\frac{h_v+4\delta}{\delta}\right\rceil
          \right\}.
\]
The equality restates the upward rounding and the cap in the
algorithm. Before capping, the two coordinates of an edge avoiding
\(B\) sum to at least \(1+4\delta\), by the preceding lower
load-sum bound. Capping a coordinate at one preserves coverage.
If one coordinate is subsequently replaced by zero, its uncapped
rounded value is below \(8\delta\); the other is greater than
\(1-4\delta\), or has already been capped at one. Thus the other
coordinate is replaced by one. The endpoint replacements preserve
coverage as well. Edges meeting \(B\) are covered by the assigned
unit coordinate.

For a coordinate retained between the two cutoffs, upward rounding
changes the scaled load by less than \(5\delta\). If the lower
replacement is made, the intermediate grid value is at most
\(7\delta\), so the original scaled load is at most
\(3\delta\). If the upper replacement is made, the intermediate
grid value is at least \(1-7\delta\), so the original scaled
load is greater than \(1-12\delta\). Its upper bound is already
\(1+2\delta\). These three cases prove
\eqref{eq:local-coordinate-error}. The use of grid values is what
gives the stated constant at the upper cutoff.

Every positive coordinate outside \(B\) has scaled load at least
\(3\delta\). Also,
\[
 \sum_v\ell_v=2W.
\]
This equality counts each weighted edge once at each endpoint.
It follows that
\[
 |\operatorname{supp}q|
 \le |B|+\frac{2W}{3\delta(1-|\tau|)}
 \le\frac{500K}{\delta}.
\]
The first inequality charges a positive coordinate outside \(B\)
at least \(3\delta(1-|\tau|)\) units of unscaled load. The second
substitutes the bounds on \(B\), \(W\), and \(\tau\), using
the small positive grid step. This proves the support bound.

Each pass uses a scan and a greedy maximal matching in a graph
with at most \(m_F\) edges. Dictionaries for nonisolated vertices
cost logarithmic time per operation. The pass bound therefore gives
the claimed running time, including the final rounding scan. The
weights are grid multiples, the shore factors use only the bounded
integer sign sum and the specified rational \(\lambda\), and the
loads remain bounded. Thus all intermediate rational quantities
have \(O(\log n)\)-bit representations. Under the global choices,
the factor \(\delta^{-3}\) is polylogarithmic in \(n\).
\end{proof}

\subsection{Threshold rounding and its sign}
\label{subsec:threshold-rounding}

The fractional cover is now fixed. Let \(D_i\) be the vertex set
deleted at this level. The fresh rounding choice also assigns the
sign \(Z_i\), which changes the factors used by descendants.
There are two branches: a uniform threshold supplies the signed
covariance, and an occasional rounding at one half handles
coordinates close to zero or one.

\begin{algorithm}{Round a sample cover and record a sign}
\label{alg:round-cover}
\textbf{Input.} The grid-valued fractional cover \(q\), the shore
partition \(L,R\), the preceding sign sum \(X_{i-1}\), and the
branch probability \(\beta\).
\textbf{Output.} A vertex cover \(D_i\) of the sample, a sign
\(Z_i\), and the new sign sum \(X_i\).
\begin{enumerate}
\item With probability \(1-\beta\), choose \(\theta\) uniformly
      from the midpoints of the consecutive grid intervals of
      \([0,1]\). Select a left vertex when its cover coordinate is
      at least \(\theta\), and a right vertex when its coordinate
      is at least \(1-\theta\). Give \(Z_i\) value positive one
      for a threshold in the lower half of the interval and
      negative one for a threshold in the upper half.
\item With probability \(\beta\), select every vertex whose cover
      coordinate is at least one half and give \(Z_i\) value zero.
\item Let \(D_i\) be the selected set, and put
      \[
       X_i=X_{i-1}+Z_i.
      \]
      This equality updates the accumulated sign by the current
      level's sign. Return \(D_i,Z_i,X_i\).
\end{enumerate}
\end{algorithm}

For a vertex \(v\), let \(I_{iv}\) be the indicator that the
rounding selects it, and let \(\epsilon_v\) be positive one on
the left shore and negative one on the right shore. Write
\(\mathbb E_{\mathrm{mid}}\) for expectation over the uniform
midpoint in the first branch, with the cover and all prior choices
fixed.

\begin{lemma}\label{lem:threshold-laws}
Either branch of Algorithm~\ref{alg:round-cover} returns a vertex
cover of the sample contained in \(\operatorname{supp}q\). On the
midpoint branch,
\begin{equation}\label{eq:threshold-laws}
 \mathbb E_{\mathrm{mid}} I_{iv}=q_v,\qquad
 \mathbb E_{\mathrm{mid}}[Z_iI_{iv}]
       =\epsilon_v\min\{q_v,1-q_v\}.
\end{equation}
The first equality counts the grid intervals selected by a
coordinate; the second subtracts the selected intervals in the
upper half from those in the lower half. Averaging both branches,
the fresh sign has conditional mean zero. A vertex's deletion
probability is at most twice its cover coordinate.
\end{lemma}

\begin{proof}
For a sample edge with left endpoint \(u\) and right endpoint
\(v\), failure to select either endpoint on the midpoint branch
would give
\[
 q_u+q_v<\theta+(1-\theta)=1.
\]
The inequality adds the two failed selection tests; the equality
cancels the complementary thresholds. This contradicts the
fractional cover constraint. On the other branch, failure at both
endpoints would put both coordinates below one half, again
contradicting that constraint. All thresholds on both shores are
positive, so no zero coordinate is selected; this proves containment
in the support.

The coordinates are grid multiples and the thresholds are grid
midpoints. Exactly a \(q_v\) fraction of the thresholds therefore
select \(v\), on either shore. For a left coordinate below one
half, all selected thresholds have positive sign; above one half,
the positive contribution is one half and the negative contribution
is the excess beyond one half. Their difference is the smaller of
the coordinate and its complement. On the right shore the selected
interval is a suffix, which reverses this sign. This proves both
identities in \eqref{eq:threshold-laws}. The midpoint grid has
equally many thresholds in the two halves, and the deterministic
branch has sign zero, proving the conditional mean statement.

On the midpoint branch the selection probability is exactly the
coordinate. On the deterministic branch the selection indicator
is bounded by twice the coordinate: a selected coordinate is at
least one half, while an unselected indicator is zero. Mixing the
branches preserves that upper bound.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{minipage}{.91\linewidth}\small
Here \(u\) is an example left vertex and \(v\) an example right
vertex, with cover coordinates \(q_u\) and \(q_v\). The horizontal
coordinate is the midpoint threshold \(\theta\). The drawing
places \(q_u\) above one half and \(q_v\) below one half to
illustrate the two signed contributions.
\end{minipage}
\medskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
 \fill[blue!10] (0,.65) rectangle (3,1.1);
 \fill[orange!12] (3,.65) rectangle (6,1.1);
 \node at (1.5,.875) {sign \(+1\)};
 \node at (4.5,.875) {sign \(-1\)};
 \draw (0,.55)--(6,.55);
 \foreach \x in {0,3,6}{\draw (\x,.48)--(\x,.62);}
 \node[below] at (0,.45) {\(0\)};
 \node[below] at (3,.45) {\(1/2\)};
 \node[below] at (6,.45) {\(1\)};
 \node[anchor=east] at (-.12,-.35) {left \(u\)};
 \draw[gray!55] (0,-.35)--(6,-.35);
 \draw[blue!65!black,line width=5pt] (0,-.35)--(4.35,-.35);
 \draw (4.35,-.47)--(4.35,-.23);
 \node[below] at (4.35,-.49) {\(q_u\)};
 \node[anchor=east] at (-.12,-1.15) {right \(v\)};
 \draw[gray!55] (0,-1.15)--(6,-1.15);
 \draw[orange!75!black,line width=5pt] (3.7,-1.15)--(6,-1.15);
 \draw (3.7,-1.27)--(3.7,-1.03);
 \node[below] at (3.7,-1.29) {\(1-q_v\)};
 \draw[dashed,gray!65] (3,.45)--(3,-1.35);
\end{tikzpicture}
\caption{The thick intervals are the thresholds that select each
vertex. Their lengths give the deletion probabilities. Subtracting
the selected negative-sign length from the positive-sign length
gives the second identity in Lemma~\ref{lem:threshold-laws}. The
shore sign reverses the suffix contribution, so both shores supply
the same nonnegative covariance in the local inequality.}
\label{fig:threshold-rounding}
\end{figure}

\subsection{The local compensation inequality}
\label{subsec:local-compensation}

We next compare the deleted vertices in two disjoint sets. Let
\(\nu\) be a positive integer that will be the current matching
number in the application, and assume
\[
 K\le\nu\le4K.
\]
These inequalities specify the qualifying range of the scale.
Let \(C\) be a set with at most \(\nu\) vertices that covers all
but at most \(\delta K\) sample edges. Let \(O\) be a disjoint set
with at most \(2\nu\) vertices. Extend all sample loads and cover
coordinates by zero outside the sample. For the current rounding,
define the deleted cover count \(B_i^C\), the deleted outside
count \(N_i\), their difference \(d_i\), and the shore imbalance
\(A_i\) by
\begin{equation}\label{eq:local-counts}
 \begin{split}
 B_i^C&=|C\cap D_i|,\qquad N_i=|O\cap D_i|,\qquad
 d_i=B_i^C-N_i,\\
 A_i&=|C\cap L\cap D_i|-|C\cap R\cap D_i|.
 \end{split}
\end{equation}
The first two equalities count the deleted vertices of the two
sets; the third takes their difference; the fourth subtracts the
right-shore cover count from the left-shore cover count. The
superscript in \(B_i^C\) distinguishes this count from the
exceptional set \(B\) of Lemma~\ref{lem:local-weights}.

Let \(\mathbb E_i\) average only the fresh branch and threshold
choices, after fixing the sample, its weights, and the preceding
signs. The next lemma is a pointwise statement for every admissible
fixed pair \(C,O\). Later we will apply it to sets selected after
observing all paths. Simultaneous coordinate estimates will justify
that substitution; it does not amount to conditioning the fresh
rounding on the selected sets.

\begin{lemma}\label{lem:local-compensation}
Under the preceding assumptions,
\begin{equation}\label{eq:local-compensation}
 \mathbb E_i[d_i+\lambda X_iA_i]
 \ge \left(\frac\beta2-\lambda^2X_{i-1}^2\right)W
          -500\delta\nu.
\end{equation}
The positive term comes from mixing the signed covariance with the
gain from the deterministic branch; the quadratic term bounds the residual cost
of the opposite shore factors. The coordinate and missed-edge
errors give the final term. In addition,
\begin{equation}\label{eq:local-mass-bounds}
 \mathbb E_iB_i^C\ge\frac W2-50\delta\nu,
 \qquad
 \mathbb E_iN_i\le6W+50\delta\nu.
\end{equation}
The first inequality charges sample weight to its cover endpoints;
the second bounds deletion probabilities by twice the cover
coordinates and then sums the corresponding loads.
\end{lemma}

\begin{proof}
Define the total intermediate cover mass \(V_C\) by
\[
 V_C=\sum_{v\in C}\min\{q_v,1-q_v\}.
\]
This equality sums the smaller of each cover coordinate and its
complement. Coordinates near the ends of the unit interval make
little contribution to this quantity. The midpoint branch gains
from the remaining coordinates, while the deterministic branch
handles coordinates near zero or one.

\paragraph{The midpoint branch.}
Recall the shore sign \(\epsilon_v\) from
Lemma~\ref{lem:threshold-laws}. Replacing the deletion probability
\(q_v\) by its scaled load \(h_v\) gives
\begin{equation}\label{eq:midpoint-load-error}
 \left|
 \mathbb E_{\mathrm{mid}}[d_i+2\tau A_i]
 -\left(\sum_{v\in C}(1+2\tau\epsilon_v)h_v
              -\sum_{v\in O}h_v\right)
 \right|\le60\delta\nu.
\end{equation}
The inequality uses the exact deletion probabilities from
Lemma~\ref{lem:threshold-laws}, the \(12\delta\) coordinate error
off \(B\), the size bounds on \(C,O,B\), and the uniform load
bound on \(B\). The cover coefficients have magnitude less than
\(1.1\), so these contributions fit within the displayed error.

Charge the load expression along the weighted edges. If an edge is
covered only at its left endpoint, its contribution is at least
\[
 w_e\left(\frac{1+2\tau}{1+\tau}-\frac1{1-\tau}\right)
 =-\frac{2\tau^2}{1-\tau^2}w_e.
\]
The equality puts the two fractions over their common denominator.
The subtracted term allows the other endpoint to belong to \(O\),
which is the least favorable choice. Covering only the right
endpoint gives the same expression after reversing the sign of
\(\tau\). An edge covered at both endpoints contributes
positively because \(C\) and \(O\) are disjoint. Each of the at
most \(\delta K\) uncovered edges has weight below two, so their
total adverse contribution is absorbed by another
\(20\delta\nu\).

The sign-sum update and the definition of the bias give
\[
 \lambda X_iA_i=2\tau A_i+\lambda Z_iA_i.
\]
This equality substitutes the current sign into the accumulated
sum. By the signed threshold identity, the expectation of the last
term is \(\lambda V_C\). Consequently,
\begin{equation}\label{eq:midpoint-branch-gain}
 \mathbb E_{\mathrm{mid}}[d_i+\lambda X_iA_i]
 \ge-3\tau^2W+\lambda V_C-80\delta\nu.
\end{equation}
The inequality combines the coordinate error, the edge charges,
and the signed covariance; the bias bound makes
\(2/(1-\tau^2)\) less than three.

\paragraph{The deterministic branch.}
Let \(C_+\) be the vertices of \(C\) selected on this branch.
Because \(C\) misses at most \(\delta K\) sample edges,
\[
 \sum_{v\in C}\ell_v\ge W-2\delta K.
\]
The inequality charges every covered edge to an endpoint of
\(C\), and discards at most \(\delta K\) edges of weight below
two. Dividing by the largest shore factor and replacing scaled
loads by cover coordinates gives
\begin{equation}\label{eq:half-cover-count}
 |C_+|\ge\frac{W}{1+|\tau|}-V_C-20\delta\nu.
\end{equation}
For this inequality, a coordinate below one half contributes to
\(V_C\), while a coordinate at least one half is bounded by its
unit contribution to \(|C_+|\) plus its contribution to \(V_C\).
The rounding and missed-edge errors fit within the displayed
\(20\delta\nu\).

Consider a selected vertex \(v\) of \(O\) outside \(B\). Its
cover coordinate is at least one half, so
\[
 \ell_v\ge0.4.
\]
The inequality follows from the coordinate error, the lower shore
factor, and the specified small values of \(\delta\) and
\(|\tau|\). Except for uncovered edges and edges meeting \(B\),
every positive-weight edge from \(v\) has its other endpoint
\(u\) in \(C\) outside \(B\). For such an endpoint,
\[
 h_u\le\frac12+16\delta,\qquad
 q_u\le\frac12+28\delta.
\]
The first inequality subtracts the lower bound on the selected
vertex's scaled load from the approximate tightness bound. The
second adds the coordinate-rounding error. It follows that
\[
 h_u\le\min\{q_u,1-q_u\}+68\delta.
\]
For a coordinate at most one half, the inequality uses the
\(12\delta\) rounding error. Above one half, its excess over
one half is at most \(28\delta\); changing from the coordinate
to its complement costs twice that excess, in addition to the
rounding error.

We now sum the loads of selected vertices of \(O\) outside
\(B\). Each good weighted incidence is charged at most once to
a load on \(C\). An uncovered edge may be counted at both
endpoints of \(O\); these incidences have total weight at most
\(4\delta K\). Incidences whose other endpoint lies in \(B\)
have total weight at most \(2\delta K\), by the load bound on
that set. Thus
\[
 0.4\,|(O\cap D_i)\setminus B|
 \le(1+|\tau|)(V_C+68\delta\nu)+6\delta K.
\]
The inequality uses the lower load per selected vertex on the
left, the preceding bound on each good cover endpoint on the
right, and the explicit bad-incidence bound. Dividing and adding
the selected vertices of \(B\) gives
\begin{equation}\label{eq:half-outside-count}
 N_i\le4V_C+220\delta\nu.
\end{equation}
This inequality uses the bias bound, the size of \(B\), and
the qualifying-scale comparison between \(K\) and \(\nu\);
the constants leave slack after the division by \(0.4\).

The deterministic branch has sign zero. Consequently,
\begin{equation}\label{eq:half-branch-gain}
 d_i+\lambda X_iA_i
 \ge(1-2|\tau|)|C_+|-N_i
 \ge0.9W-6V_C-260\delta\nu.
\end{equation}
The first inequality bounds the magnitude of the signed shore
count by \(|C_+|\). The second substitutes
\eqref{eq:half-cover-count} and \eqref{eq:half-outside-count}
and uses the small bias.

\paragraph{Mixing the branches.}
Combine \eqref{eq:midpoint-branch-gain} and
\eqref{eq:half-branch-gain} with their branch probabilities. The
coefficient of the intermediate cover mass is positive:
\[
 (1-\beta)\lambda-6\beta>0.
\]
This inequality follows from the choice of \(\beta\) as one
sixteenth of \(\lambda\) and the specified small value of
\(\lambda\). The coefficient of the total edge weight satisfies
\[
 0.9\beta-3(1-\beta)\tau^2
 \ge\frac\beta2-\lambda^2X_{i-1}^2.
\]
To verify the inequality, replace \(\lambda X_{i-1}\) by twice
the bias. The difference between the left and right sides is
the sum of \(0.4\beta\) and \((1+3\beta)\tau^2\), both
nonnegative. The mixed error is at most \(500\delta\nu\).
Discarding the nonnegative intermediate-mass term proves
\eqref{eq:local-compensation}.

\paragraph{The two mass estimates.}
The midpoint branch alone gives
\[
 \mathbb E_iB_i^C
 \ge(1-\beta)\sum_{v\in C}q_v
 \ge\frac W2-50\delta\nu.
\]
The first inequality discards the nonnegative contribution of
the deterministic branch. The second uses the total load on
\(C\), converts loads to cover coordinates as above, and uses
the fact that the retained midpoint probability and the inverse
shore factor together exceed one half.

For the outside count,
\[
 \mathbb E_iN_i
 \le2\sum_{v\in O}q_v
 \le\frac{4W}{1-|\tau|}+50\delta\nu
 \le6W+50\delta\nu.
\]
The first inequality is the deletion-probability bound in
Lemma~\ref{lem:threshold-laws}. For the second, the coordinates
outside \(B\) contribute at most \(24\delta\nu\) of error,
and those in \(B\) at most \(\delta K\); the total load on
\(O\) is at most twice the total edge weight. The third uses
the bias bound. These are the two inequalities in
\eqref{eq:local-mass-bounds}.
\end{proof}

\section{Maintaining the sampled hierarchy under physical updates}
\label{sec:hierarchy}

The local operation becomes useful dynamically when its removed vertex
set remains fixed for a controlled interval. We sample a level only
when it is created, retain its surviving sample edges, and rebuild it
according to a clock that counts updates to the original graph. This
clock has two roles. It limits the number of sampled edges that can
disappear, and it prevents the current level's lifetime from revealing
information about its own rounding choice. The second role is needed
when we analyze the current hierarchy at an arbitrary fixed snapshot.

\subsection{Scales, repetitions, and the state of a level}
\label{subsec:hierarchy-state}

We use the graph parameters and the quantities \(R_0,D,\lambda,\beta,
\delta\) fixed in the preliminaries. Let \(A'\) and \(A\) be positive
integer constants for, respectively, concentration across independent
copies and the sampling events at all level creations. Their choices
are
\begin{equation}\label{eq:failure-constants}
 A'=64\bigl(\lceil c\rceil+\lceil h\rceil+30\bigr),\qquad
 A=4096\bigl(\lceil c\rceil+\lceil h\rceil+
          \lceil\log_2(A'+1)\rceil+300\bigr).
\end{equation}
The first equality allocates the error probability for the coordinate
estimates used later. The second allocates the error probability for
all sample creations; it is chosen after \(A'\), so there is no
circular parameter choice. Subsection~\ref{subsec:physical-probability}
verifies the sampling budget, and the analysis of the retained graph verifies the
coordinate budget.

Let \(K_0\) be the cutoff for small matching sizes. For a dyadic scale
\(K\), let \(s\) be its sample size, and let \(r\) be the number of
independent maintained copies at that scale. Set
\begin{equation}\label{eq:hierarchy-parameters}
 K_0=\left\lceil\frac{A R_0}{\delta}\right\rceil,
 \qquad
 s=\left\lceil\frac{A R_0^2K}{\delta}\right\rceil,
 \qquad
 r=\left\lceil A'D^4\delta^{-2}R_0\right\rceil.
\end{equation}
The first equality makes the permitted number of sample
deletions large enough for a simultaneous tail bound. The second sets
the number of sampled edges needed to force shrinkage. The third sets
the repetition count for the empirical coordinate estimates. These
are exact rational expressions rounded to integers. Using the integral
parameter \(R_0\) also supplies the natural-logarithm factors needed
in the tail bounds, because
\[
 R_0\ge\log(3n).
\]
The inequality follows from the definition of \(R_0\) using a
base-two logarithm, which is at least the natural logarithm here.

Maintain these \(r\) copies at every integral power of two from
\(K_0\) through \(n\). These are the \emph{large scales}. If this
range is empty, there are no large-scale copies. Every large scale
runs throughout the update sequence, including times when it does not
approximate the current optimum. Choosing a scale for output never
changes which copies are maintained or which random choices they make.

Each copy is a path of levels. A level has a fixed vertex set \(V\),
consisting of the vertices not removed by its ancestors. Let \(J\)
denote the current graph induced on \(V\), and let \(m\) denote the
number of edges of this graph when the level is created. The set
\(V\) stays fixed until an ancestor is rebuilt. The level's own
rounding produces the removed set \(D_i\) and sign \(Z_i\) of the
local construction; its child uses the vertices of \(V\) outside
\(D_i\). The index \(i\) counts rounded levels from the root.
The preceding sign sum is \(X_{i-1}\), as in the local construction.

Let \(t_{\mathrm b}\) be the physical update index at which the level
is created. A nonterminal level has a lifetime \(Q(m)\), defined by
\begin{equation}\label{eq:physical-lifetime}
 Q(m)=\left\lfloor\frac{\delta K m}{16s}\right\rfloor.
\end{equation}
This equality defines the number of updates to the original graph
allowed before rebuilding the level. Its deadline is
\(t_{\mathrm b}+Q(m)\), whether or not those physical updates change
the level's induced graph. A descendant rebuild never changes this
deadline.

A level is \emph{terminal} when its edge count at creation is at most
\(2s\). It then reports all its current induced edges and is rebuilt
when that count first exceeds \(4s\). A nonterminal level samples
exactly \(s\) edges uniformly without replacement from its birth
graph. The corresponding sample graph is denoted by \(F\). It reports
a sampled edge only until that edge's first physical deletion after
the level was created. Reinsertion subsequently updates the induced
graph but does not restore the edge's sampled contribution.

\begin{algorithm}{Build a hierarchy on a fixed vertex set}
\label{alg:build-hierarchy}
\textbf{Input.} A current induced graph \(J\), its fixed vertex set
\(V\), the scale \(K\), the physical creation index
\(t_{\mathrm b}\), the level index \(i\), and the preceding sign sum
\(X_{i-1}\).
\textbf{Output.} A level and its descendants, with their reported
edges and future rebuilding rules.
\begin{enumerate}
\item Record the current number \(m\) of edges. If it is at most
      \(2s\), make this a terminal level, report all its current
      edges, and return. This is the terminal-size test.
\item Otherwise set the deadline using \eqref{eq:physical-lifetime}.
      If \(i\) exceeds \(D\), keep the induced graph as a stopped
      level until that deadline, report no edges, and return. This
      is the deterministic depth cutoff.
\item Take a uniform sample graph \(F\) with \(s\) edges, and find
      a greedy maximal matching in \(F\). If that matching has more
      than \(6K\) edges, mark the level inactive until its deadline,
      report no edges, and return. This is the local matching-size
      test; when it passes, the endpoints certify the hypothesis of
      Lemma~\ref{lem:local-weights}.
\item Apply Algorithm~\ref{alg:local-weights}, with the shore
      factors determined by \(X_{i-1}\). Apply
      Algorithm~\ref{alg:round-cover} to obtain \(D_i\) and
      \(Z_i\). Freeze these choices for this level's lifetime, and
      set
      \[
       X_i=X_{i-1}+Z_i.
      \]
      This equality appends the new sign to the current path's sum.
      Report each sampled edge until its first subsequent deletion.
\item Form the child graph induced on the vertices of \(V\) outside
      \(D_i\). If its edge count exceeds \(m/(2R_0)\), stop the
      branch for this lifetime. This is the shrinkage test. Keep the
      current level's sample, removed set, and already drawn sign.
\item Otherwise call this algorithm on the child graph, with level
      index \(i+1\), preceding sum \(X_i\), and the same physical
      creation index \(t_{\mathrm b}\).
\end{enumerate}
\end{algorithm}

The root is built on the full graph with the empty preceding sign
sum. A terminal, an inactive level, and a stopped branch have no
further rounded levels. For mathematical analysis, their remaining
signs and removal indicators are zero. In particular a failed
shrinkage test does not erase the sign drawn in step~4. This convention
keeps the next sign centered before the next rounding, even on
unsuccessful histories.

For a scale \(K\), let \(H_K\) be the graph formed by the union of
the reported edges of its \(r\) copies. Multiplicity is useful for
storing the lists, but does not change this union graph. There are at
most \(D\) sampled levels and one terminal in a copy. At every
completed physical update,
\begin{equation}\label{eq:reported-volume}
 \text{number of reported edges with multiplicity}
       \ \le\ r(D+4)s.
\end{equation}
The inequality counts at most \(s\) live sample edges at each of the
\(D\) rounded levels and at most \(4s\) terminal edges in each
copy. Inactive and stopped levels report nothing. The bound holds on
every random outcome.

\subsection{Physical edits and the fixed removed sets}
\label{subsec:physical-updates}

At each level store the induced edge list, adjacency dictionaries for
its nonisolated vertices, and its frozen removed labels. At a sampled
level also store the sample list, a live flag for each sampled edge,
and a dictionary locating that flag from the physical edge. A first
deletion clears the flag; a later insertion leaves it cleared. All
lists and dictionaries use vertex identifiers from the original
graph. A child graph can be constructed by scanning its parent's
current edge list and testing the two removed labels.

It is unnecessary to scan every vertex when constructing an induced
graph. Edges generate the nonisolated records, and the removed labels
come from the sampled vertices. Isolated vertices still belong to the
appropriate fixed vertex set mathematically; their membership is
determined by the ancestor labels when a future edge arrives.

\begin{algorithm}{Process one physical update in every maintained copy}
\label{alg:update-hierarchy}
\textbf{Input.} One insertion or deletion in the physical graph and
its new physical update index \(t\).
\textbf{Output.} The updated hierarchy and reported-edge lists for
each copy at each large scale.
\begin{enumerate}
\item Visit the current path from its root downwards. At each visited
      level, apply the edge update to its induced graph if both
      endpoints belong to the level's fixed vertex set. On a
      physical deletion, clear the sampled-edge flag if it is still
      live there.
\item Regardless of whether the edge changed this induced graph,
      test its rebuilding rule: a nonterminal level reaches its
      deadline, or a terminal graph first has more than \(4s\)
      edges. These are the expiration and overflow tests.
\item At the first level requiring a rebuild, discard its old
      descendants and its old sampled state. Reapply
      Algorithm~\ref{alg:build-hierarchy} on this level's current
      induced graph, using the current physical index \(t\), its
      unchanged fixed vertex set, and its ancestors' unchanged sign
      sum. Stop this copy's update traversal. The newly built
      descendants already use the updated graph, so the same edge
      edit must not be applied to them again.
\item If the level is not rebuilt, continue to its child. When an
      ancestor's removed set filters out the physical edge, this
      continuation carries no edge change but still checks every
      remaining deadline. If there is no child, finish this copy.
\end{enumerate}
\end{algorithm}

The physical clock advances once for the original update, not once
per induced-graph operation. Algorithm~\ref{alg:update-hierarchy}
uses the same physical index in every copy. Its top-down traversal
also gives ancestor rebuilding precedence when several deadlines
coincide.

For a sample edge \(e\) at level \(i\),
Figure~\ref{fig:sample-lifetime} distinguishes the edge's reported
lifetime from the lifetime of the removed vertex set. This distinction
is essential under deletions followed by reinsertions.

\begin{figure}[tb]
\centering
Consider a sampled edge \(e\) at a nonterminal level \(i\).
\par\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 every node/.style={font=\small,align=center}]
 \draw[->] (0,0)--(10.4,0) node[right]{physical time};
 \foreach \x in {0.5,3.5,6.2,9.5}
    \draw (\x,-.08)--(\x,.08);
 \node[above] at (.5,.13) {create\\level};
 \node[above] at (3.5,.13) {delete\\\(e\)};
 \node[above] at (6.2,.13) {reinsert\\\(e\)};
 \node[above] at (9.5,.13) {rebuild\\level};
 \draw[very thick,blue!55!black] (.5,-.68)--(3.5,-.68);
 \draw[dashed] (3.5,-.68)--(9.5,-.68);
 \node[below] at (5,-.72)
   {The sample reports \(e\) only before its first deletion.};
 \draw[very thick] (.5,-1.65)--(9.5,-1.65);
 \node[below] at (5,-1.70)
   {The removed set \(D_i\) stays fixed until rebuilding.};
\end{tikzpicture}
\caption{Two distinct lifetimes. Reinsertion updates the induced
graph but does not restore a deleted sample contribution. Physical
updates outside the induced graph still advance its deadline. An
ancestor rebuild can end both lifetimes earlier.}
\label{fig:sample-lifetime}
\end{figure}

\subsection{The simultaneous sampling event}
\label{subsec:physical-probability}

We first record bounds on the lifetime that hold deterministically.
At a nonterminal creation of a large scale,
\[
 \frac{\delta K m}{16s}
   >\frac{\delta K}{8}
   \ge\frac{A\log(3n)}8
   \ge2.
\]
The first inequality is the nonterminal-size test. The second uses
the large-scale cutoff in \eqref{eq:hierarchy-parameters} and the
lower bound of \(\log(3n)\) on \(R_0\). The third
uses the choice of \(A\) in \eqref{eq:failure-constants} and the
assumption that there are at least two vertices. Consequently,
\begin{equation}\label{eq:lifetime-comparison}
 \frac{\delta K m}{32s}\le Q(m)
       \le\frac{\delta K m}{16s}
       \le\frac{m}{2R_0}\le\frac m8.
\end{equation}
The first inequality uses that the floor of a real number at least
two is at least half that number. The second removes the floor. For
the third, substitute the lower bound on \(s\) in
\eqref{eq:hierarchy-parameters}, and use that \(\delta\) is at most
one while \(A\) is at least one. The fourth uses the lower
bound of four on \(R_0\).

Let \(\mathcal E_{\mathrm{phys}}\) be the event that every shrinkage
test succeeds and every live sampled level has at most \(\delta K\)
sampled edges deleted since its creation, simultaneously over the
prescribed input sequence, all scales, and all copies.

\begin{lemma}\label{lem:physical-events}
The event \(\mathcal E_{\mathrm{phys}}\) satisfies
\begin{equation}\label{eq:physical-probability}
 \Pr(\mathcal E_{\mathrm{phys}})\ge1-n^{-(c+2)}.
\end{equation}
The inequality follows from the two conditional tail estimates and
the creation count proved below. On this event, every copy at a
snapshot whose scale obeys
\[
 K\le\nu(G_t)\le4K
\]
ends in a terminal graph after at most \(D\) rounded levels.
The lower bound assumes that the scale does not exceed the optimum.
The upper bound assumes that the optimum is at most four times the
scale. Together these are the qualifying-scale assumptions for this
conclusion.
\end{lemma}

\begin{proof}
Fix one level creation and condition on the history before its fresh
sample. Its birth graph and its number \(m\) of edges are then fixed.
Consider any fixed vertex set of size at most \(500K/\delta\) that
leaves more than \(m/(2R_0)\) birth edges uncovered. The probability
that it nevertheless covers the entire uniform sample is at most
\[
 \left(1-\frac1{2R_0}\right)^s
       \le \exp\!\left(-\frac{s}{2R_0}\right).
\]
Sampling without replacement only decreases the successive chances
of avoiding a fixed set of uncovered edges, which gives the first
expression as an upper bound. The inequality then uses the
elementary bound of an exponential on a product of identical factors.
The number of candidate vertex sets is at most
\((2n)^{500K/\delta+1}\): summing over their possible sizes gives
this bound even when the size cutoff exceeds \(n\). Therefore the
conditional probability that any such set covers the sample is at
most
\begin{equation}\label{eq:shrink-tail}
 (2n)^{500K/\delta+1}
       \exp\!\left(-\frac{s}{2R_0}\right)
 \le \exp\!\left(-\left(\frac A2-501\right)
                          \frac K\delta\log(3n)\right)
 \le n^{-A/4}.
\end{equation}
For the first inequality, use the lower bound on \(s\) and the
lower bound of \(\log(3n)\) on \(R_0\), bound
\(\log(2n)\) by \(\log(3n)\), and absorb the additional one in
the exponent using that \(K/\delta\) is at least one. For the second,
the choice of \(A\) gives \(A/2-501\) at least \(A/4\), and the
remaining factor \(K/\delta\) is again at least one. Whenever the
local routine is invoked, its rounded cover is one of these candidate
sets, by Lemmas~\ref{lem:local-weights} and
\ref{lem:threshold-laws}. A failed shrinkage test therefore implies
the event bounded in \eqref{eq:shrink-tail}. No conditioning on the
outcome of the local matching-size test is needed.

For the deletion estimate, let \(S_{\mathrm{del}}\) be the set of
birth edges that are deleted at least once in the next \(Q(m)\)
physical updates, or before the prescribed sequence ends. The fixed
oblivious input and the conditioned creation history determine this
set before the fresh sample is exposed. Its size is at most \(Q(m)\),
because each physical update deletes at most one edge. The expected
sample intersection is at most
\[
 \frac{sQ(m)}m\le\frac{\delta K}{16}.
\]
The inequality substitutes the upper bound on the lifetime from
\eqref{eq:physical-lifetime}. A subset union bound for sampling
without replacement consequently bounds the probability of more
than \(\delta K\) sampled deletions by
\begin{equation}\label{eq:death-tail}
 \left(\frac e{16}\right)^{\delta K}
       \le \exp\!\bigl(-A\log(3n)\log(16/e)\bigr)
       \le n^{-A}.
\end{equation}
The first inequality uses the large-scale cutoff and again bounds
\(R_0\) below by \(\log(3n)\). The second uses
that \(\log(16/e)\) is greater than one. Rounding the integer
deletion threshold upward only strengthens this bound. If an ancestor
rebuilds earlier, the level has fewer opportunities to lose a sample
edge, so the same estimate applies.

For completeness, we bound the number of creations without assuming
any successful sample. If there is no large scale, the event is
vacuous. Otherwise the cutoff is at most \(n\), so
\[
 \delta^{-1}\le\frac{n}{A R_0}\le n.
\]
The first inequality rearranges the cutoff bound in
\eqref{eq:hierarchy-parameters}. The second uses that
\(A R_0\) is at least one. The choice of \(A\) also forces
\(n\) to be at least sixteen in this nonvacuous case. Therefore
\begin{equation}\label{eq:coarse-parameter-bounds}
 D+1\le10+\log_2(n+1)\le n,\qquad R_0\le n.
\end{equation}
The first inequality uses the definition of \(D\), rounding its
logarithm upward, and the lower bound of four on \(R_0\). The
second holds for every integer \(n\) at least sixteen. The last
inequality follows from the definition of \(R_0\) and the elementary
base-two logarithm bound on this same domain. Hence
\begin{equation}\label{eq:coarse-copy-bound}
 r\le(A'+1)n^7.
\end{equation}
This inequality substitutes the bounds on \(D\), \(\delta^{-1}\),
and \(R_0\) into the definition of \(r\); the additional
one absorbs its ceiling.
There are at most \(n\) dyadic scales. Each copy creates at most
\(D+1\) levels initially and after any one physical update, because
the first rebuilding level replaces a single path of descendants.
It follows that the total number of creations is at most
\begin{equation}\label{eq:birth-count}
 2(A'+1)n^{h+9}.
\end{equation}
This expression multiplies the copy bound by the scale count, the
depth bound, and the bound of \(2n^h\) on the number of snapshots
including initialization. This is a creation-count estimate, not an
update-time exponent.

Apply the two conditional tail bounds at each successive creation.
Their validity under every prior history permits a union bound even
though creation histories are random. The total failure probability
is at most
\begin{equation}\label{eq:physical-union-bound}
 4(A'+1)n^{h+9-A/4}\le n^{-(c+2)}.
\end{equation}
The first expression sums \eqref{eq:shrink-tail} and
\eqref{eq:death-tail} over \eqref{eq:birth-count}. For the inequality,
use the choice of \(A\) in \eqref{eq:failure-constants}; the term
containing \(\log_2(A'+1)\) absorbs the multiplicative factor, and
the remaining terms have more than the required margin for the
exponents \(c,h\) and the constant \(9\). This proves
\eqref{eq:physical-probability}.

We next prove the claimed form of the current path on this event.
When a child is first built, the shrinkage test bounds its edge count
by \(m/(2R_0)\). During its parent's life, at most \(Q(m)\)
physical insertions can add edges to that fixed induced graph.
Thus every child creation while this parent remains live has edge
count at most
\[
 \frac{m}{2R_0}+Q(m)\le\frac m{R_0}.
\]
The inequality uses \eqref{eq:lifetime-comparison}. Repeating this
bound down the current path gives geometric decay from a root with
fewer than \(n^2\) edges. The definition of \(D\) leaves more than
enough levels for this bound to fall below one, so a terminal graph
is reached before the nonterminal depth cutoff.

Finally, suppose a qualifying current path contained an inactive
level. The matching found in its birth sample would still have more
than
\[
 6K-\delta K>4K
\]
live edges. The inequality uses that \(\delta\) is less than two;
at most \(\delta K\) sample edges were deleted on the physical
event. These surviving edges form a matching in the current physical
graph, contradicting the upper qualifying-scale bound. Thus the
path cannot be inactive. Shrinkage failures are excluded by the
event, so its final level is terminal, as claimed.
\end{proof}

\subsection{The distribution of the current path}
\label{subsec:current-exposure}

The preceding lemma controls the useful outcomes of the sampling.
We now establish the distributional statement used for concentration.
It must be proved on the original probability space, before imposing
the successful-sampling event.

\begin{lemma}\label{lem:current-exposure}
Fix the oblivious physical input sequence, a large scale, and a
physical snapshot independently of the random tapes. The current
path can be exposed from its root downward so that each rounded
level has the fresh rounding law of Lemma~\ref{lem:threshold-laws},
conditional on all information exposed before its rounding.
Consequently its padded sign sums \(X_0,\ldots,X_D\) form a
martingale, with increments of magnitude at most one. The current
paths in distinct maintained copies are independent. These claims
hold without conditioning on \(\mathcal E_{\mathrm{phys}}\).
\end{lemma}

\begin{proof}
The root always has the original vertex set. Its sequence of creation
times is determined by the fixed physical edge sequence and the
terminal-overflow or nonterminal-lifetime rule. None of these rules
depends on a root sample or rounding. Thus its current creation time
and birth graph can be located before exposing the random choices
at that creation.

Expose the current root sample and, if the local matching-size test
passes, its weights and rounding. Given this information, its removed
set and its contribution to the sign sum are fixed. Until this root
is rebuilt, the child's host stream is the restriction of the fixed
physical input to the child's now fixed vertex set. The child's
creation times are determined by that induced stream and the same
clock rules. In particular, locating its current creation does not
require any of that child's own samples or signs. Expose the sample
and rounding at that creation next.

Continue recursively down the path. A failed shrinkage test may
depend on the sign just exposed, but that sign is retained, and the
future increments are simply zero. The same zero continuation applies
after a terminal, an inactive level, or the depth cutoff. Before each
remaining nonzero increment is drawn, the threshold law gives zero
conditional mean. Hence, for the filtration generated by this
exposure,
\begin{equation}\label{eq:current-martingale}
 \mathbb E[X_i-X_{i-1}\mid\text{previous exposure}]=0,
       \qquad |X_i-X_{i-1}|\le1.
\end{equation}
The equality is the centered-sign conclusion of
Lemma~\ref{lem:threshold-laws}, or the zero continuation after a
stop. The inequality follows from the three possible sign values.
Discarded histories can be exposed separately; the argument does not
select a current creation according to its own random choices.
Finally every copy uses an independent random tape, and all their
physical inputs are fixed. Their current paths are therefore
independent functions of independent tapes. No successful-sampling
event was used in this argument.
\end{proof}

\subsection{Total work and storage}
\label{subsec:hierarchy-work}

\begin{lemma}\label{lem:maintenance-work}
For one copy at one large scale, the expected total maintenance time
over the prescribed sequence is
\[
 O\bigl((n+m_0+T)\operatorname{polylog}n\bigr).
\]
The bound includes initialization, sample construction, level
rebuilding, and disposal of descendants. It holds without
conditioning on the sampling event. Summing over all scales and
copies preserves this form. The storage of all the maintained
hierarchies is \(O(n^2\operatorname{polylog}n)\).
\end{lemma}

\begin{proof}
We first bound structural work for every random outcome. An induced
edge update and a deadline check cost polylogarithmic time at each
visited level. The fixed depth cutoff therefore gives polylogarithmic
work per physical update outside rebuilding.

Creating a level with \(m\) birth edges takes
\(O((1+m)\operatorname{polylog}n)\) time. A scan constructs the
edge list and any uniform sample, the greedy matching test is linear
in the sample size, and Algorithm~\ref{alg:local-weights} has a
polylogarithmic factor because \(\delta^{-1}\) is polynomial in
\(D\). Computing the rounded set and constructing the child require
only the sampled records and one further scan of the parent graph.
Terminal and stopped levels require no local optimization. Exact
sampling can be implemented by a scan with uniform integer draws;
rejection from unbiased random bits uses expected polylogarithmic
time per draw in the stated word model.

The deterministic shrinkage test also bounds rebuilding work on bad
samples. A child is built only if its initial edge count passes that
test. Formula~\eqref{eq:lifetime-comparison} then bounds every later
child birth during the parent's lifetime by the parent's birth edge
count divided by \(R_0\), exactly as in the depth argument. Thus the
birth volumes of all simultaneously present descendants have a
geometrically bounded sum. The same is true of their frozen labels
and sample records, since each was generated by its birth edge list.
The parent estimate also bounds a child's current edge list at every
snapshot of that parent's lifetime: its initial residual graph gains
at most one edge per physical update. This includes a terminal child
whose current graph has grown far beyond its own initial size. Applying
that estimate at each parent bounds the total current edge volume of
the discarded descendants as well as their stored birth samples.
The empty-level overhead contributes at most the fixed depth bound.

Consider a regular expiration of a nonterminal level with birth edge
count \(m\). At its deadline, its current edge count differs from
\(m\) by at most \(Q(m)\). By \eqref{eq:lifetime-comparison}, the
old and new edge counts are within fixed constant factors. Consequently
discarding the old subtree and building the replacement together cost
\(O((1+m)\operatorname{polylog}n)\). In particular, disposal is
charged to the renewing ancestor's birth volume, not to a descendant
whose current graph might have become much smaller. The lifetime
comparison gives
\begin{equation}\label{eq:renewal-charge}
 \frac m{Q(m)}\le\frac{32s}{\delta K}
                  =O(\operatorname{polylog}n).
\end{equation}
The inequality uses the lower bound on \(Q(m)\) in
\eqref{eq:lifetime-comparison}. The equality expresses the
polylogarithmic order obtained from the definition of \(s\), the
cutoff, and the polynomial dependence of \(\delta^{-1}\) and
\(R_0\) on \(\log n\). Lifetimes completed at the same depth are
disjoint physical intervals, so their renewal costs can be charged
to those intervals. A descendant discarded sooner is already included
in the charge for the ancestor that discards it.

A terminal level begins with at most \(2s\) edges and is rebuilt
only after its graph exceeds \(4s\) edges. At least \(2s\) physical
updates have occurred in that interval. At the overflow the edge
count is at most \(4s+1\), since one physical update inserts at most
one edge. Its entire replacement costs
\(O((1+s)\operatorname{polylog}n)\), and is charged to that interval
in the same way. Initializing a root and its descendants costs
\(O((n+m_0)\operatorname{polylog}n)\). Summing these charges over
the at most \(D+1\) depths gives the asserted structural-work
bound. This argument remains valid for inactive levels and stopped
branches; neither an unsuccessful shrink test nor a large sample
matching triggers extra immediate rebuilding.

Random bits only add the expected cost of the exact finite choices.
The number of scales, the number \(r\) of copies, the depth, and
all accuracy reciprocals are polylogarithmic. Summing their costs
therefore preserves the stated total-time form. Finally each level
stores at most a physical graph's worth of edge and vertex records,
and there are polylogarithmically many levels in total. Simplicity of
the physical graph gives the storage bound.
\end{proof}

\section{The retained graph contains a larger matching}\label{sec:support}

We now analyze the union of the maintained copies at one scale. The
main point is to use the \emph{same} vertex cover for every copy, even
though this cover is chosen after all their random choices. We first
establish estimates for each individual vertex. Summing those estimates
over a subsequently chosen cover then costs only its cardinality.
The final counting argument charges a cover vertex only at its unique
removal level on each path.

Fix a physical snapshot, let \(G\) be its current graph, and let
\(\nu\) denote its maximum matching size. Fix a maintained large scale
\(K\) that satisfies
\[
 K\le \nu\le 4K.
\]
These are the scale conditions used by the local compensation lemma;
the extraction procedure will select a scale with these conditions.
Write \(H\) for the graph \(H_K\) reported by all \(r\) copies at
this scale, as defined in Section~\ref{sec:hierarchy}. In particular,
every edge of \(H\) is currently present in \(G\).

\subsection{Concentration before choosing a cover}
\label{subsec:coordinate-concentration}

Expose the current path of each copy in the depth order supplied by
Lemma~\ref{lem:current-exposure}. This exposure is valid on every
outcome; we do not yet condition on successful sampling or survival.
At a level with no rounding operation, use a zero sign and an empty
deleted set. Pad every path to \(D\) levels in this way. Thus the
sign sum \(X_i\) and the deleted set \(D_i\) are defined at every
potential level, including after a path has stopped.

For a vertex \(v\) and a level \(i\), let \(I_{iv}\) indicate that
the path deletes \(v\) at that level. Vertices no longer present have
zero indicators at subsequent levels. Let \(\mathbb E_i\) average only
the fresh rounding choice at level \(i\), after its current sample
and earlier choices have been exposed. Define the conditional deletion
probability \(P_{iv}\) and the largest magnitude \(X_*\) of the sign
sum by
\[
 P_{iv}:=\mathbb E_i I_{iv},\qquad
 X_*:=\max_{0\le i\le D}|X_i|.
\]
The first equality defines the conditional mean of the indicator. The
second defines the maximum over the initial state and all \(D\)
potential levels. The lower index bound includes the initial state;
the upper index bound stops at the final potential level.

For a copy index \(j\) running from one through \(r\), and any
quantity \(Y\) on one copy, let \(Y^{(j)}\) denote its value on
copy \(j\).
Write \(\widehat{\mathbb E}Y\) for its empirical average, namely
\[
 \widehat{\mathbb E}Y
 :=\frac{Y^{(1)}+\cdots+Y^{(r)}}{r}.
\]
This equality defines an average of the maintained copies. It is a
random quantity and is distinct from expectation over their random
choices.

\begin{lemma}[Simultaneous coordinate estimates]
\label{lem:coordinate-concentration}
With probability at least \(1-n^{-c-2}\), the following estimates
hold simultaneously at every physical snapshot, every maintained
large scale, every vertex \(v\), and every potential level \(i\):
\begin{samepage}
\begin{align}
 \left|\widehat{\mathbb E}(I_{iv}-P_{iv})\right|
   &\le\delta,\label{eq:coordinate-indicator}\\
 \left|\widehat{\mathbb E}
   \bigl(X_i I_{iv}-\mathbb E_i[X_i I_{iv}]\bigr)\right|
   &\le\delta,\label{eq:coordinate-signed}\\
 \left|\widehat{\mathbb E}
   \bigl((X_D-X_i)I_{iv}\bigr)\right|
   &\le\delta,\label{eq:coordinate-future}\\
 \left|\widehat{\mathbb E}
   \bigl(X_{i-1}^2(I_{iv}-P_{iv})\bigr)\right|
   &\le\delta.\label{eq:coordinate-square}
\end{align}
The first inequality concentrates a deletion indicator centered at
the fresh rounding choice. The second does the same for the product
of that indicator and the current sign sum. The third uses the zero
conditional mean of all later signs before concentrating over copies.
The fourth centers the deletion indicator after multiplication by the
squared preceding sign sum, which is already fixed at the fresh
rounding choice. All four estimates use independent copies.
\par\end{samepage}
In addition,
\begin{equation}
 \left|\widehat{\mathbb E}X_D\right|\le\delta,
 \qquad
 \widehat{\mathbb E}X_*^2\le5D.
 \label{eq:coordinate-terminal}
\end{equation}
The first inequality concentrates a centered sign sum. The second
combines a maximal second-moment estimate with concentration. The proof
below establishes these claims and the stated common probability.
\end{lemma}

\begin{proof}
Fix the input stream, a scale, and a physical snapshot before exposing
any random tape. The copies are independent. By
Lemma~\ref{lem:current-exposure}, every fresh sign has conditional mean
zero and magnitude at most one. A stopped path continues with zero
increments, so the sign sums form a martingale through depth \(D\)
on every outcome. In particular,
\[
 \mathbb E X_D=0,\qquad
 \mathbb E X_D^2
   =\sum_{i=1}^{D}\mathbb E Z_i^2
   \le D.
\]
The first equality follows by iterating the zero conditional means
from the initial zero sign sum. The second equality uses the vanishing
cross terms of distinct martingale increments; its sum starts at the
first level and contains all \(D\) potential levels. The inequality uses that the square of each
sign is at most one. The maximal second-moment inequality for
martingales~\cite{Doob53} now gives
\[
 \mathbb E X_*^2\le4\mathbb E X_D^2\le4D.
\]
The first inequality applies that maximal inequality to the bounded
martingale \((X_i)\); the second substitutes the preceding variance
bound.

Each variable in the first, second, and fourth lines of the statement
has mean zero by conditional expectation at its level. For the fourth,
the multiplier is already known before the fresh rounding choice.
For the third, the deletion indicator is known after level \(i\),
and the remaining martingale increments have zero conditional mean
given that history. This proves its centering as well. Every centered
variable just considered, and also the centered largest squared sign
sum, has absolute value at most \(2D^2\): a sign sum has magnitude at
most \(D\), and an indicator and its conditional probability lie
between zero and one.

For any one of these variables, let \(Y\) denote its centered value.
Hoeffding's inequality~\cite{Hoeffding63} for the \(r\) independent
copies yields
\[
 \Pr\!\left[
   \left|\widehat{\mathbb E}Y\right|>\delta
 \right]
 \le2\exp\!\left(-\frac{r\delta^2}{8D^4}\right).
\]
The event inside the probability is a deviation larger than the chosen
tolerance. The inequality follows because each centered variable lies
in an interval of length at most \(4D^2\). Applying this estimate to
the largest squared sign sum bounds its empirical mean by its
expectation plus \(\delta\). Consequently,
\[
 \widehat{\mathbb E}X_*^2
 \le4D+\delta
 \le5D
\]
on the corresponding event. The first inequality uses the expectation
bound above and the concentration tolerance. The second uses that
\(\delta\) is at most one and \(D\) is at least eight.

There are four coordinate families for each vertex and level, and two
additional quantities, at each scale and snapshot. The elementary
bounds on the number of scales, snapshots, and levels give at most
\(12n^{h+6}\) such events. For completeness, there are at most \(n\)
dyadic scales and at most \(2n^h\) snapshots, while
\[
 D\le9+\log_2(n+1)\le9+n\le n^4.
\]
The first inequality follows from the definition of \(D\), the lower
bound four on \(R_0\), and rounding up its logarithm. The second uses
the elementary bound of \(n\) on that logarithm. The third holds for
every integer \(n\) at least two. Thus four coordinate families per
vertex and level, together with the two additional quantities, fit
within the stated event count.

The prescribed value of \(r\) contains the integer factor \(R_0\),
which is at least \(\log(3n)\). Substituting this lower bound into
Hoeffding's exponent therefore bounds the total failure probability by
\[
 24n^{h+6}(3n)^{-A'/8}\le n^{-c-2}.
\]
The expression on the left is the event count times Hoeffding's
bound after substituting the lower bound on \(r\) and using
\(R_0\ge\log(3n)\), which follows from the definition of \(R_0\)
and the fact that the base-two logarithm dominates the natural logarithm
on arguments greater than one. The inequality
follows from the specified choice of \(A'\); rounding the exponents
up and the additional constant thirty leave slack for the displayed
prefactor. This proves all estimates simultaneously, without
conditioning on the physical sampling events.
\end{proof}

\paragraph{Why this handles a cover chosen afterward.}
The estimates hold for every vertex before any cover is selected. For
example, summing the first estimate over any set of vertices bounds
its aggregate deletion error by \(\delta\) times its size. A signed
sum obeys the same bound by the triangle inequality. These are
deterministic consequences of the common coordinate event, so the
set may depend on every observed copy. We will use this fact for one
minimum cover of \(H\) and the endpoints of optimum edges missed by
that cover. No additional union bound over covers is needed.

\subsection{One cover and the missed optimum edges}
\label{subsec:hindsight-cover}

From now on work on the coordinate event of
Lemma~\ref{lem:coordinate-concentration} and the physical event of
Lemma~\ref{lem:physical-events}. Every path at the qualifying scale
ends in a terminal graph. Choose a minimum vertex cover \(C\) of
\(H\), and let \(\kappa\) denote its cardinality. Then
\[
 \kappa=\nu(H)\le\nu.
\]
The equality is K\H{o}nig's theorem for the bipartite graph \(H\).
The inequality follows because \(H\) is a subgraph of \(G\).
Fix a maximum matching \(M^\star\) of \(G\). Let \(U\) consist of
its edges with both endpoints outside \(C\), let \(k\) be the number
of these edges, and let \(O\) be their endpoint set. These choices give
\begin{equation}
 k\ge\nu-\kappa,\qquad |O|=2k\le2\nu.
 \label{eq:missed-optimum}
\end{equation}
The first inequality holds because each vertex of \(C\) meets at
most one edge of \(M^\star\). The equality counts the distinct
endpoints of the matching \(U\). The last inequality uses that
\(U\) is a submatching of \(M^\star\). The sets \(C\) and \(O\)
are disjoint by construction.

The same sets \(C\) and \(O\) are used on all copies. On a particular
path, use the counts \(B_i^C,N_i,d_i,A_i\) of
Lemma~\ref{lem:local-compensation}, restricting membership to vertices
still present at level \(i\). Thus these counts record cover deletions,
outside deletions, their difference, and the left-minus-right imbalance
of the cover deletions, respectively. Let \(\kappa_f\) be the number
of vertices of \(C\) still present at the terminal. Let \(z\) be the
left-minus-right imbalance of \(C\) in the original graph, and let
\(z_f\) be that imbalance at the terminal.

\begin{lemma}[Terminal cancellation]
\label{lem:terminal-cancellation}
The empirical average of the local compensated quantities satisfies
\begin{equation}
 \kappa-k\ge
 \widehat{\mathbb E}\sum_{i=1}^{D}
       (d_i+\lambda X_iA_i)
 -\lambda(D+1)\delta\nu.
 \label{eq:terminal-cancellation}
\end{equation}
The inequality follows by charging every missed optimum edge to a
removed endpoint, retaining the terminal cover vertices in the count,
and using the future-sign and terminal-mean coordinate estimates. The
sum ranges over all \(D\) potential levels. The proof makes this
cancellation explicit.
\end{lemma}

\begin{proof}
Consider one path. Each edge of \(U\) loses an endpoint on that path:
otherwise it would remain in the terminal graph and hence belong to
\(H\), contradicting that \(C\) misses it. Since \(U\) is a matching,
different edges have different endpoints to charge. Therefore
\[
 k\le\sum_{i=1}^{D}N_i.
\]
The inequality charges at least one distinct removed endpoint per
missed edge. Its sum includes every possible removal level. Each
cover vertex, in turn, is either removed once or survives to the
terminal, so
\par\begin{samepage}
\[
 \sum_{i=1}^{D}B_i^C+\kappa_f=\kappa,
 \qquad
 z_f=z-\sum_{i=1}^{D}A_i.
\]
The first sum starts at level one and contains all \(D\) potential
levels. The cover identity partitions \(C\) by its unique removal
level and terminal survival. The imbalance identity removes each
shore-signed cover vertex from the original imbalance at the same
unique level; its sum again starts at the first level and contains
all \(D\) potential levels.
\par\end{samepage}
Combining the endpoint charge with
the cover partition gives
\[
 \kappa-k\ge\sum_{i=1}^{D}d_i+\kappa_f.
\]
This inequality subtracts the lower bound on outside deletions from
the exact partition of cover vertices; the definition of \(d_i\)
then gives the displayed sum over all potential levels.

The magnitude of a shore imbalance cannot exceed the number of its
vertices. Also the terminal sign sum has magnitude at most \(D\).
Since \(\lambda D\) is smaller than one, these observations imply
\[
 \kappa_f\ge-\lambda X_D z_f.
\]
The inequality bounds the right-hand side by the terminal vertex
count using the two magnitude bounds just stated. Substitution gives
\begin{align}
 \sum_{i=1}^{D}d_i+\kappa_f
 &\ge \sum_{i=1}^{D}d_i-\lambda X_Dz
          +\lambda X_D\sum_{i=1}^{D}A_i\nonumber\\
 &=\sum_{i=1}^{D}(d_i+\lambda X_iA_i)
    +\lambda\sum_{i=1}^{D}(X_D-X_i)A_i-\lambda X_Dz.
 \label{eq:terminal-algebra}
\end{align}
The left-hand sum starts at level one and contains all \(D\)
potential levels. The inequality substitutes the preceding terminal
bound and the identity for \(z_f\). The deletion-difference sum on
its right starts at level one and ends at \(D\); the shore-imbalance
sum uses the same range. The equality adds and subtracts the local
sign sums inside the compensated term. The compensated-count sum in
the final line again starts at level one and ends at \(D\); the
future-sign sum uses this same range.

Average over copies. The value \(z\) is common to all copies and
has magnitude at most \(\kappa\). Thus the first bound in
\eqref{eq:coordinate-terminal} controls the last term in
\eqref{eq:terminal-algebra}. For each level, express \(A_i\) as the
shore-signed sum of the indicators of vertices of \(C\), and apply
\eqref{eq:coordinate-future} to each such vertex. The total magnitude
of the two error terms is at most
\[
 \lambda\delta\kappa+\lambda D\delta\kappa
   \le\lambda(D+1)\delta\nu.
\]
The first two terms account for the terminal mean and the \(D\)
future-sign estimates, respectively. The inequality uses the upper
bound of \(\nu\) on \(\kappa\). Combining this estimate with the
preceding pathwise count proves the lemma.
\end{proof}

For every live sample on these paths, the cover \(C\) misses only
edges that have suffered a first deletion since that sample's birth.
There are at most \(\delta K\) such edges by
Lemma~\ref{lem:physical-events}. The remaining hypotheses of
Lemma~\ref{lem:local-compensation} follow from the cardinality bounds
on \(C\) and \(O\) and their disjointness. Therefore that lemma can
be applied to these fixed hindsight sets at every genuine rounding
level, holding the sets fixed when evaluating each local expectation.

Let \(W_i\) be the total local edge weight at level \(i\), using
zero when that level has no rounding. At a padded zero level all
deletion counts and this weight vanish, so the three inequalities of
Lemma~\ref{lem:local-compensation} hold directly. No threshold-mixture
law is asserted for these dummy levels. Define the aggregate weight
\(S\) and its squared-sign-weighted counterpart \(J\) by
\[
 S:=\widehat{\mathbb E}\sum_{i=1}^{D}W_i,
 \qquad
 J:=\widehat{\mathbb E}\sum_{i=1}^{D}X_{i-1}^{2}W_i.
\]
The first defining equality gives the empirical total local weight;
its sum starts at level one and contains all \(D\) potential levels.
The second defines the same total with each level weighted by its
previous squared sign sum; its sum uses the same level range.
The zero continuation contributes nothing to either sum.

\begin{lemma}[Aggregate gain]\label{lem:aggregate-gain}
The quantities just defined satisfy
\begin{align}
 \kappa-k&\ge\frac{\lambda}{32}S-\lambda^2J-510D\delta\nu,
       \label{eq:aggregate-gain}\\
 k&\le6S+52D\delta\nu.
       \label{eq:aggregate-mass}
\end{align}
The first inequality sums the local compensation inequality after
terminal cancellation. The second sums its upper bound on outside
deletions. The uniform coordinate estimates justify both expectation
replacements for the same hindsight sets.
\end{lemma}

\begin{proof}
At each level, the difference between the actual \(d_i\) and its
local expectation is a sum of centered indicators over \(C\) and
\(O\). Its empirical magnitude is at most \(3\delta\nu\) by
\eqref{eq:coordinate-indicator} and the two set-cardinality bounds.
The corresponding error for \(X_iA_i\) is at most \(\delta\nu\)
by \eqref{eq:coordinate-signed}. Since \(\lambda\) is at most one,
the combined replacement over all levels costs at most
\(4D\delta\nu\).

Apply Lemma~\ref{lem:local-compensation} inside
\eqref{eq:terminal-cancellation}. Its coefficient \(\beta/2\) is
\(\lambda/32\) by the definition of \(\beta\). Its quadratic
term sums to \(\lambda^2J\). The local error, the empirical
replacement error, and the terminal error have total at most
\[
 500D\delta\nu+4D\delta\nu
        +\lambda(D+1)\delta\nu
 \le510D\delta\nu.
\]
The three terms are precisely those three error sources. The
inequality uses that \(D\) is at least one and \(\lambda\) is at
most one. This proves \eqref{eq:aggregate-gain}.

For the other bound, use the pathwise charge of missed edges and
replace outside deletion counts by their local expectations. At a
level, this replacement costs at most \(2\delta\nu\), since \(O\)
has at most \(2\nu\) vertices. The outside-mass bound in
Lemma~\ref{lem:local-compensation} consequently gives
\[
 k\le \widehat{\mathbb E}\sum_{i=1}^{D}N_i
   \le6S+52D\delta\nu.
\]
The first inequality is the average of the missed-edge charge.
The sum starts at level one and contains all \(D\) potential levels.
The second inequality adds the local error of \(50\delta\nu\) and the
empirical error of \(2\delta\nu\) at each of the \(D\) levels.
This proves \eqref{eq:aggregate-mass}.
\end{proof}

\subsection{Charging each cover vertex once}
\label{subsec:quadratic-cost}

A pointwise bound on every squared sign sum would introduce a
quadratic dependence on the depth. Instead we charge each local
weight to cover vertices removed at that level. A cover vertex is
charged at most once on each path, and the largest squared sign sum
of a random path has expectation proportional to its depth.

\begin{lemma}[Bound on the quadratic term]
\label{lem:quadratic-cost}
The weighted sum \(J\) satisfies
\[
 J\le11D\nu.
\]
The inequality follows from the local lower bound on cover deletions,
the weighted coordinate estimate, and the disjointness of the cover
vertices deleted at different levels. We prove the resulting charge
explicitly below.
\end{lemma}

\begin{proof}
Rearranging the lower cover-mass bound in
Lemma~\ref{lem:local-compensation} yields, at each level,
\[
 W_i\le2\mathbb E_i B_i^C+100\delta\nu.
\]
The inequality multiplies that lower bound by two and isolates the
local edge weight. Multiply by the nonnegative value \(X_{i-1}^2\),
sum over levels, and average over copies. Then
\begin{align}
 J&\le
    2\widehat{\mathbb E}\sum_{i=1}^{D}
       X_{i-1}^2\mathbb E_i B_i^C
    +100D^3\delta\nu\nonumber\\
  &\le
    2\widehat{\mathbb E}\sum_{i=1}^{D}
       X_{i-1}^2 B_i^C
    +(100D^3+2D)\delta\nu.
 \label{eq:quadratic-replacement}
\end{align}
The first inequality uses at most \(D\) levels and the bound of
\(D^2\) on each squared sign sum for the deterministic local error.
Its sum starts at level one and contains all \(D\) potential levels.
The second replaces the local cover-deletion mean by its actual
value: sum \eqref{eq:coordinate-square} over vertices of \(C\),
use its cardinality bound, and then sum over levels. The factor two
outside the sum produces the additional \(2D\delta\nu\). This
second sum also starts at level one and contains all potential levels.

On one path, the sets of deleted cover vertices are disjoint. Hence
\[
 \sum_{i=1}^{D}X_{i-1}^2B_i^C
 \le X_*^2\sum_{i=1}^{D}B_i^C
 \le\kappa X_*^2.
\]
The left-hand sum covers the potential levels from one through \(D\).
The first inequality bounds each nonnegative squared coefficient by
its largest value on that path. The middle sum uses the same level
range. The second inequality uses that the sums count each vertex of
\(C\) at most once. Figure~\ref{fig:cover-charges}
illustrates this partition for a representative level \(i\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={font=\small,align=center},
  box/.style={draw,rounded corners=2pt,minimum height=1.0cm}]
 \node[box,fill=blue!6,text width=3.0cm] (removed) at (0,0)
   {Vertices of \(C\)\\removed at level \(i\)};
 \node[box,fill=black!3,text width=3.0cm] (others) at (3.75,0)
   {Vertices of \(C\)\\removed at other levels};
 \node[box,fill=green!5,text width=2.7cm] (terminal) at (7.35,0)
   {Vertices of \(C\)\\still at the terminal};
 \node[above=8pt of others] {Disjoint groups on one path};
 \node[below=16pt of removed,text width=3.2cm] (charge)
   {Each vertex receives the coefficient \(X_{i-1}^{2}\)};
 \node[below=16pt of others,text width=3.2cm] (othercharge)
   {Each vertex receives only its own level's coefficient};
 \node[below=16pt of terminal,text width=2.7cm] (nocharge)
   {No removal charge};
 \draw[-{Stealth[length=4pt]}] (removed.south)--(charge.north);
 \draw[-{Stealth[length=4pt]}] (others.south)--(othercharge.north);
 \draw[-{Stealth[length=4pt]}] (terminal.south)--(nocharge.north);
\end{tikzpicture}
\caption{The same cover \(C\) is used for every copy, but the
partition into removal levels may differ across copies. Within one
path, each cover vertex receives at most one squared-sign charge.
The largest squared sign sum therefore bounds all of that path's
charges using only the cardinality of \(C\).}
\label{fig:cover-charges}
\end{figure}

Taking empirical averages and using
\eqref{eq:coordinate-terminal} gives
\[
 2\widehat{\mathbb E}\sum_{i=1}^{D}X_{i-1}^2B_i^C
 \le2\kappa\widehat{\mathbb E}X_*^2
 \le10D\nu.
\]
The sum starts at level one and contains all \(D\) potential levels.
The first inequality averages the pathwise charge. The second uses
the maximal-square estimate and the upper bound of \(\nu\) on
\(\kappa\). Finally,
\[
 (100D^2+2)\delta\le1.
\]
This inequality follows by substituting the upper bound of the fourth
power of \(\lambda\) for \(\delta\), and then the definition of
\(\lambda\): the left-hand side is at most \(102\cdot2^{-64}\)
because \(D\) is at least one. Thus the error in
\eqref{eq:quadratic-replacement} is at most \(D\nu\). Adding it to
the preceding charge proves the claimed bound on \(J\).
\end{proof}

\subsection{Closing the matching bound}
\label{subsec:support-closure}

\begin{theorem}[Matching number of the retained graph]
\label{thm:support-quality}
On the common physical and coordinate events, at every snapshot and
every qualifying large scale,
\[
 \nu(H)\ge\left(\frac12+\frac{\lambda}{2000}\right)\nu(G).
\]
The inequality follows from the minimum-cover argument and the
linear-depth bound on its quadratic cost, as proved below. The
number of reported edge contributions, with multiplicity, is
\(O(r(D+4)s)\), and hence \(O(K\operatorname{polylog} n)\).
The first bound is the deterministic list-size bound of
Section~\ref{sec:hierarchy}; the second substitutes the definitions
of \(r\) and \(s\) and the polylogarithmic bounds on the inverse
accuracies.
\end{theorem}

\begin{proof}
If \(\kappa\) exceeds three fifths of \(\nu\), the theorem already
follows because the proposed additive fraction is less than one
tenth. Otherwise \eqref{eq:missed-optimum} gives
\[
 k\ge\frac{2\nu}{5}.
\]
This inequality subtracts the upper bound of three fifths of the
optimum on \(\kappa\) from the missed-edge lower bound. The chosen
parameters also give
\[
 52D\delta\le\frac1{10}.
\]
The inequality follows because substitution bounds the left-hand
side by \(52\cdot2^{-64}\), using that \(D\) is at least one.
Consequently \eqref{eq:aggregate-mass} implies
\[
 S\ge\frac{k-52D\delta\nu}{6}\ge\frac{\nu}{20}.
\]
The first inequality isolates \(S\) in the aggregate outside-mass
bound. The second substitutes the preceding lower bound on \(k\)
and the error bound of one tenth of \(\nu\).

Use this lower bound on \(S\) and
Lemma~\ref{lem:quadratic-cost} in \eqref{eq:aggregate-gain}. Then
\[
 2\kappa-\nu\ge\kappa-k
 \ge\left(\frac{\lambda}{640}
            -11\lambda^2D-510D\delta\right)\nu.
\]
The first inequality uses the missed-edge lower bound in
\eqref{eq:missed-optimum}. The second substitutes the lower bound
on the positive weight term and the upper bound on the quadratic
term in the aggregate gain inequality.

To make the numerical slack explicit, the same parameter choices
satisfy
\[
 11\lambda^2D\le\frac{\lambda}{5000},
 \qquad
 510D\delta\le\frac{\lambda}{100000}.
\]
The first inequality uses that \(\lambda D\) is \(2^{-16}\),
together with the integer comparison between \(55000\) and
\(65536\). For the second, divide by the positive \(\lambda\),
substitute its fourth power as an upper bound on \(\delta\), and
use that \(D\) is at least one. The resulting coefficient is at
most \(510\cdot2^{-48}\), below one hundred-thousandth. Hence
\[
 \frac{\lambda}{640}-11\lambda^2D-510D\delta
 \ge\lambda\left(\frac1{640}-\frac1{5000}-\frac1{100000}\right)
 \ge\frac{\lambda}{1000}.
\]
The first inequality substitutes the two error bounds. The second
is a common-denominator calculation: the coefficient in parentheses
is \(541/400000\), whereas one thousandth is \(400/400000\).
It follows that
\[
 \kappa\ge\left(\frac12+\frac{\lambda}{2000}\right)\nu.
\]
This inequality rearranges the lower bound of
\(\lambda\nu/1000\) on \(2\kappa-\nu\). Since \(\kappa\) is
the matching number of \(H\), it is exactly the claimed matching
guarantee. The size statement follows from the maintained lists as
specified in the theorem.
\end{proof}

The decisive step is the disjoint cover charge. The local reward is
proportional to \(\lambda S\), while its cost is proportional to
\(\lambda^2J\). The proof supplies a constant fraction of the
optimum in \(S\) whenever the matching number of the retained graph
is close to the one-half threshold, and only a linear dependence on
depth in \(J\).
Choosing \(\lambda\) proportional to the reciprocal depth therefore
preserves a positive gain of that order. The extraction argument in
the next section converts this guarantee into a maintained
explicit matching.

\section{Extracting and maintaining an explicit matching}
\label{sec:explicit-extraction}

The support theorem gives a graph with a large matching and only
polylogarithmically many stored edges per unit of the relevant scale.
We now turn that support into an explicitly stored matching. An
occasional static computation suffices: after it is computed, the
matching remains good for a short interval of physical updates, even
if the retained support changes during that interval. The cost of
writing the output is included in the same accounting.

Maintain an auxiliary maximal matching on the physical graph using
Solomon's algorithm~\cite{Solomon16}. Denote this matching by
\(M^{\mathrm{max}}_t\). Its update sequence is the original fixed
oblivious sequence, and its expected total maintenance time includes
initialization. At an extraction, let \(b\) denote its current size.
Maximality gives
\begin{equation}\label{eq:auxiliary-scale}
 b\le\nu(G_t)\le2b.
\end{equation}
The first inequality holds because the auxiliary matching is feasible.
For the second, its \(2b\) endpoints cover every edge, and each edge
of any matching requires a distinct vertex of that cover. If \(b\)
is zero, maximality implies that the graph has no edge. Otherwise let
\(K\) be the largest integral power of two not exceeding \(b\).
Then
\begin{equation}\label{eq:chosen-scale}
 K\le b<2K,\qquad K\le\nu(G_t)<4K.
\end{equation}
The first inequality is the requirement that the chosen power of two
not exceed \(b\). The second follows because the next power of two,
\(2K\), exceeds \(b\) by maximality of the choice. The third
combines the first inequality with feasibility of the auxiliary
matching. The fourth combines the second inequality with the
upper bound in \eqref{eq:auxiliary-scale}.
Thus this is a qualifying scale whenever it is large.

Let \(\eta\) be the accuracy reserved for static extraction and
output renewal. Choose
\begin{equation}\label{eq:extraction-accuracy}
 \eta=\frac{\lambda}{20000}.
\end{equation}
This equality leaves most of the support advantage available for
the loss from static approximation and subsequent physical updates.

\subsection{Exact extraction at a small scale}
\label{subsec:small-extraction}

When the chosen scale is below \(K_0\), its auxiliary size satisfies
\[
 b<2K_0.
\]
The inequality follows from the dyadic choice in
\eqref{eq:chosen-scale} and the small-scale test. Consequently this
size is polylogarithmic. The following elementary reduction permits
an exact computation using only a polylogarithmic number of incident
edges, even when the physical graph has many edges.

\begin{lemma}\label{lem:small-extraction}
Let \(N\) be a maximal matching of positive size \(b\) in a graph
\(G\), and let \(C_N\) be its set of endpoints. Construct a subgraph
\(J\) by retaining, at each vertex of \(C_N\), all its incident
edges when it has at most \(4b+1\) neighbors, and otherwise any
\(4b+1\) incident edges. Then
\begin{equation}\label{eq:small-exact-graph}
 |E(J)|\le2b(4b+1),\qquad \nu(J)=\nu(G).
\end{equation}
The inequality counts the retained lists at the \(2b\) endpoints.
The equality follows from replacing a missing optimum edge by a
retained edge to an unused neighbor, as proved below.
\end{lemma}

\begin{proof}
The set \(C_N\) covers the graph by maximality. Choose a maximum
matching \(N^*\) in \(G\). If an edge of \(N^*\) is absent from
\(J\), choose one of its endpoints in \(C_N\), and call that
endpoint \(u\). Since the edge was omitted, \(u\) has
\(4b+1\) distinct retained neighbors. Write \(V(N^*)\) for the
vertices matched by \(N^*\). On the other hand,
\[
 |V(N^*)|=2\nu(G)\le4b.
\]
The equality counts the two distinct endpoints of each matching edge.
The inequality uses the cover of size \(2b\) supplied by \(N\).
At least one retained neighbor is therefore unused by \(N^*\).
Let \(w\) be such a neighbor. Replace the missing edge incident
to \(u\) by the retained edge joining \(u\) and \(w\). This
preserves the matching size and increases the number of retained
edges used. Repetition produces a maximum matching entirely in
\(J\). Since \(J\) is a subgraph of \(G\), this proves the
claimed equality.
\end{proof}

Apply this lemma to the auxiliary maximal matching. The physical
adjacency lists provide the required bounded lists without scanning
all neighbors. The graph \(J\) has polylogarithmically many edges
and nonisolated vertices in the small-scale regime. A complete
bipartite maximum-matching computation in \(J\) therefore takes
polylogarithmic time. We perform it after every physical update while
this regime is selected.

\subsection{Approximate extraction from the retained graph}
\label{subsec:large-extraction}

At a large selected scale, read the stored lists defining \(H_K\)
and deduplicate their edges. Its nonisolated vertices can be listed
from those edges; there is no need for a scan of all physical
vertices. We use the following consequence of the shortest
augmenting-path phases of Hopcroft and Karp~\cite{HK73}.

\begin{lemma}\label{lem:short-augmentation}
For a bipartite graph \(J\) given by adjacency lists of its
nonisolated vertices, one can find in
\(O((1+|E(J)|)/\eta)\) time a matching \(N\) satisfying
\begin{equation}\label{eq:static-approximation}
 |N|\ge(1-\eta)\nu(J).
\end{equation}
The inequality follows from the absence of short
augmenting paths after the prescribed phases.
\end{lemma}

\begin{proof}
Let \(p\) be the number of phases allowed, chosen by
\[
 p=\lceil1/\eta\rceil.
\]
This equality chooses the reciprocal-accuracy phase count. Start
with the empty matching. In each phase, breadth-first search finds
the shortest augmenting-path layers, and depth-first search finds a
maximal vertex-disjoint family of paths through those layers.
Augment along that family. Each phase takes linear time in the
edge list and either certifies optimality or increases the shortest
augmenting-path length, by the Hopcroft--Karp phase property.

If the procedure has not already found an optimum after \(p\)
phases, every remaining augmenting path contains at least \(p\)
edges of its current matching \(N\). Compare \(N\) with an
optimum. Their symmetric difference supplies vertex-disjoint
augmenting paths whose number is the cardinality deficit. Counting
the edges of \(N\) on those paths gives
\[
 \nu(J)-|N|\le\frac{|N|}{p}.
\]
The inequality holds because each such path uses at least \(p\)
distinct matching edges, and the paths are disjoint. Rearranging,
\[
 |N|\ge\frac{p}{p+1}\nu(J)\ge(1-\eta)\nu(J).
\]
The first inequality rearranges the deficit bound. The second uses
the choice of \(p\), which makes the lost fraction at most
\(\eta\). A graph with no edges is handled immediately; otherwise
the number of nonisolated vertices is at most twice its edge count.
This proves both the quality and the stated running time.
\end{proof}

\begin{algorithm}{Extract a matching from the current physical graph}
\label{alg:extract-matching}
\textbf{Input.} The current auxiliary maximal matching, physical
adjacency lists, and reported support lists at every large scale.
\textbf{Output.} A new explicit matching and a number \(\Delta\)
of physical edits until the next extraction.
\begin{enumerate}
\item Read the auxiliary matching size \(b\). If it is zero,
      return the empty matching with a delay of one physical edit.
      This is the empty-graph test.
\item Choose the largest dyadic scale \(K\) not exceeding \(b\).
      If \(K\) is below \(K_0\), construct the graph of
      Lemma~\ref{lem:small-extraction}, solve its bipartite matching
      problem exactly, and return its matching with a delay of one
      physical edit. This is the small-scale test.
\item Otherwise form \(H_K\) from its reported edge lists and
      apply the phase procedure in Lemma~\ref{lem:short-augmentation}.
      Return its matching and set
      \[
       \Delta=\max\{1,\lfloor\eta b\rfloor\}.
      \]
      This equality defines the number of physical edits allowed
      before the output is computed again.
\end{enumerate}
\end{algorithm}

The word ``return'' here includes writing the selected edges into the
stored output. Maintain an array indexed by physical vertices giving
the current partner or an unmatched marker, together with a list of
the output edges. A physical deletion removes its edge from the
output immediately when present. An insertion never invalidates the
stored matching. Replacing the entire output touches only the old
and new matched endpoints, rather than clearing an array of all
vertices after every extraction.

\begin{algorithm}{Maintain the explicit matching}
\label{alg:dynamic-main}
\textbf{Input.} The initial bipartite graph and the prescribed
sequence of physical edge updates.
\textbf{Output.} The stored matching \(M_t\) after initialization
and after each physical update.
\begin{enumerate}
\item Initialize the physical adjacency lists, the auxiliary maximal
      matching, and all large-scale hierarchy copies. Initialize the
      partner array and output list. Run
      Algorithm~\ref{alg:extract-matching} and record its next
      extraction time.
\item On a physical update, advance the physical update index once.
      Update the physical adjacency lists and auxiliary maximal
      matching. Apply Algorithm~\ref{alg:update-hierarchy} using
      this index in every maintained copy. If the update deletes a
      stored output edge, remove that edge from the partner array
      and output list.
\item If the next extraction time has been reached, run
      Algorithm~\ref{alg:extract-matching}, replace the stored
      output, and record its newly scheduled extraction time. This
      is the output-renewal test.
\item Answer mate queries from the partner array and enumerate the
      stored matching from its edge list.
\end{enumerate}
\end{algorithm}

\subsection{Quality between output extractions}
\label{subsec:output-quality}

\begin{lemma}\label{lem:epoch-quality}
On the simultaneous support event of
Theorem~\ref{thm:support-quality}, the output of
Algorithm~\ref{alg:dynamic-main} satisfies
\begin{equation}\label{eq:explicit-output-quality}
 |M_t|\ge\left(\frac12+\frac{\lambda}{4000}\right)\nu(G_t)
\end{equation}
at every physical snapshot. The inequality follows from exact
extraction at a small scale and the renewal estimate below at a
large scale.
\end{lemma}

\begin{proof}
The empty and small-scale cases are exact, and their output is
computed again after every physical update. Consider instead a
large-scale extraction at physical index \(t_0\). Let \(\nu_0\)
denote the physical optimum at that time, let \(b\) be the
auxiliary matching size then, and let \(M^{(0)}\) be the matching
just computed. The chosen scale qualifies by
\eqref{eq:chosen-scale}. The support advantage in
Theorem~\ref{thm:support-quality} and the choice of \(\eta\) give
\[
 |M^{(0)}|\ge(1-\eta)\left(\frac12+10\eta\right)\nu_0.
\]
The inequality combines the support theorem with the static
approximation in Lemma~\ref{lem:short-augmentation}; its support
gain is \(10\eta\) by \eqref{eq:extraction-accuracy}.

Let \(j\) be the number of physical edits elapsed strictly before
the next extraction, let \(\nu_j\) denote the physical optimum
after these edits, and let \(M^{(j)}\) be the surviving stored
matching. Each physical update deletes at most one stored matching
edge and changes the optimum by at most one. Therefore
\begin{equation}\label{eq:phase-lipschitz}
 |M^{(j)}|\ge(1-\eta)\left(\frac12+10\eta\right)\nu_0-j,
 \qquad \nu_j\le\nu_0+j.
\end{equation}
The first inequality subtracts the maximum possible number of lost
output edges from the extraction guarantee. The second bounds the
increase in the optimum over the same number of edits. Also,
\[
 0\le j\le\eta b\le\eta\nu_0.
\]
The first inequality states that elapsed time is nonnegative. The
second follows from the scheduled output lifetime: if that lifetime
is one, the only earlier integer snapshot is the extraction itself;
otherwise its floor is at most \(\eta b\). The third uses the
feasibility of the auxiliary matching. In particular fewer than
\(\nu_0\) physical updates have elapsed, so the current optimum
remains positive. Substituting these bounds yields
\begin{align}
 \frac{|M^{(j)}|}{\nu_j}
 &\ge
 \frac{(1-\eta)(1/2+10\eta)-\eta}{1+\eta}
   =\frac12+\frac{8\eta-10\eta^2}{1+\eta}
   \nonumber\\
 &\ge\frac12+5\eta
   =\frac12+\frac{\lambda}{4000}.
 \label{eq:renewal-quality}
\end{align}
The first inequality uses \eqref{eq:phase-lipschitz} and the upper
bound on elapsed time; the numerator's lower bound is positive for
the chosen accuracy. The first equality expands and collects the
terms. The second inequality uses that \(\eta\) is at most one
fifth, which follows from \eqref{eq:extraction-accuracy}. The final
equality substitutes that definition. At the next extraction the
argument restarts on the current graph. Its time and scale may
depend on past auxiliary matching sizes, because the support event
already holds simultaneously for every fixed physical snapshot and
every qualifying scale.
\end{proof}

\subsection{Output cost and closure of the main theorem}
\label{subsec:extraction-work}

\begin{lemma}\label{lem:extraction-work}
The expected total time of Algorithm~\ref{alg:dynamic-main},
including initialization and all changes to the stored matching, is
\[
 O\bigl((n+m_0+T)\operatorname{polylog}n\bigr).
\]
It uses \(O(n^2\operatorname{polylog}n)\) storage, answers a mate
query in constant time, and lists its matching in time proportional
to one plus the number of listed edges.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:maintenance-work} accounts for all hierarchy work on
every random outcome. The auxiliary maximal matching contributes
\(O(n+m_0+T)\) expected total time under the fixed oblivious input,
by the cited dynamic primitive. Physical adjacency lists and output
deletions add only polylogarithmic time per update. The partner
array is initialized once in linear time.

Each small-scale extraction costs polylogarithmic time by
Lemma~\ref{lem:small-extraction}, since its auxiliary size is below
\(2K_0\). At a large selected scale, the stored lists have
\(O(r(D+4)s)\) entries by \eqref{eq:reported-volume}. This is
\(O(K\operatorname{polylog}n)\), and \(K\) is at most \(b\).
Deduplication and adjacency construction therefore cost
\(O((1+b)\operatorname{polylog}n)\). Lemma~\ref{lem:short-augmentation}
has the same form because \(\eta^{-1}\) is polylogarithmic. Writing
the resulting matching also fits this bound: the physical optimum
at extraction is at most \(2b\). Clearing these output entries at
their later replacement can be charged to the same construction
that created them.

If \(\eta b\) is at least two, the scheduled large phase has at
least half that many physical updates. Otherwise \(b\) is below
\(2/\eta\), so its extraction already costs only polylogarithmic
time and the phase lasts at least one update. In both cases a
completed phase pays for its extraction with polylogarithmic cost
per physical update. Distinct phases have disjoint physical
intervals. For the one final incomplete phase, its initial
auxiliary size is at most \(m_0+T\), because a matching cannot
have more edges than the total number initially present or inserted.
Its remaining extraction charge is therefore covered by the stated
total bound. This argument also covers an initialization followed
by no physical edits.

The hierarchy storage was bounded in
Lemma~\ref{lem:maintenance-work}. The auxiliary structures, output
array and edge list, and temporary extraction graphs fit within
the same bound. The array supplies constant-time mate access, and
the maintained list supplies the stated enumeration time. These
operation bounds do not condition on successful sampling; expectation
comes only from the random primitive and exact random choices.
\end{proof}

\subsection{Choice of parameters and implementation bounds}
\label{subsec:dynamic-parameters}

The choices have an acyclic order. The vertex count determines
\(R_0\) and \(D\); these determine \(\lambda,\beta,\delta\).
The prescribed failure and horizon exponents determine \(A'\)
and then \(A\) by \eqref{eq:failure-constants}. Formula~\eqref{eq:hierarchy-parameters}
then fixes \(K_0\), the sample size \(s\) at each scale, and the
copy count \(r\). Finally \eqref{eq:extraction-accuracy} fixes
\(\eta\). These choices use neither an optimum matching nor
future input edges nor future random choices.

The local bias remains within its required range because the sign
sum has at most \(D\) increments. The dyadic grid satisfies the
more precise bounds
\begin{equation}\label{eq:mesh-closure}
 \frac{\lambda^4}{2}<\delta\le\lambda^4,
 \qquad \delta^{-1}<2^{65}D^4.
\end{equation}
The first inequality follows because rounding the base-two logarithm
upward increases its exponent by strictly less than one. The second
follows because this rounding does not decrease the exponent.
The final inequality takes the reciprocal of the strict
lower bound and substitutes the definition of \(\lambda\).
In particular the reciprocal mesh is polynomial in the depth.
The quantitative conditions used by the global proof and extraction
are
\begin{equation}\label{eq:combined-slack}
 \begin{gathered}
 (100D^2+2)\delta\le1,\qquad 52D\delta\le\frac1{10},\\
 11\lambda^2D\le\frac{\lambda}{5000},\qquad
 510D\delta\le\frac{\lambda}{100000},\qquad
 \eta\le\frac15.
 \end{gathered}
\end{equation}
The first inequality follows by substituting the fourth-power upper
bound on \(\delta\) and the chosen value of \(\lambda\), and
then using that \(D\) is at least eight; it is the mesh-error
estimate in Lemma~\ref{lem:quadratic-cost}. The second follows
from the same substitutions, which make its left side at most
\(52\cdot2^{-64}/D^3\), and again from the lower bound of eight
on \(D\); it bounds the outside-mass error in the retained-graph
theorem. The third follows by cancelling one factor of \(\lambda\)
and using that \(11\cdot5000\) is smaller than \(2^{16}\).
The fourth substitutes the fourth-power upper bound on \(\delta\)
and the value of \(\lambda\); after division by its right side,
the remaining quantity is at most
\(510\cdot100000\cdot2^{-48}/D^2\), which is below one for
the permitted depths. The fifth follows from
\eqref{eq:extraction-accuracy} and the depth lower bound.
Thus the static, probabilistic, and output-loss
requirements hold for the same parameters.

The lifetime is a positive integer with the two-sided comparison in
\eqref{eq:lifetime-comparison}. The constants \(A,A'\) give the
separate failure budgets established in
Lemmas~\ref{lem:physical-events} and
\ref{lem:coordinate-concentration}. For the size and time bounds,
the definitions and \eqref{eq:mesh-closure} imply
\begin{equation}\label{eq:polynomial-parameter-orders}
 \begin{gathered}
 K_0=O_{c,h}(D^4R_0),\qquad
 s=O_{c,h}(KD^4R_0^2),\\
 r=O_{c,h}(D^{12}R_0),\qquad
 \eta^{-1}=O(D).
 \end{gathered}
\end{equation}
The first equality substitutes the reciprocal-mesh bound into
the cutoff formula. The second substitutes it into the sample-size
formula. The third substitutes its
square into the repetition formula. The fourth substitutes the
definition of \(\lambda\) into the extraction accuracy. Ceilings
are absorbed because all the underlying positive expressions are
at least one. Since \(D\) and \(R_0\) are logarithmic up to the
stated depth saving, every extra factor used in the algorithm is
polylogarithmic.

All parameter computations can use exact integer and rational
operations. The ceiling of the base-two logarithm in \(R_0\) is
the number of binary digits of \(3n-1\). For \(D\), find the
least nonnegative integer exponent whose power of \(R_0\) is at
least \(n^2+1\), and then add eight. The exponent of the reciprocal
mesh is the number of binary digits of
\((2^{16}D)^4-1\). Subtracting one before counting the digits
handles powers of two correctly in both ceiling computations.
The sampling and repetition
counts use \(R_0\), so they require no exact operation on a
transcendental logarithm. The level indices, physical timestamps,
sample positions, grid weights, and shore factors have
\(O_{c,h}(\log(3n))\)-bit representations. The finite uniform
choices can therefore be generated exactly with the expected costs
already included in Lemma~\ref{lem:maintenance-work}.

\begin{proof}[Proof of Theorem~\ref{thm:dynamic-main}]
The construction and its update procedure are given by
Algorithms~\ref{alg:build-hierarchy}, \ref{alg:update-hierarchy},
\ref{alg:extract-matching}, and \ref{alg:dynamic-main}, together
with the two local algorithms. Lemma~\ref{lem:extraction-work}
proves all resource and query guarantees, including the cost of
initialization and changing the explicit output.

The physical event fails with probability at most
\(n^{-(c+2)}\), by Lemma~\ref{lem:physical-events}. The empirical
coordinate event used in Theorem~\ref{thm:support-quality} has the
same failure budget. Their union has failure probability at most
\[
 2n^{-(c+2)}\le n^{-c}.
\]
The inequality uses that \(n\) is at least two. On their common
event, the support theorem and Lemma~\ref{lem:epoch-quality} give
\eqref{eq:explicit-output-quality} simultaneously at every
snapshot. Its gain is the one stated in the introduction, since
\[
 \frac{\lambda}{4000}
   =\frac{1}{2^{16}\cdot4000D}=\eta_n.
\]
The first equality substitutes the definition of \(\lambda\);
the second is the definition of \(\eta_n\). The scale and
extraction time can be chosen by the
algorithm after observing its state, because this successful event
is simultaneous over all relevant physical times and scales.

The reciprocal approximation factor associated with the output
fraction is at most
\begin{equation}\label{eq:final-factor}
 \frac{1}{1/2+\lambda/4000}
      =\frac{2}{1+\lambda/2000}
      \le2-\frac{\lambda}{2000}.
\end{equation}
The equality multiplies numerator and denominator by two. For the
inequality, subtract the middle expression from two and use that
\(\lambda/2000\) is at most one. Finally \(R_0\) has order
\(\log(3n)\), and the definition of \(D\) gives
\[
 D=\Theta\!\left(\frac{\log(3n)}{\log\log(3n)}\right),
 \qquad
 \lambda=\Theta\!\left(\frac{\log\log(3n)}{\log(3n)}\right).
\]
The first equality changes the base in the logarithm defining the
depth and absorbs its fixed additive terms. The second substitutes
the definition of \(\lambda\). Combining these estimates with
\eqref{eq:final-factor} gives the advertised inverse-depth
improvement below factor two.
\end{proof}

\section{Fully dynamic bipartite matching via vertex copies and fixed endpoint sets}\label{sec:mixed-rebuilding}

This section turns the local improvement from Section~\ref{sec:techniques}
into an algorithm that stores a matching after every insertion or deletion.
The main issue is to preserve the useful edges while paying for all changes
to the auxiliary graphs.  We first prove two deterministic statements:
maximal matchings on vertex copies constrain every vertex cover, and
holding both endpoint sets of a matching fixed yields a gain above one
half.  The later subsections explain how sampling finds suitable endpoint
sets, how rebuilding limits the damage caused by deletions, and how to
extract an explicit matching from the maintained subgraph.

\paragraph{Model and notation.}
Let \(L\) and \(R\) be the fixed, disjoint left and right vertex sets,
and let \(n\) be their total size.  We assume that there are at least two
vertices; smaller graphs contain no edges.  The bipartition is known and
all graphs are simple and unweighted.  At physical time \(t\), meaning
after \(t\) input updates, let \(E_t\) be the current edge set and write
\(G_t=(L,R,E_t)\), which defines the current bipartite graph.
An update inserts an absent edge or deletes a present edge; the same
edge may be inserted and deleted repeatedly.  Let \(m_0\) be the initial
number of edges and let \(T\) be the number of updates.  For a graph
\(J\), let \(\nu(J)\) denote its maximum matching cardinality.
For a vertex set \(S\), the notation \(J-S\) denotes the induced graph
obtained by deleting the vertices of \(S\).
A state is \emph{settled} when the current physical update and all its
induced auxiliary updates have been processed.  Quality guarantees refer
to settled states, including the initial state.

The entire update sequence is fixed independently of the algorithm's
random choices and returned matchings; this is the oblivious-adversary
assumption. We write \(\Pr\) and \(\mathbb{E}\) for probability
and expectation over the algorithm's random choices. An observer may inspect the output through mate queries or
full enumeration, and the algorithm need not disclose its random bits.
The guarantee does not cover choosing future updates from those outputs.  Work is measured
on a word RAM with \(O(\log n)\)-bit words, with the constant in the
word size allowed to depend on fixed algorithm parameters.  An explicit
matching is stored as a list of edges and an array of mates: a mate query
returns the current partner of a vertex, or reports that it is unmatched.

The number of levels in the hierarchy determines the improvement in the
approximation.  Define the integer parameters
\begin{equation}\label{eq:mixed-depth}
 \ell=\left\lceil\log_2(3n)\right\rceil,\qquad
 R_0=\max\{4,\ell\},\qquad
 D=2+\left\lceil\log_{R_0}(n^2+1)\right\rceil .
\end{equation}
The first equality defines a logarithmic size bound.  The second defines
the factor by which successive birth graphs will shrink.  The third
defines the upper bound on the number of levels, established in
Lemma~\ref{lem:mixed-survival}.  The subscript distinguishes \(R_0\)
from the right vertex set \(R\).

The following theorem guarantees a matching that is always slightly
larger than half of an optimum, except on one event of small probability
for the entire update sequence.  Its running time includes all rebuilding
and all changes to the stored matching.  The guarantee is amortized in
expectation; a single update can take longer than a polylogarithmic amount
of time.

\begin{theorem}[Fully dynamic bipartite matching]\label{thm:mixed-main}
Fix positive constants \(c,h\) and a horizon \(T\le n^h\); this is the
assumed polynomial bound on the number of updates.  For every initial
bipartite graph and every oblivious sequence of \(T\) edge updates,
a randomized algorithm maintains an explicit matching \(M_t\) such that
\begin{equation}\label{eq:mixed-main-quality}
 |M_t|\ge
 \left(\frac12+\frac{1}{5000D^2}\right)\nu(G_t)
\end{equation}
by the subgraph-preservation and extraction arguments below.  This bound
holds simultaneously at all settled states with probability at least
\(1-n^{-c}\).  For a fixed polynomial \(P_{c,h}\), the expected total work
is at most
\[
 (n+m_0+T)P_{c,h}\bigl(\log(3n)\bigr),
\]
by the rebuilding and extraction accounting; the same polynomial may be
chosen to bound space by \(n^2P_{c,h}(\log(3n))\).
Mate queries take constant time, and enumerating the matching takes time
linear in its size.
\end{theorem}

\paragraph{How the guarantee is proved.}
We maintain several subgraphs, one for each candidate scale of the
optimum.  Each such subgraph is the union of a short hierarchy of
auxiliary graphs and surviving selected edges.  Lemma~\ref{lem:mixed-tests}
shows that a sparse family of vertex-copy constructions preserves the
information needed by any cover argument.
Lemma~\ref{lem:mixed-frozen} uses that information to obtain a quadratic
gain from one suitably large selected matching.  The hierarchy supplies
such a level, or a residual graph small enough to retain in full.
Finally, the output routine periodically computes a matching in the
appropriate maintained subgraph and keeps its surviving edges between
computations.  This last step is necessary: the existence of a large
matching in a subgraph alone would not provide an explicit dynamic
matching.

Since
\[
 D=\Theta\!\left(\frac{\log(3n)}{\log\log(3n)}\right),
\]
by the definitions of \(R_0\) and \(D\) in
\eqref{eq:mixed-depth}, the approximation factor is
\[
 \frac{1}{\,1/2+1/(5000D^2)\,}
 =2-\Omega(D^{-2}).
\]
The equality follows by taking the reciprocal of the retained fraction
in \eqref{eq:mixed-main-quality} and subtracting the resulting expression
from two.  Thus the improvement below two has order
\((\log\log(3n)/\log(3n))^2\).

\subsection{Auxiliary subgraphs from vertex copies}
\label{subsec:mixed-tests}

A maximal matching need not contain more than half of an optimum.  Here
we use maximality for a different purpose: it tells us which endpoint
copies must already be matched whenever a physical edge is absent from
an auxiliary subgraph.  Counting these copies against a vertex cover
will bound how many edges of an optimum can avoid that cover.
Varying the numbers of left and right copies makes this bound effective
for covers with very different sizes on their two sides.

\paragraph{Construction.}
Let \(J\) be bipartite and let \(\delta\) be a real number strictly
between zero and one quarter.  Define the integer
\(B=\lceil1/\delta\rceil\), which sets the accuracy of the copy ratios.
For each integer \(j\) from one through \(B\), form two auxiliary graphs:
one has \(j\) copies of each left vertex and \(B\) copies of each right
vertex, and the other reverses these two multiplicities.  In each graph,
a physical edge of \(J\) is replaced by every edge between its two
sets of copies.  Choose an arbitrary maximal matching in each auxiliary
graph.  Project each chosen edge to its original edge of \(J\), and let
\(\mathcal T_\delta(J)\) denote the union of the projected edges.
Although a projection can contain several edges incident to one vertex,
it is a subgraph of \(J\).  No randomness is needed for its guarantee.

For a graph \(W\), let \(\Delta(W)\) denote its maximum degree.  The
next lemma has two roles: its cover inequality gives the approximation
argument, and its size and degree bounds make later extraction inexpensive.
The reference value \(v\) permits us to express the additive error using
a convenient upper bound on the optimum.

\begin{lemma}[Vertex copies and covers]\label{lem:mixed-tests}
For the construction above, let \(X\cup Y\) be a vertex cover of
\(\mathcal T_\delta(J)\), with \(X\) on the left and \(Y\) on the right.
Let \(x,y\) be their respective sizes.  Every matching \(U\) of \(J\)
avoiding \(X\cup Y\), and every real \(v\) at least \(x+y\), satisfy
\begin{equation}\label{eq:mixed-test-inequality}
 |U|\le 2\sqrt{xy}+\delta v,
\end{equation}
by the counting and rounding lemmas below.  Moreover,
\begin{equation}\label{eq:mixed-test-size}
 |E(\mathcal T_\delta(J))|\le 2B^2\nu(J),
 \qquad
 \Delta(\mathcal T_\delta(J))\le 2B^2,
\end{equation}
where the first inequality follows by lifting a minimum vertex cover
of \(J\), and the second counts all copies of one physical vertex.
On a fixed vertex set, one physical edge update induces at most
\(2B^3\) edge updates in the auxiliary graphs.
\end{lemma}

\begin{algorithm}{Construct and maintain the auxiliary subgraphs}
\label{alg:mixed-tests}
\textbf{Input.} A bipartite graph \(J\) on a fixed vertex set and an
accuracy \(\delta\) strictly between zero and one quarter.
\textbf{Output.} The current edge union \(\mathcal T_\delta(J)\).
\begin{enumerate}
 \item Set \(B\) to \(\lceil1/\delta\rceil\).  For each integer \(j\)
 from one through \(B\), create the two auxiliary graphs with copy
 multiplicities \((j,B)\) and \((B,j)\) on the left and right.
 \item Replace every physical edge by all edges between its endpoint
 copies.  Initialize a maximal matching in each auxiliary graph.
 \item Project the chosen matching edges to edges of \(J\).  For each
 physical edge, store the number of chosen copies projecting to it.
 Include the edge in the union exactly when this count is positive.
 \item On a physical insertion or deletion, process every induced edge
 update in every auxiliary graph.  Each addition or removal of a chosen
 matching edge increments or decrements its projection count.  Expose
 the union only after all these operations are complete.
\end{enumerate}
\end{algorithm}

\paragraph{The counting argument.}
We first use just one choice of copy multiplicities.  If an edge has an
unmatched copy at both endpoints, those copies themselves form an edge;
maximality rules this out.  Thus every edge omitted by the cover has an
endpoint whose entire set of copies is matched.  The matching partners
of those copies must lie over the cover on the other side.  This is the
only combinatorial step in the cover inequality.

\begin{lemma}[One ratio of copy counts]\label{lem:mixed-copy-ratio}
Let \(b_L,b_R\) be positive integer copy counts, let \(r=b_L/b_R\),
which defines their ratio, and let \(W\) be the projection of a maximal
matching in the corresponding auxiliary graph of \(J\).
Let \(X\cup Y\) cover \(W\), with left and right sizes \(x,y\).
Every matching \(U\) of \(J\) avoiding this cover satisfies
\begin{equation}\label{eq:mixed-ratio-bound}
 |U|\le \frac{y}{r}+rx.
\end{equation}
The inequality counts disjoint sets of matched copies charged to the
opposite side of the cover.
\end{lemma}

\begin{proof}
For each edge of \(U\), choose an endpoint all of whose copies are
matched.  Such an endpoint exists by maximality, as explained above;
when both endpoints qualify, choose either one.
If the chosen endpoint is on the left, each of its \(b_L\) matching
partners lies over \(Y\): its own physical vertex is outside \(X\),
and the projected matching edge must meet the cover.
Distinct left endpoints chosen from \(U\) use disjoint matching partners,
because \(U\) and the auxiliary matching are both matchings.
There are only \(b_Ry\) copies over \(Y\), so the number of edges assigned
to the left is at most \(b_Ry/b_L\).
The symmetric argument assigns at most \(b_Lx/b_R\) edges to the right.
Adding these bounds proves \eqref{eq:mixed-ratio-bound}, because every
edge of \(U\) was assigned exactly once.
\end{proof}

Figure~\ref{fig:mixed-copies} gives a small example of this argument.
Let \(u,w\) be left vertices and \(v,z\) right vertices, with physical
edges \(uv,wv,uz\).  With one left copy and two right copies, the
auxiliary matching consisting of \(uv^{(1)}\) and \(wv^{(2)}\) is maximal.
Its projection is covered by the single physical vertex \(v\).
The edge \(uz\) avoids that cover, but its left endpoint is already
matched to a copy over \(v\), exactly as the proof requires.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
 vertex/.style={circle,draw,fill=white,minimum size=6mm,inner sep=0pt},
 cover/.style={vertex,fill=blue!15},
 chosen/.style={line width=1.2pt,blue!60!black},
 other/.style={dashed,gray!80}]
 \node[font=\small\bfseries] at (1.3,1.7) {Physical graph};
 \node[vertex] (u) at (0,.4) {\(u\)};
 \node[vertex] (w) at (0,-1.1) {\(w\)};
 \node[cover] (v) at (2.5,.4) {\(v\)};
 \node[vertex] (z) at (2.5,-1.1) {\(z\)};
 \draw[chosen] (u)--(v);
 \draw[chosen] (w)--(v);
 \draw[other] (u)--(z);
 \node[font=\small\bfseries] at (7.5,1.7) {One left copy, two right copies};
 \node[vertex] (uc) at (5.4,.4) {\(u\)};
 \node[vertex] (wc) at (5.4,-1.1) {\(w\)};
 \node[cover] (vone) at (8.2,.65) {\(v^{(1)}\)};
 \node[cover] (vtwo) at (9.7,.65) {\(v^{(2)}\)};
 \node[vertex] (zone) at (8.2,-1.1) {\(z^{(1)}\)};
 \node[vertex] (ztwo) at (9.7,-1.1) {\(z^{(2)}\)};
 \draw[other] (uc) to[bend left=28] (vtwo);
 \draw[other] (uc)--(zone);
 \draw[other] (uc)--(ztwo);
 \draw[other] (wc)--(vone);
 \draw[chosen] (uc)--(vone);
 \draw[chosen] (wc)--(vtwo);
\end{tikzpicture}
\caption{Thick solid edges form the chosen auxiliary matching on the
right and its projection on the left; dashed edges are not selected.
Shaded vertices are the cover vertex and its copies.  The omitted edge
\(uz\) has an endpoint whose copies are all matched, allowing its charge
to the cover.  The projected edges on the left need not form a matching.}
\label{fig:mixed-copies}
\end{figure}

\paragraph{Approximating the best ratio.}
The expression in \eqref{eq:mixed-ratio-bound} is smallest when the two
summands balance.  We do not know the eventual cover, so we maintain a
fixed set of ratios that approximates this balance for every cover at
once.  Rounding upward is useful because it can increase one summand
but only decrease the other.

\begin{lemma}[Rounding the ratio]\label{lem:mixed-copy-grid}
For any nonnegative real \(x,y\), there is a ratio \(r\) in the family
of \(j/B\) and \(B/j\), with integer \(j\) from one through \(B\),
such that
\[
 \frac{y}{r}+rx\le 2\sqrt{xy}+\delta(x+y).
\]
This inequality follows by rounding the minimizing ratio upward on the
side with the larger cover, as shown next.
\end{lemma}

\begin{proof}
First suppose \(x\ge y>0\); the first inequality selects a left side
at least as large as the right, and the second assumes that the right
side is positive.
Define
\[
 r_* = \sqrt{y/x},\qquad r=\frac{\lceil Br_*\rceil}{B}.
\]
The first equality defines the positive ratio that balances the two
summands.  The second defines its upward rounding to the first family
of available ratios.  Because \(r_*\) is at most one, this family
indeed contains the chosen ratio.  Moreover,
\[
 rx\le\sqrt{xy}+\frac{x}{B},\qquad
 \frac{y}{r}\le\sqrt{xy}.
\]
The first inequality uses that upward rounding changes the ratio by at
most \(1/B\).  The second uses that increasing a positive denominator
cannot increase its quotient.  Therefore
\[
 \frac{y}{r}+rx\le2\sqrt{xy}+\frac{x}{B}
                  \le2\sqrt{xy}+\delta(x+y).
\]
The first inequality adds the preceding two bounds.  The second uses
the rounding definition of \(B\) and nonnegativity of \(x,y\).
If \(y\) is zero and \(x\) positive, choose \(r=1/B\), which selects
the smallest ratio; its first summand vanishes and the same final bound
holds.  If \(y\) is larger than \(x\), exchange the roles of the two
sides and choose the reciprocal of the ratio just constructed.  The
second family contains that reciprocal.  If both sides have size zero,
any available ratio makes both sides of the asserted inequality zero.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mixed-tests}]
A cover of the union covers each projected auxiliary matching.
Apply Lemma~\ref{lem:mixed-copy-ratio} to the ratio supplied by
Lemma~\ref{lem:mixed-copy-grid}.  The latter lemma bounds the cover
error by \(\delta(x+y)\), which is at most \(\delta v\) by the
assumed reference bound.  This proves \eqref{eq:mixed-test-inequality}
for every cover and every avoiding matching simultaneously.

For the edge bound, K\H{o}nig's theorem gives a cover of \(J\) with
\(\nu(J)\) vertices.  Its lift covers every auxiliary graph and has
at most \(B\nu(J)\) vertices.  Thus each auxiliary matching has at
most that many edges.  Summing over the \(2B\) graphs gives the first
inequality in \eqref{eq:mixed-test-size}; projecting or taking a union
can only reduce the number of distinct edges.

For the degree bound, the total number of copies of a fixed physical
vertex is
\[
 \sum_{j=1}^{B}(j+B)
 =\frac{3B^2+B}{2}\le2B^2.
\]
The index range enumerates all \(B\) choices of multiplicities.
The equality sums the two families.  The inequality follows because
\(B\) is a positive integer.  Each copy meets at most one chosen
matching edge, proving the second inequality in
\eqref{eq:mixed-test-size}.
Finally, the number of auxiliary edges representing one physical edge is
\begin{equation}\label{eq:mixed-clone-expansion}
 2\sum_{j=1}^{B}jB=B^2(B+1)\le2B^3.
\end{equation}
The index range again enumerates the \(B\) choices;
the equality evaluates the sum for both orientations of the copy
counts, and the inequality uses positivity of the integer \(B\).
Each physical insertion or deletion produces exactly one update per
such auxiliary edge.
\end{proof}

We maintain each ordinary maximal matching using Solomon's algorithm
\cite{Solomon16}.  It always maintains a valid maximal matching, and
its total update work has the stated expectation for an oblivious
sequence.  Changes in projection counts are charged to changes in the
chosen auxiliary matching edges.  In our application, the fixed vertex
sets and their lifetimes are determined without inspecting these
maximal matchings.  Conditioning on all randomness used to construct
the hierarchy therefore fixes each auxiliary update sequence
independently of that maximal-matching instance's private coins.
Lemma~\ref{lem:mixed-work} uses this independence when accounting for
expected work.

\subsection{Why fixed endpoint sets give a gain}
\label{subsec:mixed-frozen}

At a rebuild, the algorithm selects a matching and keeps its left and
right endpoint sets fixed until that level is rebuilt again.  The selected pairs are those chosen at this rebuild; their identities
do not change during this interval.  An original edge is retained only
until its first deletion.  If it is later reinserted, it can belong to an
auxiliary subgraph, but it does not become a retained selected edge again.
Thus the number of lost selected edges counts distinct first deletions.

The useful construction consists of the surviving selected edges and two
auxiliary unions.  One union is built after deleting the fixed left
endpoints, and the other after deleting the fixed right endpoints.
A cover must pay for every surviving selected edge.  That payment removes
vertices from different sides of the two auxiliary cover inequalities.
The resulting two inequalities cannot both attain their largest possible
values; their combined deficit is the source of the quadratic gain.

\paragraph{Setup for the local argument.}
Fix an accuracy \(\delta\) strictly between zero and one quarter.
Let \(J\) be a bipartite graph with positive matching number.  Let
\(F\) consist of \(s\) disjoint left--right pairs, with left endpoint
set \(P\) and right endpoint set \(Q\).  Exactly \(s-d\) of their
original edges are retained in \(J\), and the other \(d\) pairs need
not be edges of the current graph.  Let \(H\) be a subgraph of \(J\)
containing those retained edges and both
\(\mathcal T_\delta(J-P)\) and \(\mathcal T_\delta(J-Q)\).
Let \(v\) be a real reference value at least \(\nu(J)\).
With this setup, the result has a short statement.

\begin{lemma}[Gain from fixed endpoint sets]\label{lem:mixed-frozen}
The subgraph \(H\) satisfies
\begin{equation}\label{eq:mixed-frozen}
 \nu(H)\ge\frac{\nu(J)}2+
 \frac{(s-d)^2}{32\nu(J)}-\frac{d+\delta v}{2}.
\end{equation}
The inequality follows by combining the two cover bounds with the
quadratic deficit proved below; deletions and copy-ratio rounding
contribute the two terms in the final subtraction.
\end{lemma}

\paragraph{Proof plan.}
We analyze a minimum vertex cover of \(H\), whose size equals the
matching number by K\H{o}nig's theorem.  A maximum matching of \(J\)
has many edges outside this cover.  Removing \(P\) or \(Q\) loses
only edges incident to the corresponding fixed endpoints, so
Lemma~\ref{lem:mixed-tests} bounds those remaining edges in two ways.
We first establish the numerical fact that the two square-root terms
have a combined quadratic deficit.  We then insert the endpoint counts
and handle the possible empty cover separately.

The following elementary lemma is stated separately to keep the
combinatorial argument visible.  Let \(x,y\) be nonnegative cover-side
sizes and let \(a,b\) be nonnegative amounts removed from those sides.
Assume \(a\le x,\ b\le y\); the first inequality makes the
left-side difference nonnegative, and the second does the same on the
right, so all square roots below are defined.  Define \(c_0=x+y\), which
defines the total cover size, and suppose it is positive.  Define
\begin{equation}\label{eq:mixed-root-definition}
 J_0=(\sqrt{x-a}-\sqrt y)^2+(\sqrt x-\sqrt{y-b})^2.
\end{equation}
The equality defines the sum of the two squared differences.

\begin{lemma}[The combined deficit]\label{lem:mixed-root-separation}
With the preceding definitions,
\begin{equation}\label{eq:mixed-deficit-lower}
 J_0\ge\frac{(x-y-a)^2+(x-y+b)^2}{4c_0}
       \ge\frac{(a+b)^2}{8c_0}.
\end{equation}
The first inequality follows by rationalizing both differences of
square roots.  The second bounds a sum of two squares by half the
square of their difference.
\end{lemma}

\begin{proof}
For the first square in \(J_0\), rationalization gives
\[
 (\sqrt{x-a}-\sqrt y)^2
 =\frac{(x-y-a)^2}{(\sqrt{x-a}+\sqrt y)^2}
 \ge\frac{(x-y-a)^2}{4c_0}
\]
whenever the denominator is positive.  The equality multiplies the
difference by its conjugate.  The inequality uses that each square-root
argument is at most \(c_0\), so the denominator is at most \(4c_0\).
If both arguments are zero, the square and its asserted lower bound
are zero.  The same argument for the second square proves the first
inequality of \eqref{eq:mixed-deficit-lower}.
The two numerator expressions differ by \(a+b\) in absolute value.
The sum of their squares is at least half the square of this difference,
by nonnegativity of the square of their sum.  Dividing this bound by
\(4c_0\) proves the second inequality.
\end{proof}

\paragraph{Endpoint counts.}
Take a minimum vertex cover \(C\) of \(H\), and let \(X,Y\) be its left
and right parts.  Define
\[
 x=|X|,\qquad y=|Y|,\qquad c_0=x+y=\nu(H).
\]
The first equality defines the left cover size.  The second defines the
right cover size.  The third defines their total.  The fourth follows
from K\H{o}nig's theorem for the bipartite
graph \(H\).  Fix a maximum matching of \(J\).  Let \(U\) be the subset
of its edges with neither endpoint in \(C\), and let \(k\) be the size
of \(U\).  Let \(a,b\) be the numbers of cover vertices in \(P,Q\),
respectively, and let \(q_P,q_Q\) be the numbers of endpoints of \(U\)
in these sets.  Write \(q=q_P+q_Q\), defining the total number of such
endpoints; an edge with both endpoints fixed contributes twice.

The three counts have different roles.  The cover size bounds how many
optimum edges can disappear when we form \(U\).  The surviving selected
edges force cover vertices in \(P\cup Q\).  Finally, because \(U\)
avoids the cover, its fixed endpoints must use the remaining vertices
of these sets.  We record these observations together.

\begin{lemma}[Charging the fixed endpoints]\label{lem:mixed-endpoint-counts}
For the notation just introduced,
\begin{equation}\label{eq:mixed-outside-cover}
 k\ge\nu(J)-c_0,
\end{equation}
because each cover vertex meets at most one edge of the fixed maximum
matching.  Furthermore,
\begin{equation}\label{eq:mixed-endpoint-charge}
 a+b\ge s-d,\qquad q\le2s-a-b,\qquad a+b-q\ge-2d.
\end{equation}
The first inequality counts disjoint retained edges met by the cover.
The second counts the fixed endpoints outside that cover.  The third
combines the first two inequalities.
\end{lemma}

\begin{proof}
Deleting every edge incident to a cover vertex removes at most \(c_0\)
edges from the fixed maximum matching, proving
\eqref{eq:mixed-outside-cover}.  Each of the \(s-d\) retained pairs
is an edge of \(H\) and therefore requires a distinct endpoint in \(C\).
This proves the first inequality in \eqref{eq:mixed-endpoint-charge}.
There are \(2s\) fixed endpoints, of which exactly \(a+b\) lie in the
cover.  Endpoints of \(U\) are distinct and avoid the cover, proving the
second inequality.  Finally,
\[
 a+b-q\ge2(a+b-s)\ge-2d.
\]
The first inequality substitutes the just-established upper bound on
\(q\).  The second substitutes the lower bound on \(a+b\) from the
retained pairs.
\end{proof}

Figure~\ref{fig:mixed-frozen} summarizes how these same endpoint sets
enter the two auxiliary bounds.  For a simple numerical illustration,
if every pair survives and the cover chooses exactly one endpoint per
pair, then \(a+b=s\), because the pairs are disjoint.  The charge from
uncovered optimum edges cannot exceed this number, and the positive
quadratic term in \eqref{eq:mixed-deficit-lower} remains.  Allowing
missing pairs costs only the explicit deletion term in
\eqref{eq:mixed-endpoint-charge}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
 box/.style={draw,rounded corners=2pt,align=center,inner sep=6pt}]
 \node[box,text width=8.3cm] (seed) at (0,0)
  {Current graph \(J\), and a minimum cover \(X\cup Y\) of \(H\)\\
   \(U\) is the part of an optimum matching avoiding that cover.\\
   Fixed endpoint sets: \(P\) on the left, \(Q\) on the right.};
 \node[box,text width=5.1cm] (left) at (-3.05,-2.65)
  {Delete the left endpoints \(P\)\\
   Cover sizes: \(x-a\) and \(y\)\\
   Remaining edges of \(U\): \(k-q_P\)};
 \node[box,text width=5.1cm] (right) at (3.05,-2.65)
  {Delete the right endpoints \(Q\)\\
   Cover sizes: \(x\) and \(y-b\)\\
   Remaining edges of \(U\): \(k-q_Q\)};
 \draw[->] (seed.south west)--(left.north);
 \draw[->] (seed.south east)--(right.north);
\end{tikzpicture}
\caption{Both auxiliary bounds use the same cover and the same optimum
matching.  Cover vertices in \(P\) and \(Q\) reduce opposite sides of
the two bounds.  Retained selected edges force enough such cover vertices
to produce a positive quadratic deficit.  Vertex sets remain fixed even
when an original selected edge is deleted.}
\label{fig:mixed-frozen}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{lem:mixed-frozen}]
Use the cover and endpoint counts introduced above.
The restrictions of \(C\) cover the two auxiliary unions.  Each cover
has size at most \(c_0\), which is at most \(\nu(J)\) because \(H\)
is a subgraph of \(J\).  Thus the reference value \(v\) satisfies the
hypothesis of Lemma~\ref{lem:mixed-tests} in both applications.
That lemma gives
\[
 k-q_P\le2\sqrt{(x-a)y}+\delta v,\qquad
 k-q_Q\le2\sqrt{x(y-b)}+\delta v.
\]
The first inequality applies to the restriction of \(U\) after deleting
\(P\); it removes exactly \(q_P\) edges because \(P\) lies on one side.
The second applies after deleting \(Q\) and removes exactly \(q_Q\)
edges for the same reason.
Define \(J_0\) from these counts by
\eqref{eq:mixed-root-definition}.  Adding the two inequalities yields
\begin{equation}\label{eq:mixed-root-deficit}
 2k-q\le2c_0-a-b-J_0+2\delta v.
\end{equation}
The inequality expands both squared differences defining \(J_0\),
uses the definition of \(c_0\), and adds the two rounding errors.

First suppose the cover is nonempty.  Applying
Lemma~\ref{lem:mixed-endpoint-counts} in
\eqref{eq:mixed-root-deficit} gives
\[
 4c_0\ge2\nu(J)+J_0-2d-2\delta v.
\]
The inequality substitutes the lower bound on \(k\), moves the cover
terms to the left, and uses the lower bound on \(a+b-q\).
Since the total cover size is positive,
Lemma~\ref{lem:mixed-root-separation} applies.  Consequently,
\[
 4c_0\ge2\nu(J)+\frac{(s-d)^2}{8\nu(J)}-2d-2\delta v.
\]
The inequality uses the combined-deficit bound, the lower bound on
\(a+b\) from retained pairs, and the upper bound \(\nu(J)\) on
\(c_0\).  Dividing by four and recalling that \(c_0\) is the matching
number of \(H\) proves \eqref{eq:mixed-frozen} in this case.

If the cover is empty, no pair is retained, so \(s=d\), because every
retained pair would require a cover vertex.  Also, \(U\) is the whole
chosen maximum matching of \(J\).  The combined bound
\eqref{eq:mixed-root-deficit}, with its zero cover terms, implies
\[
 \nu(J)\le s+\delta v=d+\delta v.
\]
The inequality uses that at most \(2s\) endpoints of \(U\) lie among
the fixed endpoints.  The equality substitutes the absence of retained
pairs.  The right side of \eqref{eq:mixed-frozen} is therefore
nonpositive, while \(\nu(H)\) is zero.  This proves the remaining case.
\end{proof}

\subsection{Maintaining the hierarchy between rebuilds}
\label{subsec:mixed-hierarchy}

The preceding lemma gives an improvement whenever a selected matching
contains a noticeable fraction of the current optimum.  We now explain
how to find such a matching without repeatedly scanning the whole graph.
At each level we sample edges and select a matching in the sample,
keeping its endpoint sets fixed.  If
this matching is large enough, we stop.  Otherwise we remove its
endpoints and continue in the remaining induced graph.  Sampling makes
that remaining graph substantially smaller.  When it becomes small
enough, we keep all its edges instead of sampling again.

Two choices make this construction suitable for both insertions and
deletions.  First, a level keeps the same vertex set until it is rebuilt;
only edges change within that set.  Second, the time between rebuilds
is measured in updates to the original graph, including updates whose
endpoints lie outside the level.  This gives a fixed upper bound on the
number of opportunities to delete a sampled matching edge.  We make
both choices explicit below.

\paragraph{Scales and error budgets.}
Recall the parameters \(\ell,R_0,D\) from
\eqref{eq:mixed-depth}, and fix the positive constants \(c,h\)
from Theorem~\ref{thm:mixed-main}.  Let a scale \(K\) be a positive
power of two no larger than \(2n\).  We maintain a hierarchy for
every sufficiently large scale.  At the time of extracting an output
matching, we will choose a scale within a factor of four of the current
optimum; maintaining all scales avoids using that choice to determine
the lifetimes of the auxiliary instances.

Let \(\delta\) be the error parameter, let \(A\) be the integer
controlling failure probabilities, and let \(K_{\min}\) be the
smallest permitted scale threshold.  Choose
\begin{equation}\label{eq:mixed-parameters}
 \delta=\frac{1}{10^8D^2},\qquad
 A=\left\lceil64(c+h+20)\right\rceil,\qquad
 K_{\min}=\left\lceil\frac{AD\ell}{\delta}\right\rceil .
\end{equation}
These equalities specify the three parameters: the first reserves an
error much smaller than the gain in the lemma for fixed endpoint sets, the second
allows a union bound over the promised update sequence, and the third
makes the loss budget at every maintained scale large enough for a
concentration bound.  Let \(B\) be the copy-count parameter of
Lemma~\ref{lem:mixed-tests}, chosen as
\[
 B=\lceil1/\delta\rceil .
\]
This equality applies that lemma's rounding convention.  We maintain
hierarchies only for scales at least \(K_{\min}\); smaller matching
sizes are treated directly in Section~\ref{subsec:mixed-extraction}.

Fix a maintained scale \(K\).  Let \(z\) be its permitted number
of deleted selected edges per level, and let \(M_{\mathrm{cut}}\)
be the edge threshold for storing a residual graph in full.  Set
\begin{equation}\label{eq:mixed-cutoff}
 z=\frac{\delta K}{D},\qquad
 M_{\mathrm{cut}}=2AR_0K\ell .
\end{equation}
The first equality divides the total loss budget among at most \(D\)
levels; the second sets the terminal threshold to twice the numerator
of the sampling probability used below.  In particular,
\[
 z\ge A\ell .
\]
This inequality follows from the restriction on \(K\) and the
definition of \(K_{\min}\).

\paragraph{The state of one level.}
The hierarchy is a path.  Let positive integers \(i\) index its levels
from the root downward.  Level \(i\) has a fixed vertex set
\(V_i\) and a birth time \(\tau_i\).  Define its current graph
\(J_i(t)\) and its birth edge count \(m_i\) by
\[
 J_i(t)=G_t[V_i],\qquad m_i=|E(J_i(\tau_i))| .
\]
The first equality specifies the induced graph maintained by the level;
the second records its edge count when this instance was created.  The
root uses all physical vertices.  Each level stores its current edge
set, including edges that were inserted after its birth.

A level whose birth edge count is at most \(M_{\mathrm{cut}}\)
is \emph{terminal}: it contributes every current edge of its induced
graph and has no child.  For a nonterminal level, define \(p_i\) as the
probability of independently sampling each birth edge, choosing
\begin{equation}\label{eq:mixed-sample-probability}
 p_i=\frac{AR_0K\ell}{m_i}<\frac12 .
\end{equation}
The equality defines the probability; the strict inequality follows
because this level's birth edge count exceeds the terminal threshold.
We scan the sampled edges in a fixed order and greedily construct a
matching, stopping when it has \(K\) edges or the scan ends.  Denote
the resulting matching by \(F_i\), its size by \(s_i\), and its
left and right endpoint sets by \(P_i\) and \(Q_i\).  Let \(S_i\)
denote the union of those endpoint sets.  These sets remain fixed for
the lifetime of the level.

The level contributes the two auxiliary subgraphs
\[
 \mathcal T_\delta(J_i(t)-P_i)
 \quad\text{and}\quad
 \mathcal T_\delta(J_i(t)-Q_i)
\]
and the edges of \(F_i\) that have not suffered a deletion since
birth.  These are the retained selected edges.
After an original edge is deleted, a subsequent insertion of the same
edge does not restore it to this list.  The insertion is still processed
normally in the induced and auxiliary graphs.  This convention makes
the number of lost selected edges depend only on first deletions.

Let \(q_i\) be the maximum lifetime of this nonterminal instance,
measured in physical updates.  Choose
\begin{equation}\label{eq:mixed-clock}
 q_i=\left\lfloor\frac{z}{8p_i}\right\rfloor
     =\left\lfloor\frac{\delta m_i}{8AR_0D\ell}\right\rfloor .
\end{equation}
The first equality chooses a lifetime during which the expected number
of sampled edges exposed to a deletion is at most one eighth of the
loss budget.  The second substitutes the definitions of \(z\) and
\(p_i\).  The quantity inside the floor exceeds \(A\ell/4\),
because \(z\) is at least \(A\ell\) and \(p_i\) is below one
half.  Our choices of \(A\) and \(\ell\) make this quantity at
least two, so every lifetime is positive.  An ancestor rebuild can
end the lifetime earlier.

\paragraph{Descending or stopping.}
If \(F_i\) reaches the cap of \(K\) edges, we stop the path at
this nonterminal level.  Otherwise we scan the current residual after
removing \(S_i\).  A child is created only if that residual has at
most \(m_i/(2R_0)\) edges.  If this test fails, we flag the birth
as unsuccessful and stop the path, while retaining the already
constructed level and its auxiliary graphs.  Thus the algorithm is
defined even on an unsuccessful execution.  The test ensures a short
hierarchy and bounded work on every execution; its failure probability
is analyzed separately.

Let \(H_K\) be the subgraph consisting of the union of all current
auxiliary edges, retained selected edges, and terminal edges at scale
\(K\).  An edge appearing in several contributions is stored once,
with a reference count recording the number of its contributions.

\begin{algorithm}{Build a hierarchy on a fixed vertex set}
\label{alg:mixed-build}
\textbf{Input.} The current induced graph \(J\), its fixed vertex
set \(V\), a maintained scale \(K\), and the current physical time.
\textbf{Output.} A new level, its descendants, and their contributions
to \(H_K\).
\begin{enumerate}
 \item Record the birth time and the current edge count.  If that count
 is at most \(M_{\mathrm{cut}}\), make a terminal level, contribute
 all current edges to \(H_K\), and return.
 \item Sample the birth edges with the probability in
 \eqref{eq:mixed-sample-probability}.  In the fixed edge order,
 greedily select sampled edges until the matching has \(K\) edges
 or all sampled edges have been scanned.  Store its endpoint sets
 and mark its original edges retained.
 \item Initialize Algorithm~\ref{alg:mixed-tests} on the induced
 graph omitting the fixed left endpoints and on the induced graph
 omitting the fixed right endpoints.  Add both auxiliary edge sets
 and the retained selected edges to \(H_K\).  Schedule this level's
 deadline after the number of physical updates in
 \eqref{eq:mixed-clock}.
 \item If the selected matching has \(K\) edges, return.  Otherwise
 form the residual after deleting both fixed endpoint sets.  If it
 has more than \(m_i/(2R_0)\) edges, flag this birth as unsuccessful
 and return; this is the explicit shrinkage test.  If the test passes,
 recursively build the child on this residual at the same scale and
 physical time.
\end{enumerate}
\end{algorithm}

\begin{algorithm}{Process one physical update at a maintained scale}
\label{alg:mixed-update}
\textbf{Input.} One physical edge insertion or deletion, after the
physical time has advanced by one.
\textbf{Output.} The updated hierarchy and its current subgraph \(H_K\).
\begin{enumerate}
 \item Starting at the root, update the edge set of each level whose
 fixed vertex set contains both endpoints.  At a nonterminal level,
 forward the update to each of its two auxiliary families whose
 vertex set contains both endpoints.  A deletion of a retained selected
 edge permanently removes its contribution as a selected edge for this
 lifetime.  Descend to the child exactly when neither endpoint is
 a fixed endpoint of its parent.  At a terminal level, update its
 full-edge contribution.
 \item Complete all induced copy-edge updates and all changes to
 projected-edge reference counts.
 \item Check every active level's deadline, even when the physical
 update was outside that level's vertex set.  Also check whether a
 terminal has more than \(2M_{\mathrm{cut}}\) current edges; this
 is the terminal's rebuilding condition.  Among levels meeting either
 rebuilding condition, choose the shallowest.  If one exists, remove
 its current contributions and descendants, and rebuild its subtree
 from its current induced graph using Algorithm~\ref{alg:mixed-build}.
 \item Expose the resulting union \(H_K\).  The state is now settled
 for this scale.
\end{enumerate}
\end{algorithm}

\paragraph{A lifetime example.}
Let \(u\) and \(v\) be the left and right endpoints of a selected
edge.  Figure~\ref{fig:mixed-lifetime} illustrates its treatment
within one level.  Deleting this edge changes the contribution of the selected edge,
but leaves both omitted endpoint sets and the child's vertex set
unchanged.  Reinserting the edge also leaves those vertex sets
unchanged.  Only a rebuild chooses new fixed endpoints.  This is why
each auxiliary maximal-matching algorithm sees ordinary edge updates
on one fixed vertex set.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},>=Stealth]
 \draw[->,thick] (0,0)--(12,0) node[right]{time};
 \foreach \x in {0.7,4.1,7.5,11} \draw (\x,-.10)--(\x,.10);
 \node[align=center,anchor=south,text width=2.8cm] at (.7,.35)
   {Level is born\\select the pair \(uv\)};
 \node[align=center,anchor=south,text width=2.5cm] at (4.1,.35)
   {Delete \(uv\)\\one selected edge is lost};
 \node[align=center,anchor=south,text width=2.5cm] at (7.5,.35)
   {Reinsert \(uv\)\\no selected edge is restored};
 \node[align=center,anchor=south,text width=2.1cm] at (11,.35)
   {Rebuild\\choose new pairs};
 \draw[line width=2pt,blue!55!black] (.7,-.5)--(4.1,-.5);
 \draw[line width=2pt,gray,dashed] (4.1,-.5)--(11,-.5);
 \node[anchor=north,align=center,text width=11cm] at (5.8,-.8)
   {The vertex sets of the two auxiliary graphs and the child stay fixed
    throughout the interval.  Every physical update advances the deadline.};
\end{tikzpicture}
\caption{A selected pair within one level's lifetime.  The blue segment
indicates when its original edge contributes as a selected edge.  An
ancestor's rebuild may end the interval before this level's deadline.}
\label{fig:mixed-lifetime}
\end{figure}

\paragraph{Representing and updating the induced graphs.}
The hierarchy must also support its scans within the claimed time.
Each level keeps a dictionary of its current edges, adjacency lists,
and an edge count.  A dictionary or a timestamped vertex entry records
membership in a fixed endpoint set.  Scanning a level's edges and
testing the endpoints constructs each of its two auxiliary input graphs
and, when needed, its child's graph.  Rebuilding that same level uses
its existing edge dictionary; it does not rescan its parent's larger
graph.  When a parent is rebuilt, the scans constructing its new
descendants are charged to that parent rebuild.

We initialize vertex entries only when an edge or a fixed endpoint
needs them.  This avoids clearing an array of length \(n\) whenever
a small induced graph is rebuilt.  More precisely, each auxiliary
maximal-matching instance has a fixed conceptual universe containing
all labeled copies of physical vertices.  A vertex not yet present in
the instance's dictionary is an isolated vertex in the default initial
state of Solomon's data structure: its level is \(-1\), it has no
mate, and its incidence lists are empty.  Its first access materializes
exactly that default state.  This changes only the representation, not
the conceptual vertex set or the algorithm's behavior.  Global size
parameters use the known conceptual universe size.  Balanced
dictionaries add a logarithmic factor to accesses, which is included
in the running-time bound.

The contribution of a projected physical edge is added or removed
when its corresponding copy-matching reference changes.  Reference
counts combine these contributions with retained selected edges and
terminal edges.  A linked list contains exactly the edges with a
positive reference count.  Consequently, the union can be listed
without traversing the much larger induced graphs.  Obsolete edge
entries are removed when their last use ends; deleting an isolated
vertex entry is charged once to the operation that created it.

\subsection{Depth, survival, and rebuilding cost}
\label{subsec:mixed-analysis}

The hierarchy has three obligations.  It must have few levels, few of
its selected edges may disappear before a rebuild, and its rebuilding
work must be affordable.  The first and third obligations hold on
every execution because the algorithm explicitly checks shrinkage.
Only the survival and successful-shrinkage statements use probability.
We prove these claims separately before combining them.

\paragraph{Depth.}
A newly created child is much smaller than its parent.  Later child
rebuilds also remain small: before the parent expires, only its bounded
number of physical updates can insert new edges into that child.

\begin{lemma}[Deterministic depth bound]\label{lem:mixed-depth-bound}
Every hierarchy has at most \(D\) levels, on every execution.
\end{lemma}

\begin{proof}
Consider a nonterminal parent whose birth edge count is \(m_i\).
Its lifetime satisfies
\begin{equation}\label{eq:mixed-clock-size}
 q_i\le\frac{\delta m_i}{8AR_0D\ell}
       \le\frac{m_i}{2R_0} .
\end{equation}
The first inequality removes the floor in \eqref{eq:mixed-clock}.
The second uses the parameter choices in \eqref{eq:mixed-parameters};
in particular, the small positive value of \(\delta\) is at most
\(4AD\ell\).
The initial child passes the explicit shrinkage test, so it starts
with at most \(m_i/(2R_0)\) edges.  Before the parent is rebuilt,
at most \(q_i\) additional edges can be inserted into the child's
fixed induced graph.  Every later birth of a child during this parent
lifetime therefore has at most \(m_i/R_0\) edges, by adding the
two preceding bounds.  The root has at most \(n^2\) edges because
the physical graph is simple.  Repeatedly dividing birth edge counts
by \(R_0\) forces a terminal within \(D\) levels, by
\eqref{eq:mixed-depth}.  A failed shrinkage test only stops the path
earlier.
\end{proof}

\paragraph{One birth.}
An uncapped greedy matching covers all sampled edges.  If its endpoints
leave a large part of the original graph uncovered, every edge of that
large part must have escaped the sample.  There are few enough possible
endpoint sets to rule this out by a union bound.  The survival argument
is different: only a bounded number of birth edges can be deleted before
the deadline, and each is sampled independently with the known probability.

\begin{lemma}[Failure probability at one birth]\label{lem:mixed-one-birth}
Condition on the complete history before a nonterminal level is born.
Each of the following events has conditional probability at most
\(n^{-(c+h+10)}\): its shrinkage test fails; or more than \(z\)
of its original selected edges suffer a deletion before its deadline.
\end{lemma}

\begin{proof}
Conditioning fixes the birth graph, the time, the vertex set, and
\(p_i\), before this level's fresh edge coins are drawn.
If the greedy matching has fewer than \(K\) edges, its at most
\(2K\) endpoints cover every sampled edge.  Fix any possible endpoint
set leaving more than \(m_i/(2R_0)\) birth edges uncovered.  Its
probability of covering the whole sample is at most
\[
 (1-p_i)^{m_i/(2R_0)}
 \le \exp\!\left(-\frac{p_im_i}{2R_0}\right)
 =\exp(-AK\ell/2) .
\]
The inequality uses the elementary bound on independent Bernoulli
failure probabilities, and the equality substitutes
\eqref{eq:mixed-sample-probability}.  There are at most
\((2n)^{2K+1}\) subsets with at most \(2K\) vertices, by bounding
each possible subset size separately.  Thus the conditional probability
of a failed test is at most
\begin{equation}\label{eq:mixed-shrink-failure}
 (2n)^{2K+1}e^{-AK\ell/2}
 \le e^{-(A/2-3)K\ell}
 \le n^{-(c+h+10)} .
\end{equation}
For the first inequality, a positive integer \(K\) makes the exponent
\(2K+1\) at most \(3K\), and \(\ell\) bounds the natural
logarithm of \(2n\).  The second inequality uses the chosen value
of \(A\), the positivity of \(K\), and the fact that \(\ell\)
also bounds the natural logarithm of \(n\).

For the second event, consider the birth edges that have a first
deletion in the next \(q_i\) physical updates.  There are at most
\(q_i\) such edges.  Once the pre-birth history is fixed, this set
is fixed as well: the update sequence is oblivious, and both the
level's vertex set and its deadline were determined before its fresh
sampling coins.  Let \(X_i\) count sampled edges in this fixed set.
Every selected edge lost before the deadline is counted by \(X_i\),
although many edges counted by \(X_i\) need not enter the greedy
matching.  Its conditional expectation obeys
\[
 \mathbb{E}[X_i]\le p_iq_i\le z/8 .
\]
The first inequality counts at most \(q_i\) independent sampled
edges, and the second follows from the definition of the lifetime.
The Chernoff upper-tail bound now gives
\begin{equation}\label{eq:mixed-death-failure}
 \Pr[X_i>z]\le(e/8)^z\le n^{-(c+h+10)} .
\end{equation}
The comparison inside the event means that the sampled first-deletion
count exceeds the permitted loss \(z\).  The first outer inequality
applies the upper-tail estimate with mean at most one eighth of that
threshold.  The second outer inequality uses the lower bound
\(A\ell\) on \(z\) and the chosen value of \(A\).  Reinsertions
cannot increase the count of first deletions.  An ancestor rebuild
only shortens the actual lifetime, so it cannot increase this loss.
\end{proof}

The conditioning in this lemma explains the adversary assumption.
The deleted edges are fixed before the fresh sampling coins; no
assumption that the greedy matching itself is an independent sample
is made.  If future updates were chosen from the algorithm's output,
this fixed-set argument would require an additional justification.

\begin{lemma}[Depth and survival]\label{lem:mixed-survival}
Every hierarchy has at most \(D\) levels.  With probability at least
\(1-n^{-c}\), all shrinkage tests succeed throughout the prescribed
update sequence, and each active scale \(K\) has at most
\(\delta K\) lost selected edges in total.
\end{lemma}

\begin{proof}
The depth statement is Lemma~\ref{lem:mixed-depth-bound}.
Let \(S\) denote the number of dyadic scales no larger than \(2n\).
Initialization and each physical update create at most \(D\) levels
per scale, so there are at most \((T+1)DS\) births.  Both \(D\)
and \(S\) are at most \(n^2\), by their definitions and the
standing assumption of at least two vertices.  Applying
Lemma~\ref{lem:mixed-one-birth} to both events at every birth bounds
the probability of any failure by
\[
 2(T+1)DS\,n^{-(c+h+10)}
 \le4n^{-(c+6)}\le n^{-c} .
\]
The first inequality substitutes the polynomial horizon and the bounds
on \(D,S\), and uses that the horizon bound is at least one.  The
second uses that \(n\) is at least two.  These births may occur at
random times; the union bound remains valid because the conditional
bound in Lemma~\ref{lem:mixed-one-birth} is uniform over every
pre-birth history.  On the complementary event, each of at most
\(D\) active levels loses at most \(z\) selected edges.  Their
total is at most \(\delta K\), by the definition of \(z\).
\end{proof}

\paragraph{Charging scans and edge operations.}
We next bound the amount of work sent to auxiliary maximal-matching
instances, before using their randomized running-time guarantee.  An
\emph{edge operation} here means inserting or deleting an edge in a
stored induced graph or in one of its explicitly represented graphs
of vertex copies.  The following bound counts those input operations
and visits to edges during graph scans.  Random-bit generation and the
internal work of the matching data structures are accounted for in the
subsequent expected-time lemma.

\begin{lemma}[Construction and rebuilding volume]\label{lem:mixed-volume}
On every execution, the total number of scan visits and edge operations
across all hierarchies is at most
\((n+m_0+T)\operatorname{polylog} n\), with constants depending
only on \(c,h\).  Dictionary access adds only a logarithmic factor
to the cost of these operations.
\end{lemma}

\begin{proof}
Each physical update visits logarithmically many scales and at most
\(D\) levels at each scale.  The two auxiliary families at a level
receive at most \(4B^3\) copy-edge operations, by
\eqref{eq:mixed-clone-expansion}.  All these quantities are polynomial
in \(\log(3n)\), so ordinary updates have the required bound.

Building a level with birth edge count \(m_i\) scans its edges a
constant number of times and inserts their explicit copy expansions.
Building its entire subtree costs
\((1+m_i)\operatorname{polylog} n\): successful descents decrease
birth edge counts geometrically, and an unsuccessful test stops the
recursion.  The same estimate allows the at most \(D\) level headers.

To pay for a rebuild caused by a nonterminal level's own deadline,
observe that the floor in \eqref{eq:mixed-clock} loses a factor of
at most two because its argument is at least two.  Hence
\begin{equation}\label{eq:mixed-rebuild-rate}
 \frac{m_i}{q_i}\le\frac{16AR_0D\ell}{\delta} .
\end{equation}
This inequality is the reciprocal of that lower bound on the rounded
lifetime.  At expiration there are at most \(2m_i\) current edges,
because only \(q_i\) physical insertions could have occurred and
\eqref{eq:mixed-clock-size} bounds their number.  The new subtree's
construction can therefore be charged to the preceding \(q_i\)
physical updates using \eqref{eq:mixed-rebuild-rate}.  Completed
lifetimes at one depth are disjoint, so an update receives at most
one such charge per depth and scale.

A terminal is rebuilt for size only after its edge count rises from
at most \(M_{\mathrm{cut}}\) to more than
\(2M_{\mathrm{cut}}\).  This requires at least
\(M_{\mathrm{cut}}\) physical insertions during its lifetime.
The triggering update leaves at most \(2M_{\mathrm{cut}}+1\)
edges.  Charge its new subtree to those insertions.  These completed
terminal lifetimes are also disjoint at each depth.  A parent rebuild
discards an unfinished descendant lifetime; constructing the new
descendants is already paid by the parent's subtree cost.  Simultaneous
expiration events trigger only the shallowest rebuild.

Discarding the old subtree is affordable as well.  Its current induced
graphs are nested, so each has no more current edges than the rebuilt
level.  There are at most \(D\) such graphs, and each edge has only
polynomially many copy-edge representations.  Thus current edge records
can be removed within the same bound, with an additional factor of
\(D\) already permitted by \(\operatorname{polylog} n\).
Any remaining isolated vertex records are charged once to their earlier
creation.  Initialization costs
\((n+m_0)\operatorname{polylog} n\), and the disjoint-lifetime
charges cost \(T\operatorname{polylog} n\), as claimed.
\end{proof}

\begin{lemma}[Expected hierarchy work]\label{lem:mixed-work}
All hierarchies and their auxiliary families use expected total time
\[
 (n+m_0+T)P_{c,h}\bigl(\log(3n)\bigr)
\]
for a fixed polynomial \(P_{c,h}\), without conditioning on the
event in Lemma~\ref{lem:mixed-survival}.
\end{lemma}

\begin{proof}
Condition on all edge-sampling coins used to construct hierarchies.
The physical update sequence is fixed, and the construction and
rebuilding rules never inspect an auxiliary matching.  Therefore this
conditioning fixes every auxiliary instance's vertex set, lifetime,
and complete copy-edge update sequence independently of that instance's
private random choices.  Solomon's expected amortized bound
\cite{Solomon16} applies to each sequence, including the insertions
used to initialize the instance.  A change of a matched copy edge
changes only its own projected reference, so support maintenance is
charged to the work of the matching instances.  The dictionary
representation adds a logarithmic overhead, and record deletion is
charged to record creation.  Summing over the edge-operation volume in
Lemma~\ref{lem:mixed-volume} bounds this work.  Remove the conditioning
by taking expectation over the hierarchy coins.  Separately, conditional
on the history before each fresh birth-edge sample, its exact
rational-coin implementation in Section~\ref{subsec:mixed-closure}
takes expected constant word operations.  The deterministic bound on
scan visits in Lemma~\ref{lem:mixed-volume} pays for all these draws.
Adding their expected cost proves the assertion.
\end{proof}

\subsection{Why the retained subgraph contains a large matching}
\label{subsec:mixed-support}

We now connect the hierarchy to the inequality for fixed endpoint sets.  Only one
level needs to provide a gain over one half.  Selected pairs at earlier
levels have already had their endpoints removed from that level's
induced graph.  Appending their retained edges compensates for exactly
half of the possible loss caused by those removed vertices.  The
remaining issue is to show that some level either has many selected
pairs or stores a large matching in a terminal graph.

\paragraph{Recovering the contribution of earlier pairs.}
Removing both endpoints of one pair can destroy two edges of a maximum
matching.  Keeping the pair itself recovers one edge.  Thus, at the
one-half baseline, this removal and recovery cancel; only deletions of
the kept pair and the desired gain need to be tracked.

\begin{lemma}[Appending a prefix]\label{lem:mixed-prefix}
Let \(p\) disjoint selected pairs have been removed from a graph
\(G\), leaving the induced graph \(J\).  Suppose \(d'\) of
their original edges are no longer retained.  For any real number
\(g\), a retained matching of size at least \(\nu(J)/2+g\)
in \(J\) can be extended to one of size at least
\(\nu(G)/2+g-d'\) by appending the retained pair edges.
\end{lemma}

\begin{proof}
The retained pair edges are disjoint from one another and from \(J\).
Deleting the \(2p\) endpoints removes at most \(2p\) edges of any
matching.  Therefore the extended matching has size at least
\[
 p-d'+\frac{\nu(J)}2+g
 \ge p-d'+\frac{\nu(G)-2p}{2}+g
 =\frac{\nu(G)}2+g-d' .
\]
The inequality uses the vertex-deletion bound just stated.  The
equality cancels the contribution of the \(p\) pairs against half
the number of removed vertices.
\end{proof}

For example, consider four distinct vertices \(x,u,v,y\) on the
path in Figure~\ref{fig:mixed-prefix}.  Select its middle edge.
The two outer edges form a maximum matching, whereas deleting the
two middle vertices leaves no edge.  Retaining the selected edge
recovers exactly half the original matching size.  The lemma applies
this accounting to any number of disjoint pairs and also permits an
additional gain in the remaining graph.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
 vertex/.style={circle,draw,minimum size=7mm,inner sep=0pt}]
 \node[vertex] (x) at (0,0) {\(x\)};
 \node[vertex,fill=blue!12] (u) at (2.4,0) {\(u\)};
 \node[vertex,fill=blue!12] (v) at (4.8,0) {\(v\)};
 \node[vertex] (y) at (7.2,0) {\(y\)};
 \draw[line width=1.2pt] (x)--node[above]{optimum}(u);
 \draw[line width=2pt,blue!65!black] (u)--node[below]{selected pair}(v);
 \draw[line width=1.2pt] (v)--node[above]{optimum}(y);
 \node[align=center,text width=10cm] at (3.6,-1.1)
   {Remove the shaded vertices from the child; retain their pair edge
    outside the child.};
\end{tikzpicture}
\caption{Why earlier selected pairs preserve the one-half baseline.
Removing the two shaded vertices destroys two optimum edges; keeping
the middle edge recovers one.  The general proof also accounts for
selected edges deleted after their endpoints were fixed.}
\label{fig:mixed-prefix}
\end{figure}

\paragraph{Finding a useful level.}
Fix a settled time \(t\), and let \(\nu\) abbreviate the current
matching number \(\nu(G_t)\).  The next claim concerns a maintained
scale \(K\) for which \(\nu\) lies between \(K\) and \(4K\),
inclusively.  These scale conditions will be obtained from a separate
maximal matching at extraction time.

\begin{lemma}[A large set of pairs or a large terminal matching]
\label{lem:mixed-useful-level}
On the event in Lemma~\ref{lem:mixed-survival}, either some level
has at least \(\nu/(4D)\) selected pairs, or a terminal level's
current graph has matching number at least \(\nu/2\).
\end{lemma}

\begin{proof}
A level whose matching reached the cap \(K\) has at least
\(\nu/(4D)\) pairs, because the scale condition bounds \(\nu\)
by \(4K\) and \(D\) is at least one.  Suppose instead that every
level has fewer than \(\nu/(4D)\) pairs.  No level reached the
cap, and every shrinkage test succeeds on the stated event.  The
path therefore ends at a terminal.  Let \(p\) be the total number
of pairs before that terminal.  Since there are at most \(D\)
levels, \(p\) is less than \(\nu/4\).  Deleting their endpoints
leaves a matching of size at least \(\nu-2p\), by the
vertex-deletion argument of Lemma~\ref{lem:mixed-prefix}.  This
quantity exceeds \(\nu/2\), as required.
\end{proof}

The first alternative supplies a quadratic gain through
Lemma~\ref{lem:mixed-frozen}.  The following calculation isolates
its constants so that the final support lemma has a short proof.

\begin{lemma}[Gain from a level with many pairs]\label{lem:mixed-many-pairs}
Under the scale and event assumptions above, a level with at least
\(\nu/(4D)\) selected pairs certifies a matching in \(H_K\) of
size at least \(\nu/2+\nu/(2500D^2)\).
\end{lemma}

\begin{proof}
Let \(i\) be such a level, let \(s_i\) be its pair count,
let \(d_i\) count its lost selected edges, and let \(J_i\) be its
current induced graph.  The event in Lemma~\ref{lem:mixed-survival}
bounds \(d_i\) by \(\delta K\).  Thus
\[
 s_i-d_i\ge\frac{\nu}{4D}-\delta K
            \ge\frac{\nu}{8D} .
\]
The first inequality uses this level's pair count and the deletion
budget.  The second uses that \(K\) is at most \(\nu\) and
that our choice of \(\delta\) is at most \(1/(8D)\).
In particular, \(J_i\) contains a retained edge and has positive
matching number.  Its matching number is at most \(4K\), because
it is an induced subgraph of the physical graph at the chosen scale.
We may therefore use the reference value \(4K\) in
Lemma~\ref{lem:mixed-frozen}.  The positive term in that lemma obeys
\[
 \frac{(s_i-d_i)^2}{32\nu(J_i)}
 \ge\frac{\nu}{2048D^2} .
\]
This inequality substitutes the preceding lower bound on the number
of retained pairs and uses that \(\nu(J_i)\) is at most \(\nu\).

Let \(d'\) be the number of lost selected edges in the prefix before
level \(i\).  Append its retained edges by
Lemma~\ref{lem:mixed-prefix}.  The local error from
Lemma~\ref{lem:mixed-frozen} and this prefix loss satisfy
\[
 \frac{d_i+4\delta K}{2}+d'
 \le\frac{\delta K+4\delta K}{2}+\delta K
 \le4\delta\nu .
\]
The first inequality applies the total deletion budget separately
to \(d_i\) and \(d'\); the second adds those terms and uses
that \(K\) is at most \(\nu\).  Consequently,
\begin{equation}\label{eq:mixed-seed-gain}
 \nu(H_K)\ge\frac{\nu}{2}+
 \frac{\nu}{2048D^2}-4\delta\nu
 \ge\left(\frac12+\frac{1}{2500D^2}\right)\nu .
\end{equation}
The first inequality combines the bound for fixed endpoint sets and prefix
extension.  The second substitutes \(\delta\) from
\eqref{eq:mixed-parameters}; the reserved error is smaller than the
difference between the two displayed gain constants.
\end{proof}

\begin{lemma}[Support quality]\label{lem:mixed-support}
On the event in Lemma~\ref{lem:mixed-survival}, every maintained
scale \(K\) whose current optimum lies between \(K\) and
\(4K\) satisfies
\begin{equation}\label{eq:mixed-support-quality}
 \nu(H_K)\ge
 \left(\frac12+\frac{1}{2500D^2}\right)\nu(G_t) .
\end{equation}
The inequality follows from the two alternatives in
Lemma~\ref{lem:mixed-useful-level}, as proved below.
At every settled state, regardless of that event,
\begin{equation}\label{eq:mixed-support-size}
 |E(H_K)|\le4DB^2\nu(G_t)+DK+2M_{\mathrm{cut}} .
\end{equation}
This inequality counts auxiliary edges, selected edges, and terminal
edges separately.  The maintained edge list permits listing the
subgraph in time linear in its number of edges.
\end{lemma}

\begin{proof}
Retain the abbreviation \(\nu\) for \(\nu(G_t)\).
If a level has many pairs, Lemma~\ref{lem:mixed-many-pairs} proves
the quality bound.  Otherwise Lemma~\ref{lem:mixed-useful-level}
gives a terminal residual; denote its matching number by
\(\nu_{\mathrm{term}}\).  Its entire edge set is retained.
Applying Lemma~\ref{lem:mixed-prefix} to an optimum of that graph
gives a matching of size at least
\[
 \frac{\nu}{2}+\frac{\nu_{\mathrm{term}}}{2}-\delta K
 \ge\left(\frac34-\delta\right)\nu
 \ge\left(\frac12+\frac{1}{2500D^2}\right)\nu .
\]
The first inequality uses the lower bound of \(\nu/2\) on the
terminal optimum and the upper bound of \(\nu\) on \(K\).
The second uses the specified small value of \(\delta\) and
the fact that \(D\) is at least one.  This proves
\eqref{eq:mixed-support-quality}.

For the size bound, Lemma~\ref{lem:mixed-tests} gives at most
\(2B^2\nu(G_t)\) projected edges per auxiliary family, because
each auxiliary input is an induced subgraph of \(G_t\).  There
are two families per nonterminal level and at most \(D\) levels.
At most \(DK\) selected edges contribute.  Finally, a settled terminal
has at most \(2M_{\mathrm{cut}}\) edges, because
Algorithm~\ref{alg:mixed-update} rebuilds it as soon as this threshold
is exceeded.  Adding these three contributions proves
\eqref{eq:mixed-support-size} without a probability assumption.
\end{proof}

\subsection{Extracting and retaining an explicit matching}
\label{subsec:mixed-extraction}

The retained subgraph contains a large matching, but an explicit
algorithm must actually find and store one.  We do this periodically.
At each renewal, a separate maximal matching estimates the current
optimum and selects a suitable hierarchy.  We then run a short static
matching computation on that hierarchy's small edge list.  Between
renewals we retain the resulting physical edges, deleting an output
edge only when the physical graph deletes it.  A short renewal interval
bounds both the loss of output edges and the increase of the optimum.

\paragraph{Selecting the scale.}
Let \(F\) be an ordinary maximal matching of the physical graph,
maintained using independent random choices; denote its current size
by \(b\).  Maximality gives
\begin{equation}\label{eq:mixed-rank-estimate}
 b\le\nu(G_t)\le2b .
\end{equation}
The first inequality holds because \(F\) is a matching; the second
holds because its \(2b\) endpoints cover all physical edges.
If \(b\) is positive, choose \(K\) to be the largest power of
two not exceeding \(b\).  Then
\begin{equation}\label{eq:mixed-selected-scale}
 K\le b<2K,\qquad K\le\nu(G_t)<4K .
\end{equation}
The first inequality holds because the chosen power of two does not
exceed \(b\).  The second holds because the next power of two exceeds
\(b\), by maximality of that choice.  The next lower bound follows from the first inequality in
\eqref{eq:mixed-rank-estimate}, and the final upper bound follows
from its second inequality.  Thus a maintained selected scale meets
the assumptions of Lemma~\ref{lem:mixed-support}.

\paragraph{Small matching sizes.}
When the selected scale is below \(K_{\min}\), the matching number
is polynomial in the logarithm of \(n\).  We can then extract an
optimum from a small subgraph found directly from adjacency lists.
The reason is an exchange argument: a cover vertex with many retained
neighbors always has an unoccupied retained neighbor available if an
optimum uses an omitted edge.

\begin{lemma}[Small subgraph from a maximal matching]\label{lem:mixed-kernel}
Let \(F\) be a maximal matching of positive size \(b\) in a graph
\(G\).  At each endpoint of \(F\), retain any \(4b+1\) incident
edges, or all incident edges if there are fewer.  The union of these
edges has at most \(2b(4b+1)\) edges and preserves \(\nu(G)\).
\end{lemma}

\begin{proof}
The endpoints of \(F\) form a vertex cover, so every matching of
\(G\) has at most \(2b\) edges.  Among maximum matchings, choose
one, denoted by \(N\), that uses as few omitted edges as possible.
Suppose an omitted edge \(uv\) belongs to \(N\), and choose its
endpoint \(u\) in the cover.  There are \(4b+1\) retained
neighbors of \(u\), since otherwise every edge at \(u\) would
be retained.  The matching \(N\) occupies at most \(4b\)
vertices.  Choose a retained neighbor \(w\) of \(u\) that is
unmatched in \(N\).  Replacing \(uv\) by \(uw\) preserves the
matching size and decreases its number of omitted edges, a contradiction.
Finally, the edge bound counts at most \(4b+1\) choices for each
of the \(2b\) endpoints of \(F\).
\end{proof}

\paragraph{Static approximation on a listed graph.}
At a large scale, it is unnecessary to compute an exact optimum in
\(H_K\).  A bounded number of shortest-augmenting-path phases
already loses less than the error reserved for extraction.  After
these phases, any remaining augmenting path uses many current matching
edges, which limits how many disjoint improvements an optimum can have.

\begin{lemma}[Short static extraction]\label{lem:mixed-static}
For a bipartite graph with \(m\) explicitly listed edges, one can
find a matching of size at least \((1-\delta)\) times optimum in
\(O((1+m)/\delta)\) time, after indexing the nonisolated vertices.
\end{lemma}

\begin{proof}
Let \(J\) be the input graph and let \(\nu\) denote its matching
number.  Define the number \(k\) of permitted Hopcroft--Karp phases
by
\[
 k=\lceil1/\delta\rceil .
\]
This equality rounds the reciprocal accuracy upward.  Starting with
the empty matching, run \(k\) phases, or stop if no augmenting path
remains \cite{HK73}.  Each phase takes linear time in the listed
graph.  Let \(N\) be the resulting matching.  After \(k\) phases,
each remaining augmenting path contains at least \(k\) edges of
\(N\), by the strict increase in shortest augmenting-path length.
The symmetric difference with a maximum matching therefore gives
\[
 \nu-|N|\le\frac{|N|}{k} .
\]
The inequality counts vertex-disjoint augmenting components: their
number is at least the matching-size deficit, and each uses at least
\(k\) distinct edges of \(N\).  Rearranging yields
\[
 |N|\ge\frac{k}{k+1}\nu\ge(1-\delta)\nu .
\]
The first inequality rearranges the deficit bound, and the second
uses the definition of \(k\).  There are at most \(2m\)
nonisolated vertices, by endpoint counting, so indexing them and
performing the stated number of phases proves the time bound.
\end{proof}

\begin{algorithm}{Renew the output matching}
\label{alg:mixed-extract}
\textbf{Input.} The settled physical graph, its maximal matching
\(F\), and all maintained hierarchies.
\textbf{Output.} A new explicit matching and its next renewal time.
\begin{enumerate}
 \item Read the size \(b\) of \(F\).  If it is zero, return the
 empty matching and schedule renewal after the next physical update.
 \item Choose the largest power of two \(K\) not exceeding \(b\).
 If it is below \(K_{\min}\), list the subgraph from
 Lemma~\ref{lem:mixed-kernel} using the physical adjacency lists and
 compute an exact matching in that subgraph.
 \item Otherwise list \(H_K\) and use
 Lemma~\ref{lem:mixed-static} with accuracy \(\delta\).
 \item Replace the stored output edge list and mate pointers by the
 resulting matching.  Schedule the next renewal after
 \(\max\{1,\lfloor\delta b\rfloor\}\) physical updates; this
 expression defines the phase length.  Until renewal, remove an
 output edge only if the physical graph deletes that edge.
\end{enumerate}
\end{algorithm}

All hierarchy updates finish before a renewal.  The output matching
is stored separately from the auxiliary subgraphs: rebuilding a
hierarchy does not delete a still-present physical edge from the
output matching.  Likewise, a projected edge may leave \(H_K\)
without leaving the output.  The next lemma explains why the output
remains large enough during this interval.

\begin{lemma}[Quality between renewals]\label{lem:mixed-output-quality}
On the event in Lemma~\ref{lem:mixed-survival}, every settled output
state satisfies \eqref{eq:mixed-main-quality}.
\end{lemma}

\begin{proof}
Consider a renewal, and denote its optimum by \(\nu_0\) and the
size of \(F\) by \(b\).  If \(b\) is zero, maximality says
that the graph has no edges.  The next update triggers a renewal,
so there is no intermediate nonempty state in that phase.

Assume now that \(b\) is positive.  Let \(g\) denote the gain
in the support bound, defined by
\[
 g=\frac{1}{2500D^2} .
\]
This equality introduces an abbreviation for the gain in
Lemma~\ref{lem:mixed-support}.  At a large selected scale,
Lemma~\ref{lem:mixed-support} and static extraction give an output
of size at least \((1-\delta)(1/2+g)\nu_0\).  At a small scale
the exact computation preserves \(\nu_0\), by
Lemma~\ref{lem:mixed-kernel}, and hence gives at least the same size.

Let \(s\) be the number of physical updates between this renewal
and an intermediate settled state before the next renewal.  Then
\[
 s\le\delta b\le\delta\nu_0 .
\]
The first inequality follows from the phase-length rule; a phase of
length one has no intermediate state, and a longer phase has the
rounded length \(\lfloor\delta b\rfloor\).  The second holds
because \(F\) was a matching at the renewal.  Each update deletes
at most one output edge and increases the optimum by at most one.
Thus the output size is at least its initial size minus
\(\delta\nu_0\), and the new optimum is at most
\((1+\delta)\nu_0\).  Their ratio is consequently at least
\begin{equation}\label{eq:mixed-phase-ratio}
 \frac{(1-\delta)(1/2+g)-\delta}{1+\delta}
 \ge\frac12+g-3\delta
 \ge\frac12+\frac{1}{5000D^2} .
\end{equation}
For the first inequality, multiply by the positive denominator and
subtract the right-hand numerator from the left-hand numerator.  The
difference is \(\delta(1-2g)+3\delta^2\), which is nonnegative
because the chosen \(g\) is below one half.  The second inequality
substitutes the definitions of \(g\) and \(\delta\).  Renewal
states satisfy the same lower bound by construction.  This proves
the assertion at all settled states.
\end{proof}

\paragraph{Paying for renewals.}
A renewal scans a number of edges proportional to the current maximal
matching size, up to logarithmic factors.  Renewals occur after a
number of updates proportional to the preceding maximal matching size.
These are not necessarily the same sizes.  The one-edge change bound
for the optimum connects them and is the reason the following charging
argument works.

\begin{lemma}[Cost of one renewal]\label{lem:mixed-renewal-cost}
When the current maximal matching has size \(b\), constructing
the new output in Algorithm~\ref{alg:mixed-extract} costs
\(O((1+b)\operatorname{polylog} n)\).
\end{lemma}

\begin{proof}
At a maintained selected scale, the deterministic size bound
\eqref{eq:mixed-support-size} gives
\[
 |E(H_K)|=O\bigl((1+b)\operatorname{polylog} n\bigr) .
\]
This asymptotic equality uses the factor-two estimate
\eqref{eq:mixed-rank-estimate}, the selected-scale bounds
\eqref{eq:mixed-selected-scale}, and the polynomial logarithmic
coefficients in \eqref{eq:mixed-support-size}.  Listing and indexing
the edges and applying Lemma~\ref{lem:mixed-static} fit the same
form of bound, because \(\delta^{-1}\) is polynomial logarithmic.

At a scale below \(K_{\min}\), the size \(b\) is below
\(2K_{\min}\), by \eqref{eq:mixed-selected-scale}.  The subgraph
of Lemma~\ref{lem:mixed-kernel} has \(O(b^2)\) edges and can be
listed by reading at most \(4b+1\) neighbors per endpoint of
\(F\).  Its nonisolated vertex count is also \(O(b^2)\).
An exact Hopcroft--Karp computation therefore costs \(O(b^3)\)
time \cite{HK73}.  Since \(b\) is bounded by a fixed polynomial
in \(\log(3n)\), this cost is again
\(O((1+b)\operatorname{polylog} n)\).  Writing the new output
and its mate pointers costs no more, since the optimum is at most
\(2b\).  The empty case takes constant time.
\end{proof}

\begin{lemma}[Explicit output]\label{lem:mixed-output}
On the event in Lemma~\ref{lem:mixed-survival}, the stored output
satisfies \eqref{eq:mixed-main-quality} at every settled state.
Maintaining and renewing this output, including the additional physical
maximal matching, takes
\((n+m_0+T)\operatorname{polylog} n\) expected total time.
\end{lemma}

\begin{proof}
The quality statement is Lemma~\ref{lem:mixed-output-quality}.
For the work bound, consider two consecutive renewals.  Let \(b_0\)
and \(b_1\) be the corresponding sizes of the physical maximal
matching, and let \(q\) be the number of updates between them.
The phase-length rule gives
\[
 b_0\le\frac{2q}{\delta} .
\]
This inequality follows because taking a floor loses at most a factor
of two when its argument is at least two; otherwise the phase has
length one, which also gives the bound.  The optimum at the first
renewal is at most \(2b_0\), and each of the next \(q\) updates
can increase it by at most one.  Hence
\[
 b_1\le2b_0+q\le\left(\frac4\delta+1\right)q .
\]
The first inequality uses that the new maximal matching cannot exceed
the new optimum.  The second substitutes the preceding bound on
\(b_0\).  Lemma~\ref{lem:mixed-renewal-cost} therefore charges
the new construction to these \(q\) updates with only polynomial
logarithmic cost per update.  Clearing the old output takes at most
\(2b_0\) operations, since it was a matching at the earlier
renewal, and is paid by the same interval.  The first extraction and
the shared mate array are charged to initialization.  An unfinished
last phase creates no additional renewal to pay for.

A physical deletion removes its output edge in constant time by
checking the endpoints' mate pointers.  Other updates leave the output
unchanged between renewals.  The extra physical maximal matching
receives the original oblivious update sequence, so Solomon's theorem
\cite{Solomon16} gives its stated expected total time.  Its random
choices select only which already-maintained scale is read at a
renewal; they do not determine any hierarchy lifetime.  This completes
the cost bound without conditioning on the quality event.
\end{proof}

\begin{algorithm}{Maintain the explicit bipartite matching}
\label{alg:mixed-main}
\textbf{Input.} The initial bipartite graph and the prescribed positive
constants \(c,h\).
\textbf{Maintained output.} A matching edge list and a mate pointer
for each physical vertex.
\begin{enumerate}
 \item Initialize physical time to zero.  Initialize the physical
 adjacency lists and the independent
 physical maximal matching \(F\).  Initialize a hierarchy for
 every dyadic scale from \(K_{\min}\) through \(2n\), using
 Algorithm~\ref{alg:mixed-build}.  If no scale lies in this interval,
 no hierarchy is needed.  Run Algorithm~\ref{alg:mixed-extract}.
 \item On each physical update, advance physical time exactly once;
 every scale reads this same time.  Change the adjacency lists and
 update \(F\).  If a stored output edge was deleted, remove it
 and clear its two mate pointers.  Apply
 Algorithm~\ref{alg:mixed-update} to every maintained scale.
 \item If the scheduled output renewal is due, run
 Algorithm~\ref{alg:mixed-extract}.  Return the settled state.
\end{enumerate}
\end{algorithm}

\subsection{Choice of parameters and implementation bounds}
\label{subsec:mixed-closure}

We finish by collecting the parameter requirements and deriving the
time, space, and query bounds of Theorem~\ref{thm:mixed-main}.
This also verifies that the small advantage in matching size is not
paid for by a hidden superpolynomial dependence on its accuracy.
The constants are chosen for a transparent common feasible choice;
the analysis does not optimize the logarithmic degree.

\paragraph{A common feasible choice.}
The loss budget must be large enough to concentrate at each large
scale, the lifetime must be positive but short enough for survival,
and the approximation errors must be smaller than the local gain.
The choices in \eqref{eq:mixed-parameters}--\eqref{eq:mixed-clock}
satisfy these requirements simultaneously:
\begin{enumerate}
 \item The threshold \(K_{\min}\) gives \(z\ge A\ell\), by
 substituting its definition into \(z\).  This is the scale
 condition used in the survival tail bound.
 \item At a nonterminal level \(p_i<1/2\), by the terminal
 cutoff.  The quantity inside the floor defining \(q_i\) is
 therefore greater than \(A\ell/4\), and hence at least two,
 by the first item and the definitions of \(A,\ell\).
 The lifetime is positive, while \eqref{eq:mixed-clock-size}
 supplies the insertion budget needed for depth and rebuilding.
 \item The two error comparisons needed for the quality bounds are
 \[
  \frac{1}{2048D^2}-4\delta
   \ge\frac{1}{2500D^2},\qquad
  \frac{1}{2500D^2}-3\delta
   \ge\frac{1}{5000D^2} .
 \]
 The first inequality substitutes the specified value of \(\delta\)
 and compares the positive rational constants after multiplying by
 \(D^2\); it leaves room for losses of selected edges and the two
 auxiliary constructions.  The second inequality makes the same
 substitution in the extraction error and compares its rational
 constants; it leaves room for static approximation and changes
 between output renewals.
 \item The chosen \(A\) makes the two per-birth failure bounds
 in \eqref{eq:mixed-shrink-failure} and
 \eqref{eq:mixed-death-failure} at most \(n^{-(c+h+10)}\).
 This follows from their displayed exponential estimates and the
 lower bound of \(\log n\) on \(\ell\).  The surplus exponent
 pays for all scales, levels, and update times in
 Lemma~\ref{lem:mixed-survival}.
\end{enumerate}

\paragraph{Polylogarithmic parameter dependence.}
For fixed \(c,h\), the chosen quantities satisfy
\[
 R_0=O(\ell),\qquad D=O(\ell),\qquad
 \delta^{-1}=O(\ell^2),\qquad B=O(\ell^2),\qquad
 K_{\min}=O_{c,h}(\ell^4) .
\]
The first asymptotic equality follows from the maximum defining
\(R_0\) in \eqref{eq:mixed-depth}.  The second uses the logarithm
defining \(D\), whose base \(R_0\) is at least four.  The third follows from the definition of
\(\delta\), the fourth from the rounding definition of \(B\),
and the fifth substitutes these bounds into the scale threshold.
There are \(O(\ell)\) scales.  An original edge creates
\(O(\ell^6)\) copy edges per auxiliary family, by
\eqref{eq:mixed-clone-expansion}.  The ratio of a birth edge count
to its lifetime is \(O_{c,h}(\ell^5)\), by
\eqref{eq:mixed-rebuild-rate}.  The construction, update, and
renewal bounds are products of these quantities and logarithmic
dictionary costs.  One fixed polynomial \(P_{c,h}\) therefore
bounds their sum; its degree is independent of \(n\) and \(T\).

\paragraph{Space and arithmetic.}
Each maintained induced graph is contained in the simple physical
graph.  There are \(O(\ell D)\) active levels, and each original
edge has a polynomial logarithmic number of copy-edge representations.
The explicit induced graphs, copy graphs, and matching data structures
therefore use \(n^2\operatorname{polylog} n\) space.  Deleted edge
records and obsolete subtrees are discarded.  Even if isolated vertex
records remain until their instance is discarded, that instance has
only \(n\) possible original vertex identities and polynomially
many copies of each.  Records of selected pairs, support reference counts,
the physical graph, and the output matching fit the same bound.

We use the word RAM specified in Theorem~\ref{thm:mixed-main}.
All sampling probabilities have integer numerators and denominators:
the algorithm draws a uniform integer from one through \(m_i\)
and compares it with \(AR_0K\ell\).  This realizes exactly the
probability in \eqref{eq:mixed-sample-probability}.  Rejection
sampling from random bits needs expected constant word operations.
The constants in the word size may depend on the fixed \(c,h\).
Integer division gives the deadlines, and copy counts and vertex
labels are integers.  The square roots used in
Lemma~\ref{lem:mixed-tests} belong only to its analysis; no
numerical approximation of them is performed by the algorithm.

Finally, a doubly linked edge list stores the output matching and a
shared array stores one mate pointer per physical vertex.  Reading a
mate pointer takes constant time, and listing the matching takes
time proportional to its size.  Building and replacing these records
is included in Lemma~\ref{lem:mixed-output}.  Combining that lemma
with Lemmas~\ref{lem:mixed-survival} and \ref{lem:mixed-work},
and with the preceding space bound, proves
Theorem~\ref{thm:mixed-main}.

\section{Nested unions of optimal supports in general graphs}
\label{sec:general-compression}

The bipartite algorithm uses vertex covers to compare its maintained
subgraph with an optimum matching.  In a general graph, odd cycles
prevent the same argument from applying directly.  We now prove a
structural result that does apply to general graphs: repeatedly
retaining every edge that belongs to some optimal capacitated
fractional matching preserves two thirds of the original matching
number, however many times the operation is repeated.

The issue is accumulation of loss.  A separate approximation guarantee
at each stage would deteriorate with the number of stages.  Instead,
we construct a fractional matching in the final graph that still
saturates both endpoints of every edge removed at \emph{any} earlier
stage.  The proof has three parts.  We first show how to complete a
fractional matching to an optimum without decreasing any vertex load.
We then use completion after each decrease of the capacity to preserve
all earlier saturations.  Finally, we prove that saturation at the
endpoints of missing edges certifies the claimed matching bound.  The
last part is valid even when the loads have a small deficit.

This result concerns the quality of the retained graph.  The operation
retains a union of supports, which may be dense; it is not itself a
polylogarithmic-time dynamic algorithm.  The examples at the end of the
section explain both why the two-thirds bound is sharp for ordinary
matching and why retaining one arbitrary optimum is insufficient.

\paragraph{Capacities, loads, and supports.}
Throughout this section, graphs are finite, simple, and undirected.
For a graph $H$, let $V(H)$ and $E(H)$ denote its vertex and edge sets.
Recall that $\nu(H)$ is the maximum cardinality of an ordinary matching.
Let $\nu_f(H)$ be the maximum mass of a \emph{degree-constrained
fractional matching}: nonnegative edge weights for which the total
weight incident to each vertex is at most one.  This relaxation has no
odd-set constraints.  For a nonnegative edge-weight vector $x$ on $H$
and a vertex $v$ of $H$, define the load $d_x(v)$ and total mass $|x|$ by
\[
 d_x(v):=\sum_{\substack{e\in E(H)\\v\in e}}x_e,
 \qquad
 |x|:=\sum_{e\in E(H)}x_e.
\]
The first equality defines the weight incident to $v$; the second
defines the objective value.

For a positive real vertex capacity $b$, define
\[
 \mathcal P_b(H):=
 \{x\in[0,1]^{E(H)}:d_x(v)\le b\text{ for every }v\in V(H)\}.
\]
The equality defines the feasible polytope.  Its interval constraint
imposes unit edge capacities, and its inequality imposes the common
vertex capacity.  A vertex is \emph{saturated} by a feasible vector $x$
when
\[
 d_x(v)=b.
\]
This equality defines saturation at capacity $b$.
The \emph{support} of $x$ consists of the edges with positive weight.
Let $\mathsf S_b(H)$ be the spanning subgraph containing an edge exactly
when that edge has positive weight in at least one maximum-mass point
of $\mathcal P_b(H)$.  Thus $\mathsf S_b(H)$ retains the union of all
optimal supports, not the support of a particular chosen optimum.

\subsection{Completing a fractional matching without losing saturation}

To retain information from an earlier stage, we need more than the
existence of a new optimum: the new optimum must keep the vertices
already saturated.  The following completion lemma provides exactly
this property, and in fact preserves every existing load.  Its proof
uses a flow network with two copies of each vertex.  Increasing a flow
along a simple augmenting path never decreases the flow on an arc out
of the source or into the sink.  Averaging the two copies then gives
the required fractional matching in the original graph.

\begin{lemma}[Saturation-preserving completion]
\label{lem:general-completion}
For every $x\in\mathcal P_b(H)$, there is a maximum-mass completion
$y\in\mathcal P_b(H)$ satisfying
\[
 d_y(v)\ge d_x(v)\qquad\text{for every }v\in V(H).
\]
The inequality is proved by the flow construction below; it means that
completion decreases no vertex load.  Individual edge weights may
change in either direction.
\end{lemma}

\begin{proof}
We first represent the given vector as a flow, then increase the flow,
and finally average its two orientations.

\emph{Represent fractional matchings by flows.}
Choose a source $s$, a sink $t$, and two copies $v_L,v_R$ of each vertex
$v$ of $H$.  Give each arc from $s$ to a left copy and each arc from a
right copy to $t$ capacity $b$.  For each original edge $uv$, create
arcs from $u_L$ to $v_R$ and from $v_L$ to $u_R$, each of capacity one.
These are all the arcs of the network.  Figure~\ref{fig:general-flow}
shows the two middle arcs associated with one edge.

The given vector $x$ induces a feasible flow: put $x_{uv}$ on both
middle arcs representing $uv$ and put $d_x(v)$ on both outer arcs
associated with $v$.  Conservation holds because the sum of the
middle-arc weights at either copy of $v$ is its load.  The edge and
vertex constraints defining $\mathcal P_b(H)$ give the arc capacities.
The flow value is twice the mass of $x$, since each original edge
contributes its weight to two middle arcs.

\emph{Increase the flow while preserving the outer arcs.}
Starting with this flow, repeatedly augment along a shortest path
from $s$ to $t$ in the residual network until a maximum flow is
obtained.  Shortest-path augmentation terminates even for real
capacities~\cite{EdmondsKarp72}.  Each such path is simple.  Therefore
it cannot use a reverse arc into $s$ or a reverse arc out of $t$:
either use would revisit an endpoint of the path.  It follows that
no augmentation decreases the flow on any original arc out of $s$
or into $t$.  Let $f$ denote the resulting maximum flow. For an original
arc from a network vertex $a$ to a network vertex $c$, write $f(a,c)$
for its flow value. For every vertex $v$,
\[
 f(s,v_L)\ge d_x(v),\qquad f(v_R,t)\ge d_x(v).
\]
The first inequality follows because the source arc starts with value
$d_x(v)$ and no augmentation decreases it.  The second follows because
the sink arc starts with the same value and no augmentation decreases it.

\emph{Average the two orientations.}
Define an edge-weight vector $y$ on $H$ by
\[
 y_{uv}:=\frac{f(u_L,v_R)+f(v_L,u_R)}2
 \qquad\text{for each edge }uv\in E(H).
\]
This equality defines the average of the two arc weights representing
an edge.  Both weights lie between zero and one, so their average
obeys the same unit edge capacity.  Flow conservation gives
\[
 d_y(v)=\frac{f(s,v_L)+f(v_R,t)}2\le b.
\]
The equality sums the defining averages over edges incident to $v$
and uses conservation at the two copies.  The inequality uses the
capacity $b$ on each outer arc.  The same identity and the two
lower bounds above give
\[
 d_y(v)\ge d_x(v).
\]
This inequality averages two quantities that are each at least the
original load.  Thus $y$ is feasible and preserves every load.

Let $\operatorname{val}(f)$ denote the total flow leaving $s$.  Since
every unit of flow uses exactly one middle arc, summing the defining
averages yields
\[
 |y|=\tfrac12\operatorname{val}(f).
\]
The equality counts each middle arc once in the sum over original
edges.  Conversely, every feasible fractional matching on $H$ induces,
by the first construction, a feasible flow of twice its mass.  A
fractional matching of greater mass than $y$ would therefore contradict
the optimality of $f$.  Hence $y$ has maximum mass.
\end{proof}

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
   vertex/.style={circle,draw,fill=white,minimum size=7mm,inner sep=1pt}]
  \node[vertex] (s) at (0,0) {$s$};
  \node[vertex] (ul) at (1.8,.8) {$u_L$};
  \node[vertex] (vl) at (1.8,-.8) {$v_L$};
  \node[vertex] (ur) at (4.5,.8) {$u_R$};
  \node[vertex] (vr) at (4.5,-.8) {$v_R$};
  \node[vertex] (t) at (6.3,0) {$t$};
  \draw[->] (s)--node[above left] {$b$}(ul);
  \draw[->] (s)--node[below left] {$b$}(vl);
  \draw[->,thick] (ul)--node[pos=.27,above right] {$1$}(vr);
  \draw[->,thick] (vl)--node[pos=.27,below right] {$1$}(ur);
  \draw[->] (ur)--node[above right] {$b$}(t);
  \draw[->] (vr)--node[below right] {$b$}(t);
  \node[align=center] at (1.8,1.55) {left copies};
  \node[align=center] at (4.5,1.55) {right copies};
 \end{tikzpicture}
 \caption{The flow construction for one original edge $uv$.  Each
 vertex has a left and a right copy; arc labels are capacities.
 The full network has these two middle arcs for every original edge.
 Source-to-sink augmentation preserves the flow already present on
 the outer arcs, which is why averaging preserves vertex loads.}
 \label{fig:general-flow}
\end{figure}

The next observation explains what an omitted edge tells us.  If one
of its endpoints had unused capacity in an optimum, then either we
could add the edge and improve the optimum or we could exchange weight
with another edge and obtain an optimum containing it.  Both outcomes
contradict omission from the union of optimal supports.

\begin{lemma}[Saturation at both endpoints]
\label{lem:general-missing-saturated}
Every edge of $H$ absent from $\mathsf S_b(H)$ has both endpoints
saturated in every maximum-mass point of $\mathcal P_b(H)$.
\end{lemma}

\begin{proof}
Let $uv$ be an absent edge and let $q$ be an optimum.  The edge $uv$
has weight zero, by the definition of $\mathsf S_b(H)$.  Suppose first
that both endpoints have load strictly below $b$.  Adding a sufficiently
small positive weight to $uv$ respects both vertex capacities and its
unit edge capacity, and increases the objective, a contradiction.

Suppose instead that $v$ is unsaturated and $u$ is saturated.  Since
$b$ is positive, choose a neighbor $w$ of $u$ with positive weight on
$uw$.  This edge differs from $uv$.  Transfer a positive amount of weight from $uw$ to $uv$,
choosing the amount smaller than the weight on $uw$, the slack at $v$,
and one.  The load at $u$ is unchanged; the load at $v$ remains feasible;
and the load at $w$ decreases.  The total mass is unchanged.  We have
obtained another optimum containing $uv$, again a contradiction.
Interchanging $u$ and $v$ covers the remaining case.
\end{proof}

\paragraph{Keeping all previous saturations.}
We can now iterate the operation.  Let $G$ be the initial graph, let
$h$ be a positive integer, and let $b_1,\ldots,b_h$ be positive real
capacities in nonincreasing order.  For each stage $j$ after the first,
\[
 b_j\le b_{j-1}.
\]
This is the assumed order of the capacities; it will make scaling
compatible with the unit edge capacities.  Define the successive
spanning subgraphs by
\[
 H_0:=G,\qquad H_j:=\mathsf S_{b_j}(H_{j-1})
 \quad\text{for each integer }j\text{ from one through }h.
\]
The first equality initializes the sequence.  The second defines one
step by retaining the union of optimal supports at the current capacity.

\begin{theorem}[Arbitrary-depth preservation]
\label{thm:general-nested-supports}
For this sequence, there is a vector $q_h\in\mathcal P_{b_h}(H_h)$ saturating every
endpoint of every edge in $E(G)\setminus E(H_h)$.  Consequently,
\[
 \nu(H_h)\ge\frac23\nu(G),\qquad
 \nu_f(H_h)\ge\frac23\nu_f(G).
\]
The first inequality follows from the ordinary-matching certificate
in Theorem~\ref{thm:general-robust-certificate}; the second follows
from its fractional-matching certificate, both with zero deficit.
\end{theorem}

\begin{proof}
We inductively construct a feasible vector on each retained graph that
saturates every endpoint of every edge removed so far.  The two lemmas
above have separate roles: completion keeps old saturations, and the
union of optimal supports creates new ones.

For the first stage, choose any optimum $q_1$ in
$\mathcal P_{b_1}(G)$.  Its support lies in $H_1$ by definition, so it
is feasible on $H_1$.  Lemma~\ref{lem:general-missing-saturated}
saturates both endpoints of every edge removed at this stage.

At a later stage $j$, assume the desired vector $q_{j-1}$ has been
constructed on $H_{j-1}$.  Define its scaled version by
\[
 \widehat{q}_j:=\frac{b_j}{b_{j-1}}q_{j-1}.
\]
The equality defines a common scaling of all edge weights.  Its
multiplier is positive and at most one by the order of the capacities,
so the vector remains within the unit edge capacities, and its loads
are at most the new vertex capacity.  Every previously saturated vertex
now has load exactly $b_j$.

Apply Lemma~\ref{lem:general-completion} on $H_{j-1}$ to extend
$\widehat{q}_j$ to an optimum $q_j$ without decreasing any load.  A
previously saturated vertex cannot increase its load further because
it is already at the new capacity; hence it stays saturated.  The
support of $q_j$ lies in $H_j$, and
Lemma~\ref{lem:general-missing-saturated} also saturates both endpoints
of every edge removed at stage $j$.  This proves the induction.
Theorem~\ref{thm:general-robust-certificate} applied to the final
vector gives the two asserted preservation bounds.
\end{proof}

\subsection{A robust certificate for ordinary and fractional matchings}

It remains to turn saturation into a comparison of matching sizes.
This step uses only vertex loads; the unit edge capacities needed for
completion are no longer relevant.  We prove the ordinary and
fractional statements separately.  For ordinary matchings, the
Tutte--Berge formula identifies the vertices that can account for a
loss: odd components and isolated vertices after a suitable vertex set
is removed.  For fractional matchings, a minimum fractional vertex
cover identifies the analogous loss through its zero-weight vertices.
In each proof, high loads at endpoints of missing edges bound the
number of such vertices.

Here are the standing assumptions for this subsection.  Let $H$ be a
spanning subgraph of a graph $G$, let $b$ be a positive real number,
and let $\alpha\in[0,1)$ be a permitted relative deficit.  Let $q$ be
a nonnegative edge-weight vector on $H$.  Assume
\[
 d_q(v)\le b\qquad\text{for every vertex }v,
\]
where the inequality is the assumed upper bound on each vertex load.
Also assume that every endpoint $v$ of every missing edge, meaning an
edge in $E(G)\setminus E(H)$, satisfies
\[
 d_q(v)\ge(1-\alpha)b.
\]
This inequality is the assumed lower load bound at both endpoints of
each missing edge.  The parameter interval makes this lower bound
strictly positive.  Individual edge weights need no separate upper
bound.

\begin{lemma}[Ordinary matching bound]
\label{lem:general-integral-certificate}
Under the standing load assumptions,
\[
 \nu(G)\le\frac{3-2\alpha}{2(1-\alpha)}\nu(H).
\]
The inequality follows by counting the components in a
Tutte--Berge minimizer and bounding the isolated vertices incident to
missing edges, as proved below.
\end{lemma}

\begin{proof}
\emph{Identify the possible sources of loss.}
Choose a vertex set $X$ attaining the Tutte--Berge minimum for $H$,
and let $\mathcal C$ be the collection of connected components of
$H-X$.  For a component $C$, write $|C|$ for its number of vertices.
Then
\[
 \nu(H)=|X|+\sum_{C\in\mathcal C}\left\lfloor\frac{|C|}{2}\right\rfloor.
\]
This equality is the Tutte--Berge formula at the chosen minimizing
set~\cite{LovaszPlummer86}.
Let $I$ be the vertices that form singleton components of $H-X$ and
are incident to a missing edge.  Let $\mathcal D$ be the nonsingleton
components in $\mathcal C$, and let $o$ be the number of odd components
in $\mathcal D$.

\emph{Bound the isolated vertices using their loads.}
Every edge of $H$ incident to a vertex of $I$ leads to $X$, because
that vertex is isolated in $H-X$.  Consequently,
\[
 (1-\alpha)b|I|
 \le\sum_{v\in I}d_q(v)
 \le\sum_{u\in X}d_q(u)
 \le b|X|.
\]
The first inequality uses the lower load assumption on $I$.
The second charges each incident edge weight to its endpoint in $X$;
other nonnegative contributions to the loads of $X$ can only increase
the sum.  The third inequality uses the upper load assumption on $X$.
Thus
\[
 |I|\le\frac{|X|}{1-\alpha}.
\]
The inequality divides the outer terms of the preceding chain by the
positive quantity $(1-\alpha)b$.

\emph{Count a matching of the original graph.}
A singleton component outside $I$ has no missing incident edge, so
all its neighbors even in $G$ lie in $X$.  A matching of $G$ has at
most $|X|$ edges meeting $X$.  Every remaining matching edge has both
endpoints in $I$ or in a component of $\mathcal D$.  Therefore,
\[
 \nu(G)
 \le |X|+\frac12\left(\sum_{C\in\mathcal D}|C|+|I|\right)
 =\nu(H)+\frac12(o+|I|).
\]
The inequality counts the available endpoints outside $X$ after
charging all edges meeting $X$.  The equality substitutes the
Tutte--Berge formula; each odd nonsingleton component contributes one
extra vertex beyond twice its floor term, and each even component
contributes none.  Moreover,
\[
 o\le\nu(H)-|X|.
\]
This inequality holds because every odd nonsingleton component has at
least three vertices and contributes at least one to the component
sum in the Tutte--Berge formula.  Combining the bounds yields
\[
 \begin{aligned}
 \nu(G)
 &\le\nu(H)+\frac12\left(\nu(H)-|X|+\frac{|X|}{1-\alpha}\right)\\
 &=\frac32\nu(H)+\frac{\alpha}{2(1-\alpha)}|X|\\
 &\le\frac{3-2\alpha}{2(1-\alpha)}\nu(H).
 \end{aligned}
\]
The first inequality substitutes the bounds on $o$ and $|I|$.
The equality combines the coefficients of $|X|$.
The last inequality bounds $|X|$ by $\nu(H)$ using the nonnegative
component sum in the Tutte--Berge formula, and then combines the two
coefficients of $\nu(H)$.  The coefficient of $|X|$ is nonnegative
because the deficit is nonnegative.  This proves the claimed bound.
\end{proof}

\begin{lemma}[Fractional matching bound]
\label{lem:general-fractional-certificate}
Under the same standing load assumptions,
\[
 \nu_f(G)\le\frac{3-2\alpha}{2(1-\alpha)}\nu_f(H).
\]
The inequality follows by extending a half-integral fractional vertex
cover of $H$ to a fractional vertex cover of $G$, as proved below.
\end{lemma}

\begin{proof}
A fractional vertex cover assigns nonnegative values to vertices so
that the values at the endpoints of each edge sum to at least one.
Its cost is the sum of all vertex values.  Choose a minimum
half-integral fractional vertex cover of $H$, whose values are zero,
one half, or one.  Such an optimum exists by the half-integrality of
the fractional vertex-cover polytope~\cite{LovaszPlummer86}.
Let $A_0$, $A_{1/2}$, and $A_1$ be its sets of vertices with these
three values.  Fractional matching--cover duality gives
\[
 \nu_f(H)=|A_1|+\frac12|A_{1/2}|.
\]
The equality identifies the maximum fractional matching mass with
the cost of the chosen minimum fractional cover.

Let $Z$ be the vertices in $A_0$ that are incident to a missing edge.
All neighbors in $H$ of a vertex of $A_0$ lie in $A_1$, since only
value one can cover an edge whose other endpoint has value zero.
It follows that
\[
 (1-\alpha)b|Z|
 \le\sum_{z\in Z}d_q(z)
 \le\sum_{u\in A_1}d_q(u)
 \le b|A_1|.
\]
The first inequality uses the lower load assumption on $Z$.
The second charges the incident weights to their endpoints in $A_1$;
the third uses the upper load assumption on $A_1$.  Dividing gives
\[
 |Z|\le\frac{|A_1|}{1-\alpha}.
\]
This inequality divides the outer terms of the preceding chain by
the positive quantity $(1-\alpha)b$.

Raise every vertex value in $Z$ from zero to one half.  Previously
covered edges remain covered.  An uncovered missing edge previously
had either two zero-valued endpoints or one zero-valued and one
half-valued endpoint.  In the first case both endpoints belong to
$Z$; in the second case the zero-valued endpoint belongs to $Z$.
The modification covers the edge in both cases.  Hence
\[
 \begin{aligned}
 \nu_f(G)
 &\le\nu_f(H)+\frac12|Z|\\
 &\le\nu_f(H)+\frac{|A_1|}{2(1-\alpha)}\\
 &\le\frac{3-2\alpha}{2(1-\alpha)}\nu_f(H).
 \end{aligned}
\]
The first inequality applies weak duality to the extended fractional
vertex cover.  The second uses the bound on $|Z|$.  The third bounds
$|A_1|$ by the original cover cost $\nu_f(H)$ and combines coefficients.
This proves the fractional bound.
\end{proof}

The two arguments now give the promised certificate.  The conclusion
has no dependence on how the missing edges were selected or on the
number of stages that removed them.

\begin{theorem}[Matching preservation from vertex loads]
\label{thm:general-robust-certificate}
Under the standing load assumptions of this subsection,
\[
 \nu(H)\ge\frac{2(1-\alpha)}{3-2\alpha}\nu(G),\qquad
 \nu_f(H)\ge\frac{2(1-\alpha)}{3-2\alpha}\nu_f(G).
\]
The first inequality rearranges
Lemma~\ref{lem:general-integral-certificate}; the second rearranges
Lemma~\ref{lem:general-fractional-certificate}.  Both rearrangements
use positive coefficients because $\alpha$ lies in $[0,1)$.
\end{theorem}

\begin{proof}
Apply the two lemmas and divide by their common positive coefficient.
With zero deficit, the coefficient in each displayed lower bound
is two thirds.  This completes the matching consequences used in
Theorem~\ref{thm:general-nested-supports}.
\end{proof}

\subsection{Sharpness, the union requirement, and computation}
\label{sec:general-sharpness}

The preservation theorem has two qualifications that are easy to
miss: its ordinary-matching constant is exactly two thirds, and its
input at each stage is the \emph{union} of optimal supports.  We give
separate examples for these points.  A final observation explains why
the theorem alone does not supply a fast dynamic data structure.

\paragraph{Two thirds is tight for ordinary matching.}
Let $G$ consist of triangles on vertices $u_1,u_2,u_3$ and
$v_1,v_2,v_3$, together with the bridge $u_3v_3$.
Let $H$ contain precisely the six triangle edges, and choose vertex
capacity two, as illustrated in Figure~\ref{fig:general-two-triangles}.
Giving weight one to each triangle edge is feasible and has mass six.
Every feasible vector $x$ satisfies
\[
 |x|\le\frac12\cdot6\cdot2=6.
\]
The inequality sums the six vertex capacities and divides by two
because each edge is counted at both endpoints; the equality evaluates
the product.  Thus the displayed vector is optimal, and every optimum
saturates all six vertices.

At either vertex $u_1$ or $u_2$, both incident edges must have weight
one: their combined load is two and each edge has capacity one.
Together these constraints force all three edges of the first
triangle to have weight one.  Its vertex $u_3$ then has no capacity
left for the bridge.  The same reasoning applies to the other
triangle.  Therefore
\[
 \mathsf S_2(G)=H.
\]
The equality follows because every optimum omits the bridge and the
exhibited optimum uses every triangle edge.  Finally,
\[
 \nu(H)=2,\qquad \nu(G)=3.
\]
The first equality takes one edge from each disjoint triangle and
uses their odd orders for the upper bound.  The second takes the
bridge and the two opposite triangle edges, attaining the upper bound
of half the six vertices.  The two-thirds retention factor is therefore
sharp already for a single stage.  This example concerns ordinary
matching; it does not claim sharpness of the fractional bound.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[x=.85cm,y=.85cm,
   vertex/.style={circle,fill=black,inner sep=1.7pt}]
  \node[vertex,label=below left:$u_1$] (u1) at (0,0) {};
  \node[vertex,label=above left:$u_2$] (u2) at (0,2) {};
  \node[vertex,label=below:$u_3$] (u3) at (1.65,1) {};
  \node[vertex,label=below:$v_3$] (v3) at (4.05,1) {};
  \node[vertex,label=above right:$v_2$] (v2) at (5.7,2) {};
  \node[vertex,label=below right:$v_1$] (v1) at (5.7,0) {};
  \draw[thick] (u1)--(u2)--(u3)--(u1);
  \draw[thick] (v1)--(v2)--(v3)--(v1);
  \draw[gray,densely dashed,thick] (u3)--node[above,black] {omitted}(v3);
 \end{tikzpicture}
 \caption{At vertex capacity two, every optimum assigns unit weight
 to each solid triangle edge and zero to the dashed bridge.  Both
 endpoints of the omitted edge are saturated.  The retained graph
 has an ordinary matching of size two; adding the bridge permits a
 perfect matching of size three.}
 \label{fig:general-two-triangles}
\end{figure}

\paragraph{One arbitrary optimum is insufficient.}
The next example is bipartite, so its loss is unrelated to odd cycles.
It shows that an arbitrary optimum can omit an edge whose endpoint is
not saturated.  Taking the union of all optimal supports rules out
exactly this obstruction.

Let $b$ be an integer at least two.  Take disjoint vertex sets
$C,A,W,Z$ of sizes $b-1,b,b,b-1$, respectively.  Define a graph $K$
using all edges between $C$ and $A$, a perfect matching between $A$
and $W$, and a perfect matching between $C$ and $Z$.  The bipartition
has sides $C\cup W$ and $A\cup Z$.  Let $q$ assign unit weight to
all complete-bipartite edges and all edges in the matching between
$A$ and $W$, and zero to the matching between $C$ and $Z$.
Its loads are $b$ on $C$ and $A$, one on $W$, and zero on $Z$,
so it is feasible at capacity $b$.  Its mass is
\[
 |q|=b(b-1)+b=b^2.
\]
The first equality counts the complete-bipartite edges and the
matching between $A$ and $W$; the second collects the two terms.
Every feasible vector $x$ satisfies
\[
 |x|\le b|C|+b=b^2.
\]
The inequality charges every edge except the matching between $A$
and $W$ to its endpoint in $C$, and charges that matching to its unit
edge capacities.  The equality substitutes the size of $C$ and
collects terms.  Hence $q$ is an optimum.

Let $J$ be the support of this chosen vector $q$.  Then
\[
 \nu(J)=b,\qquad\nu(K)=2b-1.
\]
The first equality uses the vertex cover $A$ for the upper bound and
the matching between $A$ and $W$ for the lower bound.  The second uses
the two disjoint perfect matchings between the paired sets, which
together cover every vertex of $K$.  Consequently,
\[
 \frac{\nu(J)}{\nu(K)}=\frac{b}{2b-1}\longrightarrow\frac12.
\]
The equality substitutes the matching sizes.  The limit follows by
dividing numerator and denominator by $b$ as the integer capacity
grows.  A single optimal support can therefore preserve little more
than one half of the ordinary matching number.

Each omitted edge between $C$ and $Z$ nevertheless belongs to another
optimum.  For its endpoint in $C$, replace one unit on an incident edge
to $A$ by one unit on the omitted edge.  This leaves the load at that
vertex unchanged, decreases a load in $A$, and raises a load in $Z$
from zero to one.  All edge and vertex capacities remain feasible,
and the total mass stays the same.  The original optimum contains all
other edges, so the union of all optimal supports contains every edge
of $K$.  Figure~\ref{fig:general-union} illustrates this distinction
for capacity two; its vertices $c$ and $z$ belong to $C$ and $Z$, and
$a_1,a_2,w_1,w_2$ belong to the correspondingly named sets.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,
   vertex/.style={circle,fill=black,inner sep=1.7pt}]
  \node[vertex,label=below:$z$] (z) at (-1.4,0) {};
  \node[vertex,label=below:$c$] (c) at (0,0) {};
  \node[vertex,label=above:$a_1$] (a1) at (1.6,.85) {};
  \node[vertex,label=below:$a_2$] (a2) at (1.6,-.85) {};
  \node[vertex,label=above:$w_1$] (w1) at (3.2,.85) {};
  \node[vertex,label=below:$w_2$] (w2) at (3.2,-.85) {};
  \draw[thick] (c)--(a1)--(w1);
  \draw[thick] (c)--(a2)--(w2);
  \draw[thick,densely dashed] (z)--node[above] {omitted}(c);
 \end{tikzpicture}
 \caption{For capacity two, the four solid edges form the support of
 one optimum.  Its graph has maximum matching size two.  The full
 graph has a perfect matching of size three, using the dashed edge
 and the two edges incident to $W$.  Moving one unit of weight from
 $ca_1$ to $cz$ produces another optimum containing the dashed edge.}
 \label{fig:general-union}
\end{figure}

\paragraph{Algorithmic scope.}
Theorem~\ref{thm:general-nested-supports} proves matching preservation
under an exact operation.  The retained union need not be sparse.
At capacity one, for example, every edge of a complete graph of even
order extends to a perfect matching.  Each such matching is a
maximum-mass feasible point, so the union of optimal supports is the
entire complete graph.  A fast dynamic application therefore needs an
efficiently maintained replacement for this potentially dense union
and an argument that the replacement preserves the certificate.  The
structural theorem supplies the matching consequence once such a
certificate is available; it does not establish the required data
structure or its running time.

\section{Monotone updates in general graphs}
\label{sec:monotone-general-graphs}

The fully dynamic problem permits insertions and deletions in any
order.  When all updates have the same direction, known algorithms
already maintain an explicit matching arbitrarily close to optimal,
even in general graphs.  We record these results to distinguish the
mixed-update question addressed by our bipartite algorithm from the
two monotone regimes.  The algorithms in this section are due to prior
work; the parameter conversion below only puts their guarantees in
our approximation convention.

Let $V$ be a fixed vertex set of cardinality $n$, with at least two
vertices.  At update time $t$, let $G_t$ be the current simple undirected
graph on $V$, and let $M_t$ be the stored matching.  Fix an accuracy
parameter $\varepsilon\in(0,1)$.  The required guarantee is
\[
 |M_t|\ge\frac{\nu(G_t)}{1+\varepsilon}.
\]
This inequality specifies approximation factor $1+\varepsilon$ with
respect to the integral optimum in the current graph.
Running times use the word-RAM model with $O(\log n)$-bit words.
Let $\widetilde{O}$ denote asymptotic upper-bound notation that hides
factors polynomial in $\log n$ and $\log(\varepsilon^{-1})$, and let
$O_\varepsilon$ permit dependence on
the fixed accuracy parameter.  Let $m_+$ denote the total number of
insertions from the empty graph, and let $m_0$ denote the initial number
of edges in a deletion sequence.  Table~\ref{tab:monotone-comparison}
summarizes the two guarantees; both rows include initialization.

\begin{table}[htbp]
\centering
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.17\textwidth}
 >{\raggedright\arraybackslash}p{.13\textwidth}
 >{\raggedright\arraybackslash}p{.35\textwidth}
 >{\raggedright\arraybackslash}p{.27\textwidth}@{}}
\toprule
Updates & Factor & Total time & Adversary\\
\midrule
Insertions~\cite{GLSSS19} & $1+\varepsilon$ &
 $O_\varepsilon(n+m_+)$ & Adaptive; deterministic\\
Deletions~\cite{CST25} & $1+\varepsilon$ &
 $O(n)+\widetilde{O}(m_0\varepsilon^{-41})$ & Adaptive, including past random choices\\
\bottomrule
\end{tabular}
\caption{Known general-graph algorithms maintaining an explicit
matching under monotone updates.  The accuracy is fixed in the first
row.  The second row succeeds with high probability and charges its
total work to the initial edge count.}
\label{tab:monotone-comparison}
\end{table}

\begin{theorem}[Known monotone-update guarantees]
\label{thm:known-monotone}
The stated approximation can be maintained in general graphs as follows.
\begin{enumerate}
\item For $m_+$ insertions starting from the empty graph, there is a
 deterministic algorithm with total time $O_\varepsilon(n+m_+)$
 and $O_\varepsilon(1)$ amortized time per insertion, apart from
 initialization~\cite[Theorem~1.1]{GLSSS19}.  It permits adaptive
 insertion sequences.
\item For deletions from an initial graph with $m_0$ edges, there is
 a randomized algorithm with total time
 $O(n)+\widetilde{O}(m_0\varepsilon^{-41})$, including initialization.
 With high probability, its approximation holds throughout the
 sequence, even when updates depend on the previously exposed state
 and random choices~\cite[Theorem~1.2]{CST25}.
\end{enumerate}
\end{theorem}

\begin{proof}[Derivation from the cited theorems]
For insertions, apply the algorithm of Grandoni, Leonardi, Sankowski,
Schwiegelshohn, and Solomon~\cite{GLSSS19}.  Their approximation
convention is the one used here.  Initializing the vertex storage
accounts for the initial term; their amortized guarantee accounts for
the insertions.  Determinism allows each update to depend on all earlier
outputs.  A nonempty starting graph can instead be inserted during
initialization, with the cost of those initial edges included.

For deletions, the algorithm of Chen, Sidford, and Tu~\cite{CST25}
maintains a fraction of the optimum specified by its error parameter.
Let $\delta$ denote that error parameter, and choose
\[
 \delta:=\frac{\varepsilon}{1+\varepsilon}.
\]
The equality defines the conversion to the cited convention.  Then
\[
 1-\delta=\frac1{1+\varepsilon}.
\]
The equality substitutes the chosen value and subtracts fractions
with common denominator $1+\varepsilon$, giving the requested
approximation.  The dependence on the error parameter obeys
\[
 \delta^{-41}=(1+\varepsilon)^{41}\varepsilon^{-41}
 \le 2^{41}\varepsilon^{-41}.
\]
The equality takes the reciprocal of the defining choice and raises
it to the forty-first power; the inequality uses the specified
interval for $\varepsilon$.  The resulting constant factor is absorbed
in the running-time bound.  The cited algorithm includes the initial
computation and rounding to an integral matching in its total work.
Explicit vertex storage adds the initial $O(n)$ term.  The conversion
preserves its probability and adversary guarantees.
\end{proof}

\paragraph{Probability, accounting, and output.}
For any fixed positive constant $c$, the success probability in the
decremental result can be at least $1-n^{-c}$ by adjusting its
running-time constants, as specified in~\cite{CST25}.  The decremental
bound charges its total work to the initial edge count.  It does not
exclude initialization when measuring an arbitrarily short deletion
prefix.  Both algorithms maintain integral matchings; listing all
matching edges takes time proportional to the output size.  An array
of mates supports constant-time mate queries with constant additional
work for each matching-edge change.

The insertion bound is constant for each fixed accuracy.  Its stated
dependence on the reciprocal accuracy is
$\varepsilon^{-O(1/\varepsilon)}$~\cite[Section~1.3]{CST25}; the
decremental bound has polynomial dependence.  Alternating between the
two algorithms whenever the update direction changes would require
paying a new initialization cost on the current graph.  Thus their
monotone guarantees do not combine into the fully dynamic guarantee
proved in Section~\ref{sec:explicit-extraction}.

\section{Further directions}\label{sec:directions}

Our two dynamic bipartite results leave the constant-improvement question
open while illustrating two distinct routes below factor two. The
vertex-copy and fixed-endpoint-set construction gives an explicit
inverse-square advantage \(\Omega(1/D^2)\) from a single useful level;
improving that mechanism alone would require a stronger local deficit or
a way to combine several levels while preserving the cancellation
supplied by earlier selected pairs. Our correlated rounding construction
achieves such a multi-level aggregation: its local inequality gives a
reward proportional to \(\lambda\) and a quadratic cost proportional to
\(\lambda^2D\), so choosing \(\lambda\) proportional to \(1/D\) keeps a
positive balance and controls the terminal sign correction, yielding an
\(\Omega(1/D)\) advantage. A still larger gain would require a
correspondingly stronger aggregate estimate or a rounding process whose
accumulated bias remains controlled while retaining the useful
covariance, while preserving the independence of a level's own lifetime
from its rounding and the physical-update accounting.

For general graphs, the preservation theorem isolates a certificate
that survives arbitrarily many nonincreasing-capacity stages.
Obtaining an efficient dynamic construction requires maintaining a
suitably small retained graph together with that certificate.
The robust version identifies a permissible error: a uniform
relative load deficit at every endpoint of every missing edge.
Connecting such a maintained certificate to an explicit matching
with polylogarithmic update time remains a separate algorithmic task.

\section*{AI Use Statement}
OpenAI Astra was used to organize and revise the manuscript, simplify
proofs, and assist with mathematical and bibliographic checks.  The
author directed the preparation of this draft.  These checks do not
constitute a formal verification of its theorems.

\bibliographystyle{plainnat}
\bibliography{dynamic_matching_merged}
\end{document}